\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\definecolor{pluscol}{HTML}{184D63}
\definecolor{minuscol}{HTML}{B4552D}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathmorphing}
\usepackage{booktabs,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Electric and magnetic charges together in the critical six-vertex model},pdfauthor={Yan Ru Pei},pdfkeywords={six-vertex model, Coulomb gas, electric and magnetic operators, compactified free field, current algebra, XXZ spin chain}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Pz}{\mathbf P_0}
\newcommand{\Ez}{\mathbf E_0}
\newcommand{\PS}{\mathbf P_{S}}
\newcommand{\ES}{\mathbf E_{S}}
\newcommand{\cov}{\mathcal G}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}

\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}

\newcommand{\cW}{\mathcal W}
\newcommand{\TT}{\mathbb T}
\newcommand{\Tx}{\mathbb T^{\times}}
\newcommand{\Ss}{\mathsf S}
\newcommand{\Rs}{\mathsf R}
\newcommand{\Lw}{\mathsf L}
\newcommand{\Rf}{\Theta}
\newcommand{\zpl}{\zeta_{\mathrm{pl}}}
\newcommand{\qe}{a_{\mathrm e}}
\newcommand{\qm}{a_{\mathrm m}}

\newcommand{\inp}[1]{\textup{(#1)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\title{\bfseries Electric and magnetic charges together\\in the critical six-vertex model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026. Version 2\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25617480}{doi:10.5281/zenodo.25617480}}
\begin{document}
\maketitle

\begin{abstract}
We consider the six-vertex model with weights \(a=b=1\) and \(\sqrt3\le c<2\), that is \(-1<\Delta\le-\frac12\). In earlier papers we proved that certain functions \(U_\pm\) of the four arrows at a vertex converge to electric operators, and that split edges, around which the height changes by \(\pm2\), converge to magnetic operators. Here we treat these fields together, and with them the increments of the height over two lattice steps. We prove that all their correlations at distinct points of the plane converge to those of the compactified free field, after one normalization for each split edge and one for each \(U_\pm\). The limit contains a phase between electric and magnetic charges. Near split edges the height converges to a Gaussian free field plus the sum of the angles around the split edges, and averages of \(U_\pm\) converge jointly with it to the exponentials of this field. The limits generate the compact boson. Clusters of charges shrink to fields with all charges \((e,m)\in\Z^2\) and with spin \(em\), and their combinations give the Fock spaces of two oscillator algebras, with central charge one. The proof uses repeated reflections, which reduce the bounds for mixed correlations to bounds for a single kind of field. No convergence of random-cluster interfaces or loops is used. None of the recent preprints on which this paper rests has been refereed. One of them is a manuscript of \mbox{OpenAI} on the Gaussian limit of the height. For the ground state of the XXZ chain with \(\frac12\le\Delta'<1\) we show that the staggered part of \(\langle S^z_0S^z_r\rangle\) decays as \(r^{-2K+o(1)}\) with \(K=\pi/(2\pi-2\arccos\Delta')\), and we find the joint limits of the correlations of any fixed numbers of operators \(S^z\) and of spin flips at distant sites.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}\label{ssec:question}

In the Coulomb gas picture of two-dimensional lattice models \cite{KB,Nie} a height function with a Gaussian limit \(H\) gives rise to three kinds of local fields. The derivatives of \(H\) are the currents. The exponentials \(\ee^{\ii aH}\) are the electric operators. The magnetic operators are point defects around which the height changes by a constant. The picture predicts all correlations of these fields. In particular an electric charge that is carried around a magnetic charge sees the change of the height, so their mixed correlations contain a phase. This phase is the origin of the spin of a composite field.

We consider the six-vertex model with weights \(a=b=1\) and \(\sqrt3\le c<2\), that is \(-1<\Delta\le-\frac12\). In earlier papers we treated the height on the torus \cite{PeiT}, functions of the four arrows at one vertex that converge to electric operators \cite{PeiEl,PeiE,PeiET}, and split edges, which are lattice versions of magnetic operators \cite{PeiS}. In our range each of these papers treats only one kind of field. Here we put them together. (At \(c=2\) mixed products on rings are found in \cite[Theorem~5]{PeiET}.) We prove that all correlations of split edges, electric fields and currents at distinct points converge to the predicted ones. The limit contains the phase, and it generates the compactified free field with its electric and magnetic charges.

\subsection{The model}\label{ssec:model}

An \emph{arrow configuration} on the square lattice \(\Z^2\), or on the torus \(\TT_{N,M}=(\Z/N\Z)\times(\Z/M\Z)\) with even \(N,M\ge4\), orients every edge so that each vertex has two incoming and two outgoing edges. A vertex has weight \(c\) if its two horizontal arrows both point towards it or both point away from it, and weight \(1\) otherwise. The partition function \(Z_{N,M}\) is the sum over the arrow configurations of the products of the vertex weights. We fix \(c\in[\sqrt3,2)\) and write
\begin{equation}\label{eq:angles}
 \Delta=1-\frac{c^2}2=\cos\theta\in(-1,-\tfrac12],\qquad\alpha=\frac\theta\pi\in[\tfrac23,1),\qquad K=\frac\pi{2\theta}=\frac1{2\alpha}\in(\tfrac12,\tfrac34].
\end{equation}
All constants and all rates of convergence may depend on \(c\).

\paragraph{The height.} The height \(h\) is an integer function on the faces. The face to the left of an arrow is one unit higher than the face to its right. We colour the faces of \(\Z^2\) like a chessboard and call them \emph{primal} and \emph{dual}. The face with centre \((\frac12,\frac12)\) is primal. We normalize \(h\) to be even on primal faces. This leaves an additive constant in \(2\Z\) undetermined. Let \(\Pz\) be the law of the arrows in the plane, the limit of the laws on the tori, and let \(\Ez\) be its expectation. Section~\ref{ssec:onelaw} contains the precise definition. We write \(h(x)\) for the height of the face that contains \(x\in\R^2\), and \(h_R(g)=\int h(Rz)\,g(z)\,\dd z\).

\paragraph{Split edges.} A \emph{split edge} is an edge whose two halves carry opposite arrows. If both halves point away from the midpoint, it is a \emph{source} and has the charge \(\sigma=1\). If both halves point towards the midpoint, it is a \emph{sink} and has the charge \(\sigma=-1\). The split edge itself has weight one, and at a vertex the ice rule and the weights refer to the half edges at this vertex. Along a small counterclockwise circle around a split edge the height increases by \(2\sigma\). For a finite set \(S\) of edges with charges and a function \(F\) of finitely many arrows let \(\zeta_{N,M}(S;F)\) be the sum of the weights times \(F\) over all configurations in which exactly the edges of \(S\) are split, with the given charges, divided by \(Z_{N,M}\). The limit in the plane is
\begin{equation}\label{eq:zetaplane}
 \zpl(S;F)=\lim_{N,M\to\infty}\zeta_{N,M}(S;F),
\end{equation}
where \(N,M\) are even and tend to infinity in any way, see Proposition~\ref{prop:planeF}. We write \(\zpl(S)=\zpl(S;1)\). It is zero unless \(S\) is \emph{neutral}, that is \(\sum\sigma_j=0\). The unit for split edges is
\begin{equation}\label{eq:beta}
 \beta(R)=\zpl(S)\ \text{ for a source and a sink on two vertical edges in one row at distance }\lfloor R\rfloor .
\end{equation}

\paragraph{Electric fields.} Let \(\lambda=\pi-\theta\in(0,\frac\pi3]\) and \(\eta=\tan\frac\lambda2\). At a vertex \(v\) let \(p,q\) be the two primal faces and \(d,f\) the two dual ones. Put \(\Ss_v=\frac12\bigl(h(d)+h(f)-h(p)-h(q)\bigr)\). Let \(\Rs_v=0\) if \(h(p)=h(q)\) and \(h(d)=h(f)\). These are the vertices of weight \(c\), and there \(\Ss_v=\pm1\). At all other vertices \(\Ss_v=0\), and exactly one of the two pairs of opposite faces has equal heights. We put \(\Rs_v=1\) if \(h(p)=h(q)\), and \(\Rs_v=-1\) if \(h(d)=h(f)\). The \emph{electric fields} of \cite{PeiEl,PeiE} are
\begin{equation}\label{eq:U}
 U_\pm(v)=\Rs_v\pm\ii\eta\,\Ss_v ,\qquad n(R)=\Ez\bigl[U_+(0)\,U_-(w_R)\bigr]^{1/2}>0,\quad w_R=(\lfloor R\rfloor,0).
\end{equation}
They are functions of the four arrows at \(v\).

\paragraph{Currents.} Let \(e_1,e_2\) be the unit vectors of \(\Z^2\). For a face \(f\), \(R\ge1\) and \(\varepsilon=\pm1\) let
\begin{equation}\label{eq:DJ}
\begin{gathered}
 D_x(f)=\frac R2\bigl(h(f+2e_1)-h(f)\bigr),\qquad D_y(f)=\frac R2\bigl(h(f+2e_2)-h(f)\bigr),\\
 J_\varepsilon(f)=\ii\sqrt{\frac{\pi\theta}2}\,\bigl(D_x(f)-\ii\varepsilon D_y(f)\bigr).
\end{gathered}
\end{equation}
The increments are taken along the straight segments from \(f\) to \(f+2e_i\). For a complex number or a point of the plane we write \(w_+=w\) and \(w_-=\bar w\), where \(\R^2=\C\).

\subsection{Results}\label{ssec:results}

Let
\begin{equation}\label{eq:charges}
 \qe=\sqrt K,\qquad\qm=\sqrt{\alpha/2},\qquad2\qe\qm=1 .
\end{equation}

\begin{main}[Joint limits]\label{thm:joint}
Let \(c\in[\sqrt3,2)\) be fixed. Let \(y_1,\dots,y_p\), \(z_1,\dots,z_k\), \(w_1,\dots,w_m\) be distinct points of \(\R^2\), and let \(\sigma_j,s_i,\varepsilon_a\in\{\pm1\}\). Let \(S_R\) consist of \(p\) split edges, horizontal or vertical, with charges \(\sigma_j\) and midpoints \(Ry_j+o(R)\). Let \(v_i=Rz_i+o(R)\) be vertices and \(f_a=Rw_a+o(R)\) faces. If \(\sum\sigma_j=0\) and \(\sum s_i=0\), then as \(R\to\infty\)
\begin{equation}\label{eq:joint}
\begin{aligned}
 &\beta(R)^{-p/2}\,n(R)^{-k}\,\zpl\Bigl(S_R;\prod_{i=1}^kU_{s_i}(v_i)\prod_{a=1}^mJ_{\varepsilon_a}(f_a)\Bigr)\\
 &\qquad\longrightarrow\ \prod_{j<l}|y_j-y_l|^{\alpha\sigma_j\sigma_l}\ \prod_{i<l}|z_i-z_l|^{2Ks_is_l}\ \prod_{i,j}\Bigl(\frac{z_i-y_j}{|z_i-y_j|}\Bigr)^{s_i\sigma_j}\\
 &\qquad\qquad\times\sum_{\cP}\ \prod_{\{a,b\}\in\cP}\frac{\one_{\{\varepsilon_a=\varepsilon_b\}}}{(w_a-w_b)_{\varepsilon_a}^2}\ \prod_{a\ \textup{single}}\Bigl(\sum_i\frac{\qe s_i}{(w_a-z_i)_{\varepsilon_a}}+\sum_j\frac{\varepsilon_a\,\qm\sigma_j}{(w_a-y_j)_{\varepsilon_a}}\Bigr).
\end{aligned}
\end{equation}
Here \(\cP\) runs over the partial pairings of \(\{1,\dots,m\}\), that is, the sets of disjoint pairs, and \(a\) is single if it is in no pair. If \(\sum\sigma_j\ne0\), the left side is zero. If \(\sum\sigma_j=0\) and \(\sum s_i\ne0\), it tends to zero. The convergence is uniform on compact sets of tuples of distinct points.
\end{main}

The first two products are the correlations of the magnetic and of the electric charges alone. The third one is the phase between the two kinds of charges. It depends on the directions of the vectors \(z_i-y_j\) and not on their lengths. The factors for the currents say that \(J_+\) and \(J_-\) are the two chiral currents of a free field: each has a double pole with itself and simple poles at the charges, and the limit is holomorphic in \(w_a\) if \(\varepsilon_a=1\) and antiholomorphic if \(\varepsilon_a=-1\).

At \(\Delta=-\frac12\) the unit \(\beta(R)\) is explicit. By \cite[Theorem~4]{PeiS} \(R^{2/3}\beta(R)\to A=\frac{9\,\Gamma(2/3)^2}{4\pi^{2/3}\,\Gamma(1/3)^2}\). So for \(c=\sqrt3\) we may replace \(\beta(R)^{-p/2}\) in \eqref{eq:joint} by \(A^{-p/2}R^{p/3}\). We do not know such a constant for \(n(R)\).

The second theorem describes the height as a random field in the presence of split edges. Let
\begin{equation}\label{eq:Kcov}
 \cov(z,z')=-\frac1{\pi\theta}\log|z-z'|,\qquad\cov(g,g')=\iint\cov(z,z')\,g(z)\,g'(z')\,\dd z\,\dd z' .
\end{equation}
The \emph{compact Gaussian field} \(H\) of \cite{PeiEl,PeiE} is determined by
\begin{equation}\label{eq:compact}
 \mathbf E\,\ee^{\ii H(g)}=\one_{\{\int g=0\}}\,\ee^{-\frac12\cov(g,g)}
\end{equation}
for all real bounded \(g\) with compact support and \(\int g\in\pi\Z\). It is a Gaussian free field with an independent uniform constant modulo \(2\). For a neutral set \(S=S_R\) of split edges as in Theorem~\ref{thm:joint} let \(\ES F=\zpl(S;F)/\zpl(S)\) be the expectation in the plane law with these split edges, and let
\begin{equation}\label{eq:WS}
 W_S(z)=\frac1\pi\sum_{j=1}^p\sigma_j\arg(z-y_j).
\end{equation}
This function is harmonic. Along a small counterclockwise circle around \(y_j\) it increases by \(2\sigma_j\), as the height does. So \(h(Rz)-W_S(z)\) is single valued away from the points \(y_j\), up to a constant and up to the effect of the distance between the split edges and the points \(Ry_j\), which is discussed in Section~\ref{sec:height}. If \(\int g\in\pi\Z\) and the support of \(g\) does not contain any \(y_j\), then \(\exp(\ii h_R(g)-\ii W_S(g))\), \(W_S(g)=\int W_Sg\), is well defined.

\begin{main}[The height near split edges]\label{thm:height}
Let \(c\in[\sqrt3,2)\) be fixed, let \(S_R\) be neutral and as in Theorem~\textup{\ref{thm:joint}}, and let \(\cO=\R^2\setminus\{y_1,\dots,y_p\}\).
\begin{enumerate}
\item[\textup{(a)}] For real smooth \(g\) with compact support in \(\cO\) and \(\int g\in\pi\Z\)
\begin{equation*}
 \ES\exp\bigl(\ii h_R(g)-\ii W_S(g)\bigr)\longrightarrow\one_{\{\int g=0\}}\,\ee^{-\frac12\cov(g,g)} .
\end{equation*}
\item[\textup{(b)}] There is a sign \(\varsigma\in\{\pm1\}\) that depends only on \(c\) with the following property. Let \(f_1,\dots,f_k\) be smooth with compact supports in \(\cO\), let \(s_i\in\{\pm1\}\), and let \(g_1,\dots,g_m\) be as in \textup{(a)} with \(\int g_a=0\). Then the vector
\begin{equation*}
 \Bigl(\varsigma\,n(R)^{-1}\!\int f_i(z)\,U_{s_i}(\lfloor Rz\rceil)\,\dd z\Bigr)_{i\le k},\qquad\bigl(h_R(g_a)-W_S(g_a)\bigr)_{a\le m}
\end{equation*}
converges in law under \(\ES\), with all moments, to \(\bigl(V_{s_i}(f_i\,\ee^{\ii s_i\pi W_S})\bigr)_{i\le k}\), \(\bigl(H(g_a)\bigr)_{a\le m}\).
\end{enumerate}
\end{main}

Here \(\lfloor x\rceil\) is the vertex nearest to \(x\), and \(V_{\pm}(f)\) is the renormalized exponential \(\int f\,\ee^{\pm\ii\pi H}\) of \cite{PeiEl,PeiE}, whose definition is recalled in \inp{E6} of Section~\ref{ssec:quoted}. The function \(\ee^{\ii\pi W_S}\) is single valued on \(\cO\). So near split edges the height is the sum of the compact Gaussian field and the harmonic function \(W_S\). Theorem~\ref{thm:height}(a) and the case \(k=0\) of Theorem~\ref{thm:joint}, which is Theorem~\ref{thm:cur}, do not use the scaling limits of \(U_\pm\), see Section~\ref{ssec:inputs}.

The limits in Theorem~\ref{thm:joint} are correlations of a conformal field theory, the compactified free field or compact boson. The third theorem says in which sense the three kinds of fields generate it.

\begin{main}[The compact boson]\label{thm:boson}
Let \(\langle\cdot\rangle\) be the right side of \eqref{eq:joint}, as a function of words in letters \(E_s(z)\), \(M_\sigma(y)\) and \(J_\varepsilon(w)\) at distinct points, and zero for words that are not neutral. For \(\gamma=(e,m)\in\Z^2\) let \(q_\gamma=\qe e+\qm m\) and \(\tilde q_\gamma=\qe e-\qm m\).
\begin{enumerate}
\item[\textup{(a)}] Consider a cluster of letters \(E_s\), \(M_\sigma\) of total charge \(\gamma\) at the points \(z+tu_i\), divided by the product of the factors between its own letters. As \(t\to0\) its correlations with other letters and clusters at distinct points converge. The limit does not depend on the number, the kinds and the positions \(u_i\) of the letters. Up to a constant phase it defines a field \(V_\gamma(z)\) with the conformal weights \((\frac12q_\gamma^2,\frac12\tilde q_\gamma^2)\) and the spin \(em\).
\item[\textup{(b)}] Finite linear combinations of clusters of charge \(\gamma\), divided by powers of \(t\), have limits that span the Fock space of two commuting oscillator algebras over \(V_\gamma\), with its standard pairing.
\item[\textup{(c)}] The expansions of clusters in these limits converge absolutely in correlations if the clusters lie in disjoint discs. The modes of \(T=\frac12{:}J_+J_+{:}\) and of \(\overline T=\frac12{:}J_-J_-{:}\) satisfy the relations of the Virasoro algebra with central charge one.
\item[\textup{(d)}] \(J_+\) and \(J_-\) are the two chiral currents of this theory. They have the residues \(q_\gamma\) and \(\tilde q_\gamma\) at \(V_\gamma\), and they are limits of linear combinations of clusters \(E_+E_-\) and the identity, divided by \(t\).
\end{enumerate}
In all of this the limit \(R\to\infty\) is taken first, and then the clusters shrink.
\end{main}

The phase in (a) is chosen in Section~\ref{ssec:clusters}, and a precise version of (b) is Proposition~\ref{prop:fock}.

\subsection{The XXZ chain}\label{ssec:chain}

The six-vertex model with these weights describes the ground state of the spin-\(\frac12\) chain
\begin{equation}\label{eq:Ham}
 \cH_N=\sum_{j\in\Z/N\Z}\bigl(S^x_jS^x_{j+1}+S^y_jS^y_{j+1}+\Delta'S^z_jS^z_{j+1}\bigr),\qquad\Delta'=-\Delta\in[\tfrac12,1),
\end{equation}
where \(S^x,S^y,S^z\) are the spin matrices with eigenvalues \(\pm\frac12\) and \(S^\pm=S^x\pm\ii S^y\). Let \(\langle\cdot\rangle_N\) be the expectation in the lowest state with \(\sum_jS^z_j=0\) for even \(N\), and let \(\langle\cdot\rangle\) be its limit as \(N\to\infty\) through even numbers. For all local observables the limit exists, by the results of Kozlowski \cite{Koz} and by \cite[Theorem~1.1]{Ryan}. For integers \(r\ge1\) let
\begin{equation}\label{eq:ttz}
 t(r)=(-1)^r\langle S^+_0S^-_r\rangle,\qquad t_z(r)=(-1)^r\langle S^z_0S^z_r\rangle .
\end{equation}
We have \(t(r)=\beta(r)\), and \cite[Theorem~1]{PeiS} describes the correlations of spin flips \(S^\pm\) at large distances. The next theorem describes the staggered part of the correlations of \(S^z\), and their correlations with spin flips. The number \(\eta=\tan\frac\lambda2\) in it is \(\tan(\frac12\arccos\Delta')\).

\begin{main}[The XXZ chain]\label{thm:chain}
Let \(\frac12\le\Delta'<1\) be fixed.
\begin{enumerate}
\item[\textup{(a)}] For a vertex \(v\) let \(F_v\) be the number of up arrows minus the number of down arrows on the two vertical edges at \(v\). For all \(r\ge1\)
\begin{equation}\label{eq:tzidentity}
 t_z(r)=\frac1{8\eta^2}\Bigl(\Ez[U_+(0)U_-(w_r)]-\Ez[U_+(0)U_+(w_r)]\Bigr)+\frac{(-1)^r}{16}\,\Ez[F_0F_{w_r}] .
\end{equation}
The first term is nonnegative, and \(|\Ez[F_0F_{w_r}]|\le Cr^{-2}(\log r)^2\) for \(r\ge2\). As \(r\to\infty\),
\begin{equation}\label{eq:tzlimit}
 \frac{t_z(r)}{n(r)^2}\longrightarrow\frac1{8\eta^2} .
\end{equation}
So \(t_z(r)>0\) for large \(r\), \(t_z(r)=r^{-2K+o(1)}\), and \(t_z(\lfloor\rho r\rfloor)/t_z(r)\to\rho^{-2K}\) for every \(\rho>0\). If \(\Delta'>\frac12\), then for large \(r\) the quotient of \(t_z(r)\) and \(\pi_2(1,r)\,\mathrm{mx}(1,r)\) is bounded from above and below, where \(\pi_2\) and \(\mathrm{mx}\) are the two-arm probability and the mixing rate of the critical random-cluster model with \(\sqrt q=2\Delta'\), see \cite[Section~1.2]{PeiE}.
\item[\textup{(b)}] Let \(y_1,\dots,y_p,w_1,\dots,w_m\) be distinct real numbers, \(\sigma_j\in\{\pm1\}\), and let \(x_j\) and \(x_a'\) be integers with \(x_j/R\to y_j\) and \(x_a'/R\to w_a\). If \(\sum\sigma_j=0\) and \(m\) is even, then as \(R\to\infty\) through the integers
\begin{equation}\label{eq:chainjoint}
\begin{aligned}
 &t(R)^{-p/2}\,t_z(R)^{-m/2}\ \prod_{j}(-1)^{x_j}\prod_a(-1)^{x_a'}\,\Bigl\langle\prod_{j=1}^pS^{\sigma_j}_{x_j}\prod_{a=1}^mS^z_{x_a'}\Bigr\rangle\\
 &\qquad\longrightarrow\ 2^{-m/2}\prod_{j<l}|y_j-y_l|^{\sigma_j\sigma_l/(2K)}\ \prod_{a,j}\sgn(w_a-y_j)\sum_{\substack{s\in\{\pm1\}^m\\ \sum s_a=0}}\ \prod_{a<b}|w_a-w_b|^{2Ks_as_b} .
\end{aligned}
\end{equation}
If \(\sum\sigma_j\ne0\) or \(m\) is odd, the expectation on the left is zero for all distinct sites. The convergence is uniform on compact sets of tuples of distinct numbers.
\end{enumerate}
\end{main}

Here \(\sgn(w_a-y_j)\) is the phase of Theorem~\ref{thm:joint} on a line. So every \(S^z\) sees a factor \(-1\) for each spin flip on its right. As \(p\) is even, counting the flips on the left gives the same sign. The sign says that a spin flip shifts the staggered order by one site. Apart from it the flips and the \(S^z\) are independent to leading order. In the plane this is not so, because there the phase depends on the signs \(s_i\). Theorem~\ref{thm:chain}(a) uses directly only \cite{PeiT} and \cite{PeiEl,PeiE,PeiET}. The paper \cite{PeiET} also uses facts from \cite{PeiS}. No other proof in this paper uses Theorem~\ref{thm:chain} or Section~\ref{sec:chain}.

\subsection{Background}\label{ssec:background}

\paragraph{The height and its derivatives.} The Gaussian limit of the height without charges was proved by Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM} in our range, in \cite{OAI225} for all \(0<c\le2\), and in simply connected domains by Averous, Duminil-Copin, He, Lammers and Manolescu \cite{ADHLM}. Products of increments of the height between separated points, without charges, are treated in \cite{OAI225,OAI233}. Increments over a bounded number of lattice steps are more difficult, because they contain a staggered part. For weak interaction Giuliani, Mastropietro and Toninelli \cite{GMTa,GMT} and Falco \cite{Fal} proved the asymptotics of such correlations with both parts, by renormalization group methods. Our currents are increments over two steps, in which the staggered part cancels to leading order.

\paragraph{Charges.} For the electric operators in our range see \cite{PeiEl,PeiE,PeiET} and the references there, and for the magnetic ones \cite{PeiS}. Kadanoff and Brown \cite{KB} described correlations on the critical lines of the Baxter and Ashkin--Teller models by the spin-wave and vortex operators of the Gaussian model. At the free-fermion point Dub\'edat \cite[Theorems~24 and~28]{Dim} proved the electric and the magnetic formulas for dimers and remarked that his method also gives mixed correlations. In \cite[Theorem~4]{DubI} he proved a mixed formula for the spins and disorders of the critical Ising model. Ciucu \cite{Ciu1} found the mean field of the dimers around holes, which is the electrostatic field of the charges. For correlations of the Ising model with several kinds of fields in planar domains and their relation to the compactified free field see \cite{CHI,BIVW}. Dub\'edat \cite[pp.~21--22]{Dub} describes the split edges as magnetic charges and states the convergence of the height on the torus to the compactified free field as the main conjecture on the model. In \cite{PeiD} we proved the form of the limit in Theorem~\ref{thm:height}(a) for two split edges and \(1\le c\le\sqrt2\), under hypotheses. At \(\Delta=-1\) Chen, Xia and Zhou \cite[Theorem~1.4]{CXZ} proved the Gaussian limit of a six-vertex height on the double cover of the plane that is branched at two points. Around these points the height changes its sign, while around our split edges it increases by \(\pm2\). We know of no earlier proof of mixed electric-magnetic correlations for a lattice model that is neither Gaussian nor a free-fermion model.

\paragraph{Conformal field theories from lattice models.} The compactified free field is known as the limit of dimer models on the torus and on other surfaces \cite{Dim,DG,Bas1,Bas2}. In the continuum it is constructed with both kinds of charges in \cite{GKR}, and as a full vertex algebra in \cite{Mor}. Hongler, Kyt\"ol\"a and Viklund \cite{HKV} constructed an action of the Virasoro algebra on local fields of the discrete Gaussian free field and of the Ising model. For the gradient of the discrete Gaussian free field \cite{ABK} and for the critical Ising model \cite{CIK} statements are known that are stronger than Theorem~\ref{thm:boson} in one respect: all local fields of the lattice model, namely the polynomials in the gradient and in the spins, correspond to states of the limit theory. For the Gaussian field these states have no charge. Here we only show that the limits of three kinds of fields generate the compact boson.

\paragraph{The chain.} The description of the chain by a free field and the exponents \(1/(2K)\) and \(2K\) are due to Luther and Peschel \cite{LP} and Haldane \cite{Hal80,Hal}. The amplitudes of the leading terms were predicted by Lukyanov and Zamolodchikov \cite{LZ} for \(S^\pm\) and by Lukyanov \cite{Luk} for the staggered part of \(S^z\), see also \cite{LT}. For products of any number of local operators Kitanine, Kozlowski, Maillet and Terras \cite[(3.15), (4.3)]{KKMT} derived the asymptotics from assumptions on the spectrum and on the matrix elements, for the chain in a magnetic field. At zero field, with \(Z^2=K\) in their notation and the spin jumps of \(S^\pm\) and \(S^z\), the leading nonvanishing terms of their formula give the right side of \eqref{eq:chainjoint}, including the sign. Kozlowski and Maillet \cite{KM} derived from similar assumptions a description of the local operators by vertex operators of a free boson. For the correlation of two \(S^z\) in a magnetic field see also \cite{KKMST}. At \(\Delta'=0\) the asymptotics of the transverse correlation is due to McCoy \cite{McCoy}. For weak interaction the exponents and the staggered part of the correlation of \(S^z\) were obtained rigorously in \cite{BM,BFM}. For the transverse correlations in our range see \cite{Ryan,PeiS}. For \(\frac12\le\Delta'<1\) we know of no earlier proof of the exponent in Theorem~\ref{thm:chain}(a) or, for \(m\ge2\), of the limit in Theorem~\ref{thm:chain}(b). Ryan \cite[Theorem~1.2(1)]{Ryan} states the asymptotics \(-1/(4\pi\theta r^2)\) for \(\langle S^z_0S^z_r\rangle\) in the range \(\frac12\le\Delta'\le1\). For \(\Delta'<1\) this is, by Theorem~\ref{thm:joint}, the term that remains in averages over neighbouring sites. By Theorem~\ref{thm:chain}(a) there is also a staggered term, and it is larger for \(\frac12\le\Delta'<1\).

\subsection{Outside inputs}\label{ssec:inputs}

The proofs use the papers \cite{PeiT} on the height on the torus, \cite{PeiS} on split edges, and \cite{PeiET} on the scaling limits of the electric fields. From \cite{PeiEl} (for \(c=\sqrt3\)) and \cite{PeiE} (for \(\sqrt3<c<2\)) we take the definition of the fields, exact formulas for their pair correlation, and some facts on the height whose proofs use no scaling limit of the fields. The main statements that we use are listed in Section~\ref{ssec:quoted}, a few more on one split edge in Section~\ref{sec:height}, and two on the pair of electric fields in Section~\ref{ssec:twosites}. The others are cited where they are used. None of these five papers has been refereed. Table~\ref{tab:inputs} lists the recent results of other authors, and further results of the author, on which they rest. We use two of them also directly, namely \cite[Theorem~2.5 and~(29)]{ADHLM} in Section~\ref{ssec:equation} and the value of the variance from \cite[Theorem~1.1]{OAI225} in \inp{E4}. The papers \cite{PeiEl,PeiE,PeiET} also use published results on the random-cluster model and on percolation, which these three papers list.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
source & what is used & where it enters\\
\midrule
\cite{OAI225} & Gaussian limit of the height in the plane, with moments & all theorems\\
\cite{DKLM} & value of the variance; level lines and the plane limit & all theorems\\
\cite{PeiU} & uniqueness of the plane law & all theorems, through the quoted papers\\
\cite{ADHLM} & approximate independence and approximate harmonicity & all theorems\\
\cite[Lemma~2.2]{PeiN} & few loops cross an annulus, from box crossings & \inp{E4} and \inp{E7} for \(c>\sqrt3\), and \cite{PeiET}, so all theorems\\
\cite{PeiO} & a matrix element on odd rings & only for the constant of \(\beta\) at \(c=\sqrt3\)\\
\midrule
\cite{PeiET} & scaling limits of \(U_\pm\) in the plane, with bounds & only results with \(U_\pm\)\\
\cite[Theorem~1.1]{PeiN} & the exponents of the nesting of loops & the same, through \cite{PeiET}\\
\bottomrule
\end{tabular}
\caption{Recent results on which this paper rests, directly or through the quoted papers. All of them are preprints that have not been refereed. In this table Theorem~\ref{thm:boson} is not counted, because it is a statement about the explicit limits.}
\label{tab:inputs}
\end{table}

\paragraph{Results without electric fields.} The lower part of the table enters only through the statements \inp{E1} to \inp{E3} and \inp{E5} of Section~\ref{ssec:quoted} and, for the size in Theorem~\ref{thm:chain}(a), through \cite[Lemma~8.7]{PeiET}. So Theorem~\ref{thm:height}(a) and Theorem~\ref{thm:joint} for \(k=0\) do not use the scaling limits of \(U_\pm\). We state the case \(k=0\) as Theorem~\ref{thm:cur}, with a complete proof in Sections~\ref{sec:prelim} to~\ref{sec:currents}.

\paragraph{Status.} We checked the proofs of the statements that we use from \cite{OAI225,DKLM,ADHLM} with AI assistance, and no human has refereed those checks. The theorems above are stated without conditions on this basis. The checks do not replace peer review.

A public audit of the \mbox{OpenAI} release \cite{Jardine}, carried out with AI agents, lists the manuscript \cite{OAI225} with the result ``no gap found''. It adds two minor notes. Some analytic steps in Sections~4 and~5 are written as sketches, which a referee would ask to see in full, and at \(c=2\) one identification of limits is not spelled out. The audit also names the parts that it did not check line by line, among them the estimates of Section~3 and the probabilistic argument of Section~7.

\paragraph{The first version.} In the first version of this paper the statements \inp{E1} to \inp{E3} and \inp{E5} were quoted from \cite{PeiEl,PeiE}. The proofs in these two papers use the convergence of interfaces and loops of the random-cluster model from the \mbox{OpenAI} manuscript \cite{OAI223a}, and for \(c>\sqrt3\) also \cite{OAI223b,PeiMix}. The audit \cite{Jardine} concludes that the main theorem of \cite{OAI223a} is not established by the proof as written. Of the AI readers who examined this objection for us, the first two agreed with the audit. The later ones did not, and neither do we, for the reasons given in \cite{PeiP}. The point is disputed. The present version takes these statements from \cite{PeiET}, whose proofs for \(c<2\) use none of the manuscripts \cite{OAI223a,OAI223b} and \cite{PeiMix}. So no theorem of this paper depends on a disputed statement. The theorems are the same as in the first version, and so are their proofs, apart from the sources of these four statements and of the size in Theorem~\ref{thm:chain}(a), the value \(q=8\) in \inp{E5}, and one passage on the plane law in the proof of Lemma~\ref{lem:onelaw}.

\subsection{What is not proved}\label{ssec:notproved}

We say nothing about \(c=2\) or about \(c<\sqrt3\). All constants depend on \(c\), and we give no rates of convergence. We do not prove that \(R^{\alpha}\beta(R)\) or \(R^{2K}n(R)^2\) converge, except for \(\beta\) at \(c=\sqrt3\). The points in Theorem~\ref{thm:joint} have distances of order \(R\), and their number is fixed. Increments over one lattice step have a staggered part, which we determine only in Section~\ref{sec:chain}. We treat electric fields only in the plane. Their correlations on tori are found in \cite{PeiET}, but for \(c<2\) not together with split edges. We do not treat fields with half of our charges.

In Theorem~\ref{thm:boson} the limit \(R\to\infty\) is taken before the clusters shrink. We do not show that lattice clusters with a diameter of smaller order than \(R\) converge to fields of charge \((e,m)\). We construct no lattice version of the stress tensors, and we do not describe all local functions of the arrows. The second direction of the lattice corresponds to powers of the transfer matrix and not to the time evolution of the chain. So our results contain no correlations of the chain at different times.

\subsection{Outline of the proof}\label{ssec:outline}

\emph{A cut tree} (Section~\ref{sec:words}). The model is reflection positive with respect to horizontal, vertical and diagonal lines. If the letters of a word lie in small discs, we separate them by such reflections. The Cauchy--Schwarz inequality bounds the word by a product of powers of other words. Most of them, counted with these powers, contain only reflected copies of one letter, and the known results cover them. The remaining ones have a small total power, and rough bounds are enough. With this we prove three facts. All words at macroscopic distances are bounded uniformly in \(R\). An event that depends on arrows away from the split edges and has a small probability without split edges has a small probability near them. And moments of averages of the height and of \(U_\pm\) stay bounded near split edges.

\emph{The height near split edges} (Section~\ref{sec:height}). The height is approximately harmonic. This gives an equation for its characteristic function in the presence of split edges, and the equation has the solution of Theorem~\ref{thm:height}(a), if no additional harmonic function appears that is singular at a split edge or at infinity. At infinity this follows from a reflection. Near a split edge we compare with the law on a cylinder with one split edge, which is known from \cite{PeiS}.

\emph{Currents} (Section~\ref{sec:currents}). An increment over two steps is not a smooth average. We compare it with averages of increments over larger and larger distances. Reflections in diagonal lines show that the differences are summable, and the total error is small compared with the main term. This reduces the currents to the smooth averages of Section~\ref{sec:height}.

\emph{Electric fields} (Section~\ref{sec:electric}). By \cite{PeiET} averages of \(U_\pm\) are close, without split edges, to averages of the exponential of a smooth mean of the height. The second fact above shows that they are close also near split edges. There the height is the free field plus the function \(W_S\), and this produces the phases. A second application of the cut tree replaces averages by points.

\emph{The compact boson} (Section~\ref{sec:boson}). The limits are explicit. We write clusters as coherent vectors in a Fock space and read off the statements of Theorem~\ref{thm:boson}.

\emph{The chain} (Section~\ref{sec:chain}). The operator \((-1)^xS^z_x\) is a multiple of \(U_+-U_-\) plus an increment of the height that is smaller. This gives Theorem~\ref{thm:chain}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions and notation}\label{ssec:conv}

Vertices are the points of \(\Z^2\), and faces are identified with their centres, the points of \((\Z+\frac12)^2\). A distance between lattice objects is in the sup norm unless we say otherwise, \(|\cdot|\) is the Euclidean norm, and \(Q_r(x)=x+[-r,r]^2\). A split edge is placed at its midpoint. The \emph{type} of a vertex \((x_1,x_2)\) is the parity of \(x_1+x_2\). So all translations by vectors \((n_1,n_2)\) with \(n_1+n_2\) even preserve the types, and they also preserve the colours of the faces. The letters \(C,a\) stand for positive constants that may change from line to line and depend on \(c\).

A \emph{local function} is a bounded complex function of the arrows on finitely many edges. If split edges are present, it may depend on the arrows of the half edges. The height is determined by the arrows up to a constant. In the presence of split edges we use it only in simply connected sets of faces that do not surround them, where it is single valued up to a constant, or through differences along given paths.

The proofs combine statements from papers with different notation. Table~\ref{tab:notation} fixes ours.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Here & Meaning & In the earlier papers\\
\midrule
\(p\), \(k\), \(m\) & numbers of split edges, electric fields and currents & \(p\) in \cite{PeiS}, \(k\) in \cite{PeiEl,PeiE}\\
\(K=\frac\pi{2\theta}=\frac1{2\alpha}\) & Luttinger parameter, and dimension of \(U_\pm\) & \(K\) in \cite{PeiT,PeiS,PeiET}, \(x_{\mathrm e}\) in \cite{PeiE}, \(\frac34\) in \cite{PeiEl}\\
\(\cov(z,z')\) & \(-\frac1{\pi\theta}\log|z-z'|\), the covariance of the height & \(K(z,z')\) in \cite{PeiEl,PeiE}\\
\(\qe=\sqrt K\), \(\qm=\sqrt{\alpha/2}\) & units of electric and magnetic charge, \(2\qe\qm=1\) & \\
\(W_s(v)\) & \(n(R)^{-1}U_s(v)\) & \\
\(\beta(R)\) & correlation of the reference pair of split edges & \(\beta(R)\) in \cite{PeiS}\\
\(\Lw(\mathbf w)\) & normalized correlation of a word, \eqref{eq:Lw} & \\
\(\Rf\) & reflection, reversal of all arrows, conjugation & \(\vartheta\) in \cite{PeiS}, without conjugation\\
\(\mathsf E^{R,t}_s(f)\) & averaged exponential of a smooth mean of the height & \(\Theta^{R,t}_s(f)\) in \cite{PeiEl,PeiE,PeiET}\\
\bottomrule
\end{tabular}
\caption{Notation, and the notation of the papers from which statements are quoted.}
\label{tab:notation}
\end{table}

\subsection{What is quoted}\label{ssec:quoted}

We refer to the numbered statements of \cite{PeiT} and \cite{PeiS} by their numbers with the letters T and S. So Theorem~S3 is \cite[Theorem~3]{PeiS}. Some formulas are displayed inside a proof of these papers and are not part of a statement. When we use such a formula, we say so.

\paragraph{Split edges.} By Theorem~S3(a) the correlations \(\zeta_{N,M}(S)\) converge to \(\zpl(S)\) as \(N,M\to\infty\) through even numbers in any way. By Theorem~S3(b) \(\beta\) is regularly varying with index \(-\alpha\). Since \(\alpha<1\) and \(0<\beta(r)\le1\), Potter's bounds give
\begin{equation}\label{eq:betagrowth}
 \beta(n)\le C\Bigl(\frac Rn\Bigr)^2\beta(R)\quad(1\le n\le R),\qquad\text{in particular}\quad\beta(R)\ge aR^{-2}.
\end{equation}
Theorem~S3(c) is the case \(k=m=0\) of Theorem~\ref{thm:joint}. The convergence in it is uniform on compact sets of configurations of distinct points. Indeed, if it were not, there would be configurations that converge to distinct points along which it fails. In particular, for every compact set \(\mathcal A\) of \(p\)-tuples of distinct points there are \(C\) and \(R_0\) such that
\begin{equation}\label{eq:markbound}
 \zpl(S_R)\le C\beta(R)^{p/2}\qquad(R\ge R_0)
\end{equation}
for all sets \(S_R\) of split edges whose midpoints divided by \(R\) are in \(\mathcal A\). For a neutral set also \(\zpl(S_R)\ge C^{-1}\beta(R)^{p/2}\).

Let \(\Phi(n)\) be the correlation of a source and a sink on vertical edges in one column at distance \(n\) on the torus with \(4q_0n\) columns and \(2n\) rows, where \(q_0\) is the integer of Proposition~S4.1. The proof of Theorem~S3 shows that \(\beta(R)/\Phi(R)\) converges to a positive number.

We also use Lemma~S3.1. It holds on every quotient of \(\Z^2\) by a lattice of translations for which each vertex has four distinct edges. Part (a) says that \(\zeta(S)\le1\) for all \(S\). By part (c) an \emph{incident move}, which moves a split edge of a pair to another edge with a common vertex, changes the correlation of the pair at most by a factor \(5\).

\paragraph{The height without charges.} From \cite{PeiT} we use the following.
\begin{description}
\item[\inp{V1}] \emph{Low spectrum and one vacuum} (Theorems~T1 to~T3, Proposition~T6.1). Let \(T=\bigoplus_kT_k\) be the row-to-row transfer matrix on rows of \(N\) vertical arrows, with the largest eigenvalues \(\Lambda_k\). The numbers \(-N\log(|\lambda|/\Lambda_k)\), over the eigenvalues \(\lambda\ne0\) of \(T_k\), converge with multiplicity to \(\frac{\pi^2j^2}\theta+2\pi\sum_{r\ge1}r(n^+_r+n^-_r)\) with \(j\in\Z\) and \(n_r^\pm\in\Z_{\ge0}\). The sign of \(\lambda\) is \((-1)^j\), and the translation by one site has the eigenvalue \((-1)^j\ee^{2\pi\ii(jk+\ell)/N}\) with \(\ell=\sum_rr(n_r^+-n_r^-)\). Also \(\Lambda_k^N/\Lambda_0^N\to\ee^{-\theta k^2}\). For even \(M\) with \(M/N\to\tau\) the traces \(\Lambda_0^{-M}\Tr T^M\) converge to the sum of the limits of the \(|\lambda/\Lambda_0|^M\). For large even \(N\) and with \(v_0\) the positive unit eigenvector for \(\Lambda_0\), \(\|(T/\Lambda_0)^l-\langle v_0,\cdot\rangle v_0\|_1\le C\ee^{-al/N}\) for \(l\ge T_0N+2\), and \(\|T\|=\Lambda_0\).
\item[\inp{V2}] \emph{Height gap} (Proposition~T3.3). For a box \(Q\) of side \(s\) let \(\cD(Q)\) be the maximum of \(\min_Ah-\max_Bh\) over all pairs of paths \(A,B\) of adjacent faces in \(Q\) of diameter at least \(s/16\). There is an absolute \(s_0>0\) such that \(\PP_{N,M}(\cD(Q)\ge t)\le C\ee^{-at}\) for \(N,M\) even and \(s\le s_0\min(N,M)\). The constants do not depend on \(N\) and \(M\).
\item[\inp{V3}] \emph{The plane law} (Lemma~T\,A.3). We state it in Section~\ref{ssec:onelaw}.
\item[\inp{V4}] \emph{The variogram.} Let \(\mathsf V(u)=\Ez[(h(x+u)-h(x))^2]\) for \(u\in\Z^2\). The proof of Theorem~T6(b) shows in the displayed formulas (T10.11) and (T10.12) that, for \(u_R,u_R'\in\Z^2\) at bounded distance from \(Ru\) and \(Ru'\),
\begin{equation}\label{eq:Vratio}
 \mathsf V(u_R)-\mathsf V(u_R')\longrightarrow\frac2{\pi\theta}\log\frac{|u|}{|u'|}\qquad(R\to\infty),
\end{equation}
uniformly for \(u,u'\) in compact subsets of \(\R^2\setminus\{0\}\), and that
\begin{equation}\label{eq:Vdom}
 \bigl|\mathsf V(u)-\mathsf V(\lfloor R\rfloor e_1)\bigr|\le C\Bigl(1+\log A+\log^+\frac R{|u|}\Bigr)\qquad(1\le|u|\le AR,\ A\ge1,\ R\ge1).
\end{equation}
\end{description}
In Section~\ref{sec:height} we use further statements about the height near one split edge. They are recalled there.

\paragraph{Electric fields.} The functions \(U_\pm\) and the number \(n(R)\) were introduced in \cite{PeiEl}, for \(c=\sqrt3\), and in \cite{PeiE}, for \(\sqrt3<c<2\). The paper \cite{PeiET} uses the same definitions and treats both cases together. We use the following statements. Let \(\lfloor x\rceil\) be the vertex nearest to \(x\). For bounded \(g\) with compact support let \(h_R(g)=\int h(Rz)g(z)\,\dd z\). If \(\int g=0\) this is well defined, and if \(\int g\in\pi\Z\) then \(\ee^{\ii h_R(g)}\) is well defined, because \(h\) is determined up to an even constant.
\begin{description}
\item[\inp{E1}] \(n(R)=R^{-K+o(1)}\). For vertices \(v_i=Rz_i+o(R)\) of any types with distinct limits \(z_i\),
\begin{equation*}
 \Ez\prod_{i=1}^kW_{s_i}(v_i)\longrightarrow\one_{\{\sum s_i=0\}}\prod_{i<l}|z_i-z_l|^{2Ks_is_l}.
\end{equation*}
\item[\inp{E2}] For every \(\varepsilon>0\) there is \(C_\varepsilon\) such that for all \(k\ge2\), \(R\ge1\) and all vertices, not necessarily distinct,
\begin{equation*}
 \Bigl|\Ez\prod_{i=1}^kW_{s_i}(v_i)\Bigr|\le C_\varepsilon^k\prod_{i=1}^k\Bigl(\frac R{\max(d_i,1)}\Bigr)^{K+\varepsilon},\qquad d_i=\min\bigl(R,\min_{j\ne i}|v_i-v_j|\bigr).
\end{equation*}
\item[\inp{E3}] Let \(|f|\le1\) with support in a disc of radius one, and \(W_s(f)=\int f(z)W_s(\lfloor Rz\rceil)\,\dd z\). Then \(\Ez|W_s(f)|^{2j}\le(Cj)^{2j}\) for all \(j\ge1\) and \(R\ge1\).
\item[\inp{E4}] Let \(g\) be smooth, \(g_R\to g\) uniformly, all with supports in one disc, and \(\int g_R=\int g\in\pi\Z\). Then \(\Ez\,\ee^{\ii h_R(g_R)}\to\one_{\{\int g=0\}}\ee^{-\frac12\cov(g,g)}\).
\item[\inp{E5}] There are a sign \(\varsigma\in\{\pm1\}\), a compactly supported smooth probability density \(\rho\) on \(\R^2\) with \(\rho(x)=\frac1q\sum_{j=1}^qb(x-\frac12\ee^{2\pi\ii j/q})\), where \(b\) is radial and \(q=8\), and lattice versions \(\rho_w^{T}\) of its images under \(x\mapsto w+Tx\), with the following property. Put
\begin{equation*}
 \mathsf E_s^{R,t}(f)=C_\rho^{-1}t^{-K}\int f(z)\,\exp\Bigl(\ii s\pi\int h\,\rho^{tR}_{\lfloor Rz\rceil}\Bigr)\dd z,\quad\log C_\rho=K\iint\log|x-y|\,\rho(x)\rho(y)\,\dd x\,\dd y .
\end{equation*}
For bounded \(f\) with compact support \(\lim_{t\downarrow0}\limsup_{R\to\infty}\Ez|\varsigma W_s(f)-\mathsf E^{R,t}_s(f)|^2=0\). In \(\rho^T_w\) the bumps have the scale \(T\), and their centres are the faces nearest to the points \(w+\frac T2\ee^{2\pi\ii j/q}\).
\item[\inp{E6}] Let \(H\) be the compact Gaussian field \eqref{eq:compact}. For bounded \(f\) with compact support the limit
\begin{equation*}
 V_s(f)=\lim_{t\downarrow0}C_\varrho^{-1}t^{-K}\int f(z)\,\ee^{\ii s\pi H(\varrho^t_z)}\,\dd z
\end{equation*}
exists in \(L^2\) and does not depend on the bounded, compactly supported probability density \(\varrho\). Here \(\varrho_z^t\) is the image of \(\varrho\) under \(x\mapsto z+tx\). If \(f_1,\dots,f_k\) are bounded with disjoint compact supports and \(\sum s_i=0\), then \(\mathbf E\prod_iV_{s_i}(f_i)=\int\prod_if_i(x_i)\prod_{i<l}|x_i-x_l|^{2Ks_is_l}\,\dd x\). All moments of \(V_s(f)\) are finite. If \(\sum s_i\ne0\) the expectation is zero.
\item[\inp{E7}] For every disc \(D\) and \(\mu\ge0\) there is \(C\) such that \(\Ez\,\ee^{\mu|h_R(g)|}\le C\) for all \(R\ge1\) and all real \(g\) with \(|g|\le1\), support in \(D\) and \(\int g=0\).
\end{description}
The sources are the following. From \cite{PeiET} we take \inp{E1} (Theorem~4(i),(ii)), \inp{E2} (Lemma~8.4), \inp{E3} (Lemma~8.5) and \inp{E5} (Lemma~8.10). The others are, in the order \cite{PeiE} and \cite{PeiEl}, Lemmas~4.2 and~4.2 for \inp{E4}, and Lemmas~12.5 and~11.5 and the text before them for \inp{E6}. The bounds for \inp{E7} are those of Lemmas~12.4 and~11.4. These lemmas are stated for one fixed \(g\), but their proofs use \(g\) only through \(\sup|g|\) and its support, and this gives the uniform statement. The last sentence of \inp{E6} follows from \eqref{eq:compact}, because the law of \(H\) is invariant under the addition of a constant.

The statements do not all have the same inputs, see Section~\ref{ssec:inputs}. The proofs of \inp{E4}, \inp{E6} and \inp{E7} use no scaling limit of \(U_\pm\). In \inp{E4} we take the value of the variance from \cite[Theorem~1.1]{OAI225} for all \(c\). In \cite{PeiEl} it is derived in another way, which we do not use.

\subsection{Local functions in the presence of split edges}\label{ssec:planeF}

For a finite set \(S\) of split edges on \(\TT_{N,M}\) and a local function \(F\) let \(\zeta_{N,M}(S;F)\) be the sum of the weights times \(F\) over all configurations with the split edges \(S\), divided by \(Z_{N,M}\). In \cite{PeiS} the plane limit is stated for \(F=1\). The proof gives more.

\begin{proposition}\label{prop:planeF}
For every \(S\) and every local function \(F\) the numbers \(\zeta_{N,M}(S;F)\) converge to a limit \(\zpl(S;F)\) as \(N,M\to\infty\) through even numbers in any way. More precisely, there are \(C,a>0\) with the following property. Let \(\TT^0,\TT^1\) be two tori with even sides at least \(L\). Let \(S\) be neutral, and let \(S\) and the arrows on which \(F\) depends lie in \(Q_{r_0/2}(0)\). Let \(B\ge2\), \(r_0\ge R_B\) and \(J\ge1\), where \(J\) is the largest integer with \(8\cdot16^Jr_0\le s_0L/2\). Then for \(|F|\le1\)
\begin{equation}\label{eq:twotoriF}
 \bigl|\zeta_{\TT^0}(S;F)-\zeta_{\TT^1}(S;F)\bigr|\le4\varrho_B^{J/2}\bigl(\zeta_{\TT^0}(S)+\zeta_{\TT^1}(S)\bigr)+C\ee^{-aB}\,\mathfrak m .
\end{equation}
Here \(\varrho_B<1\) and \(R_B\) depend only on \(B\) and \(c\), and \(\mathfrak m\) is the maximum of \(\zeta_{\TT^i}(S\cup\vartheta S)^{1/2}\) over \(i\in\{0,1\}\) and over the reflections \(\vartheta\) in horizontal and vertical lines through centres of faces at distance between \(r_0\) and \(8\cdot16^Jr_0\) from \(0\), with reversed charges.
\end{proposition}

\begin{proof}
For \(F=1\) this is Proposition~S8.4. Its proof considers pairs of configurations on \(\TT^0\) and \(\TT^1\). In system \(s\in\{0,1\}\) the split edges are on \(\TT^s\), and the other torus has none. At the scales \(r_i=16^ir_0\), \(i\le J\), one explores the height for two collars, an inner and an outer one, on which it has bounded oscillation. For a set \(\cS\) of scales at which this succeeds on both tori, let \(\cW_s(\cS)\) be the total weight of the pairs in system \(s\), divided by \(Z_{\TT^0}Z_{\TT^1}\). Lemma~S8.3 says that \(|\cW_0(\cS)-\cW_1(\cS)|\le\varrho_B^{|\cS|}(\cW_0(\cS)+\cW_1(\cS))\).

Let first \(0\le F\le1\), and multiply the weight of a pair in system \(s\) by the value of \(F\) on the configuration with the split edges. The arrows on which \(F\) depends belong to the innermost part of this configuration, which is inside all collars. In the proof of Lemma~S8.3 the weight of the pair of innermost parts is a function \(L_0(\mathsf u_1)\ge0\) of the data on the first inner collars. With \(F\) this function changes, but it is still nonnegative, it is the same in both systems, and nothing else in the proof changes. So the lemma holds for the new weights \(\cW_s^F(\cS)\). We sum over all \(\cS\). The sets with at least \(J/2\) elements contribute at most \(\varrho_B^{J/2}(\zeta_{\TT^0}(S)+\zeta_{\TT^1}(S))\) to the difference, because \(F\le1\). The other sets contribute at most \(\sum_{|\cS|<J/2}(\cW_0(\cS)+\cW_1(\cS))\), again because \(F\le1\), and this sum is at most \(C\ee^{-aB}\mathfrak m\) by Lemma~S8.1 and Markov's inequality, as in the proof of Proposition~S8.4. This proves \eqref{eq:twotoriF} with \(1\) in place of \(4\). A complex \(F\) with \(|F|\le1\) is a combination \(F_1-F_2+\ii(F_3-F_4)\) with \(0\le F_j\le1\).

If \(S\) is not neutral, all correlations vanish. If it is neutral, then \(\mathfrak m\le1\) and all correlations are at most one. Let \(L\to\infty\) for fixed \(B\), and then \(B\to\infty\). This gives the convergence.
\end{proof}

We also need one torus on which the lattice diagonals have no overlaps with themselves. For even \(N\) let \(\Tx_N\) be the quotient of \(\Z^2\) by the lattice generated by \((N,N)\) and \((N,-N)\).

\begin{lemma}\label{lem:tilted}
For every \(S\) and every local function \(F\), \(\zeta_{\Tx_N}(S;F)\to\zpl(S;F)\) as \(N\to\infty\) through even numbers.
\end{lemma}

\begin{proof}
\emph{The height gap.} The vector \((2N,0)\) is in the lattice, and the second coordinates of the lattice are the multiples of \(N\). So \(\Tx_N\) is the torus with \(2N\) columns and \(N\) rows whose upper and lower sides are glued with a horizontal shift by \(N\), and its partition function is \(\Tr(\mathsf RT^N)\) with the row matrix \(T\) for the width \(2N\) and the translation \(\mathsf R\) by \(N\) sites. By \inp{V1} for the width \(2N\), and since \(N\) is even, an eigenvalue \(\lambda\) of \(T_k\) with the label \((j,n^\pm)\) belongs to the eigenvalue \((-1)^{jk+\ell}\) of \(\mathsf R\), \((-1)^\ell=(-1)^{\sum_rr(n_r^++n_r^-)}\), and \(\lambda^N/\Lambda_0^N\) converges to \(\exp(-\frac\theta2k^2-\frac{\pi^2j^2}{2\theta}-\pi\sum_rr(n^+_r+n^-_r))\). The sum of these limits is the limit of \(\Lambda_0^{-N}\Tr T^N\). So the terms converge in \(\ell^1\), and
\begin{equation*}
 \Lambda_0^{-N}\Tr(\mathsf RT^N)\longrightarrow\prod_{r\ge1}\bigl(1-(-1)^r\ee^{-\pi r}\bigr)^{-2}\ \sum_{k\in\Z}\ee^{-\theta k^2/2}\sum_{j\in\Z}(-1)^{jk}\ee^{-\pi^2j^2/(2\theta)} .
\end{equation*}
This is positive, because the sum over \(j\) is positive for each \(k\) by Poisson summation. Now let \(E\) be an event that depends on the arrows in at most \(N/2\) consecutive rows, and let \(X_E\) be the matrix of these \(l\) rows with the indicator of \(E\). The matrix \(\mathsf R\) is unitary and commutes with \(T\). By the inequality of Cauchy and Schwarz
\begin{equation*}
 \Tr(\mathsf RX_ET^{N-l})\le\|X_ET^{N/2-l}\|_\HS\,\|T^{N/2}\|_\HS=\bigl(Z_{2N,N}\,\PP_{2N,N}(E\cap\vartheta E)\bigr)^{1/2}Z_{2N,N}^{1/2},
\end{equation*}
where \(\vartheta E\) is the reflected event. Hence \(\PP_{\Tx_N}(E)\le C\,\PP_{2N,N}(E)^{1/2}\) for large \(N\). So the height gap \inp{V2} holds on \(\Tx_N\) for boxes of side at most \(s_0N\), with other constants.

\emph{The exchange.} Let \(S\) be neutral, and let \(S\) and \(F\) lie in \(Q_{r_0/2}(0)\). We repeat the proof of Proposition~\ref{prop:planeF} with \(\TT^0=\TT_{N,N}\) and \(\TT^1=\Tx_N\). The collars, their exchange and the gap weights concern only the box \(Q_{8r_J}(0)\), which is the same in both tori. Only the bound for the scales at which an exploration fails has to be checked on \(\Tx_N\). The proof of Lemma~S8.1 shows that a failure at the scale \(r\) implies \(\cD(Q')\ge aB-C\) for one of at most \(C\) boxes \(Q'\) of side at most \(r/32\) that do not meet \(Q_{17r/16}(0)\), for the exploration from inside, and the same with \(4r\) in place of \(r\) for the exploration from outside. Let \(z\) be the centre of \(Q'\). One of the numbers \(|z_1+z_2|\), \(|z_1-z_2|\) is \(|z_1|+|z_2|\ge\frac{17}{16}r+\frac r{64}\), and on \(Q'\) it varies by at most \(\frac r{32}\). On \(Q_{r/2}(0)\) both are at most \(r\). So a line \(x_1\pm x_2=j\) with \(j\in\Z\) separates \(Q'\) from \(S\). The reflection in such a line maps \(\Tx_N\) to itself. It fixes the points of the lines \(x_1\pm x_2=j\) and \(x_1\pm x_2=j+N\), which are two disjoint closed lines that cut \(\Tx_N\) into two halves. As \(r\) is small compared with \(N\), \(Q'\) and \(S\) are in different halves. The form that belongs to this reflection is positive, see Lemma~\ref{lem:diagonal} below. So \(\zeta_{\Tx_N}(S;\one_{\{\cD(Q')\ge aB-C\}})\le\PP_{\Tx_N}(\cD(Q')\ge aB-C)^{1/2}\le C\ee^{-aB}\), where we used that \(\zeta_{\Tx_N}\le1\). With this bound the difference of \(\zeta_{\TT_{N,N}}(S;F)\) and \(\zeta_{\Tx_N}(S;F)\) is at most \(8\varrho_B^{J/2}+C\ee^{-aB}\). Let \(N\to\infty\), so \(J\to\infty\), and then \(B\to\infty\).
\end{proof}

\subsection{One plane law}\label{ssec:onelaw}

The papers that we quote define the law of the arrows in the plane in different ways. In \cite{PeiT,PeiS} the plane law is the limit of wired laws in domains, taken from \cite{DKLM}. In \cite{PeiEl,PeiE} the law \(\Pz\) is the limit of tori \((\Z/M\Z)\times(\Z/L\Z)\) that are \emph{balanced}, that is, conditioned on a vanishing period of the height in the direction of length \(L\). There first \(M\to\infty\) and then \(L\to\infty\). In \cite{PeiET} it is the limit of the tori \(\TT_{2n,2n}\) without a condition.

\begin{lemma}\label{lem:onelaw}
These laws are the same, and \(\zpl(\emptyset;F)=\Ez F\) for every local function \(F\).
\end{lemma}

\begin{proof}
Lemma~T\,A.3 is stated for bounded functions of \(h\) modulo \(4\) on finitely many faces. The increment of \(h\) between two adjacent faces is \(\pm1\), so it is such a function. Hence the lemma covers all local functions of the arrows. By its part (b), in the axis case, the expectations on the balanced tori converge for fixed \(L\) as \(M\to\infty\), and by part (c) their limits converge to the expectation in the plane law of \cite{PeiT} as \(L\to\infty\). This is the first claim.

By Proposition~\ref{prop:planeF} we may compute \(\zpl(\emptyset;F)\) as the limit of \(\EE_{N,M}F\) for \(M\to\infty\) and then \(N\to\infty\). For fixed large \(N\) let \(X_F\) be the matrix of the \(l\) rows of vertices around the arrows of \(F\), with the factor \(F\). By \inp{V1}
\begin{equation*}
 \EE_{N,M}F=\frac{\Tr(X_FT^{M-l})}{\Tr T^M}\longrightarrow\Lambda_0^{-l}\langle v_0,X_Fv_0\rangle\qquad(M\to\infty).
\end{equation*}
The vector \(v_0\) lies in the block \(k=0\), in which the period of the height in the direction of length \(N\) vanishes. So the same limit is obtained from the tori that are balanced in this direction. After a quarter turn this is the limit in Lemma~T\,A.3(b), and part (c) of that lemma gives \(\zpl(\emptyset;F)=\Ez F\). The law in \cite{PeiET} is the same too, because \cite[Proposition~2.1(ii)]{PeiET} and Proposition~4.1 of \cite{PeiE} and of \cite{PeiEl}, with \(k=0\), express the expectation of \(F\) under the two laws by the same formula in terms of the random-cluster model. This also follows from Proposition~\ref{prop:planeF}, by which the expectations \(\EE_{2n,2n}F\) converge to \(\zpl(\emptyset;F)\).
\end{proof}

From now on \(\Pz\) is the plane law. For a neutral set \(S\) of split edges with \(\zpl(S)>0\) we write
\begin{equation*}
 \ES F=\frac{\zpl(S;F)}{\zpl(S)}
\end{equation*}
for the plane law with these split edges. It is a probability law on configurations with the split edges \(S\).

\subsection{Reflections in the plane}\label{ssec:refl}

A \emph{mirror} is a horizontal or vertical line through centres of faces, or a line \(x_1+x_2=j\) or \(x_1-x_2=j\) with \(j\in\Z\). A line of the second kind passes through vertices and through centres of faces. For a mirror \(\ell\) and an arrow configuration \(\omega\) let \(\ell\omega\) be the image of \(\omega\) under the reflection in \(\ell\), with all arrows reversed. Weights do not change, sources become sinks and conversely, and the height is pulled back without a sign: \(h_{\ell\omega}(x)=h_\omega(\ell x)\) up to a constant. For a set \(S\) of split edges and a local function \(F\) let
\begin{equation*}
 \Rf S=\text{the reflected set with reversed charges},\qquad(\Rf F)(\omega)=\overline{F(\ell\omega)} .
\end{equation*}

\begin{proposition}\label{prop:refl}
\begin{enumerate}
\item[\textup{(a)}] \(\zpl(\cdot\,;\cdot)\) is invariant under the translations by \(\Z^2\), under the quarter turns about vertices, and under the maps \(\omega\mapsto\ell\omega\) for all mirrors.
\item[\textup{(b)}] Let \(\ell\) be a mirror. Consider finite linear combinations \(Q=\sum_ic_i(S_i,F_i)\), where the split edges \(S_i\) and the edges on which \(F_i\) depends lie strictly on one side of \(\ell\). For horizontal and vertical mirrors \(F_i\) may also depend on the edges that are cut by \(\ell\). Then
\begin{equation*}
 \langle Q,Q'\rangle=\sum_{i,j}\overline{c_i}c_j'\,\zpl\bigl(\Rf S_i\cup S_j';\Rf F_i\,F_j'\bigr)
\end{equation*}
is a positive semidefinite Hermitian form. In particular, if \(\ell\) separates \((S_1,F_1)\) from \((S_2,F_2)\), then
\begin{equation}\label{eq:RP}
 \bigl|\zpl(S_1\cup S_2;F_1F_2)\bigr|^2\le\zpl(\Rf S_1\cup S_1;\Rf F_1F_1)\ \zpl(\Rf S_2\cup S_2;\Rf F_2F_2),
\end{equation}
and both factors on the right are nonnegative.
\end{enumerate}
\end{proposition}

For the diagonal mirrors we use a computation from Section~4.1 of \cite{PeiS}. Consider the lines \(x_1+x_2=j\). Every edge has its midpoint at a value of \(x_1+x_2\) in \(\Z+\frac12\). Give the arrow on it the bit \(1\) if it points in the direction of increasing \(x_1+x_2\), and \(0\) otherwise. A vertex on the line \(x_1+x_2=j\) joins its left and lower edge, before the line, with its upper and right edge, after the line. In the basis \(00,10,01,11\), with the edges ordered along the line, it is the matrix
\begin{equation*}
 (1)\oplus\begin{pmatrix}c&1\\1&c\end{pmatrix}\oplus(1),
\end{equation*}
which is positive semidefinite because \(c\ge1\). The map \(\omega\mapsto\ell\omega\) for this line exchanges the edges before and after the line and preserves the bits.

\begin{lemma}\label{lem:diagonal}
Part \textup{(b)} of Proposition~\textup{\ref{prop:refl}} holds on \(\Tx_N\), with \(\zeta_{\Tx_N}\) in place of \(\zpl\), for a diagonal mirror \(\ell\) and the half of \(\Tx_N\) on one side of \(\ell\). It holds on \(\TT_{N,N}\), \(N\) even, for a horizontal or vertical mirror and the corresponding half of \(\TT_{N,N}\).
\end{lemma}

\begin{proof}
\emph{Diagonal mirrors.} Let the two fixed lines be \(x_1+x_2=j\) and \(x_1+x_2=j+N\). Let \(\xi\) be the bits on the edges next to these lines on the side of \(Q\), and \(\xi'\) those on the edges next to the lines on the other side. The vertices on the two lines give a matrix \(\mathsf M(\xi',\xi)\). It is a tensor product of matrices as above, so it is positive semidefinite, real and symmetric. Let \(A(\xi)\) be the weighted sum over the configurations in the half of \(Q=\sum c_i(S_i,F_i)\) with the boundary bits \(\xi\), with the split edges \(S_i\) and the factors \(c_iF_i\). As the bits are preserved, the corresponding sum over the other half for \(\Rf Q\) is \(\overline{A(\xi')}\). So \(\langle Q,Q\rangle=Z^{-1}\sum\overline{A(\xi')}\,\mathsf M(\xi',\xi)A(\xi)\ge0\).

\emph{Axial mirrors.} The two fixed lines cut edges in their midpoints, and \(\omega\mapsto\ell\omega\) does not change the arrows \(\xi\) on these edges. So \(\langle Q,Q\rangle=Z^{-1}\sum_\xi|A(\xi)|^2\).
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:refl}}]
(a) Translations, quarter turns and axial reflections act on \(\TT_{N,N}\), and the weights are invariant under them. So the claim for these maps follows from Proposition~\ref{prop:planeF}. The diagonal reflections are products of them.

(b) follows from Lemma~\ref{lem:diagonal}, Proposition~\ref{prop:planeF} and Lemma~\ref{lem:tilted}, because the split edges and functions stay in a fixed finite set while the second mirror goes to infinity.
\end{proof}

We need the action of the reflections on the electric fields.

\begin{lemma}\label{lem:Urefl}
For every mirror \(\ell\) and every vertex \(v\), \(\Rf U_s(v)=U_{-s}(\ell v)\). Diagonal mirrors preserve the type of a vertex, and horizontal and vertical mirrors exchange the two types. Horizontal and vertical mirrors, and diagonal mirrors, preserve the colours of the faces.
\end{lemma}

\begin{proof}
A vertical mirror \(x_1=j+\frac12\) maps \((x_1,x_2)\) to \((2j+1-x_1,x_2)\). So it changes the parity of \(x_1+x_2\) at the vertices, and it maps the face with centre \((i+\frac12,i'+\frac12)\) to the one with centre \((2j-i+\frac12,i'+\frac12)\). As \(2j-i+i'\equiv i+i'\) modulo \(2\), the colours are preserved. The mirror \(x_1-x_2=j\) maps \((x_1,x_2)\) to \((x_2+j,x_1-j)\) and preserves the parities of the vertices and of the faces. The other cases are the same. The functions \(\Rs_v\) and \(\Ss_v\) depend on the heights of the two primal faces at \(v\) and of the two dual ones, symmetrically in each pair, and a constant in \(2\Z\) does not matter. The height is pulled back, so \(U_s(v)\) evaluated at \(\ell\omega\) is \(U_s(\ell v)\) at \(\omega\). Conjugation exchanges \(U_+\) and \(U_-\).
\end{proof}

So reflections map split edges to split edges, electric fields to electric fields, and linear functions of the height to linear functions of the height.

\subsection{Words}\label{ssec:words}

For an integer \(M\ge1\) and a face \(f\) let \(\cB_M(f)\) be the set of the real linear functions
\begin{equation}\label{eq:block}
 Y=\sum_ga_g\,h(g),\qquad\sum_ga_g=0,\qquad|a_g|\le M^{-2},
\end{equation}
where \(g\) runs over the faces with \(\|g-f\|_\infty\le M\). We call \(Y\) a \emph{block} with centre \(f\). It is a function of the arrows in \(Q_{M+1}(f)\). A split edge is not allowed in this square, so that \(h\) is single valued there up to a constant, which does not matter. Always \(|Y|\le36M\), because \(\sum|a_g|\le9\) and two heights in the square differ by at most \(4M\). For \(M=2\) and a unit vector \(e\) the increment \(\frac14(h(f+2e)-h(f))\) is a block.

Let \(R\ge1\) be given. A \emph{word} \(\mathbf w\) is a finite list of letters. The letters are split edges, electric fields \(W_s(v)=n(R)^{-1}U_s(v)\) and blocks. If \(S\) is the set of the \(p\) split edges and \(F\) the product of the other letters, we put
\begin{equation}\label{eq:Lw}
 \Lw(\mathbf w)=\beta(R)^{-p/2}\,\zpl(S;F) .
\end{equation}
Letters may also be linear combinations or averages of such letters, and then \(\Lw\) is extended by linearity. Positions of letters are measured in units of \(R\): the \emph{centre} of a letter is its midpoint, vertex or face divided by \(R\), and the \emph{radius} of a block in \(\cB_M\) is \(M/R\). Split edges and electric fields have radius \(2/R\). In \eqref{eq:RP} the two words on the right have together twice as many split edges as the word on the left. So the inequality holds for \(\Lw\) as well:
\begin{equation}\label{eq:RPL}
 |\Lw(\mathbf w_1\mathbf w_2)|^2\le\Lw(\Rf\mathbf w_1\,\mathbf w_1)\ \Lw(\Rf\mathbf w_2\,\mathbf w_2),
\end{equation}
if a mirror separates the letters of \(\mathbf w_1\) from those of \(\mathbf w_2\) without meeting their supports.

\section{Uniform bounds for words}\label{sec:words}

In this section we bound the correlations of words. Sections~\ref{ssec:blocks} to~\ref{ssec:events} are used for all theorems. Sections~\ref{ssec:manysplit} and~\ref{ssec:elwords} are used only for words that contain electric fields.

\subsection{Blocks}\label{ssec:blocks}

\begin{lemma}\label{lem:blocks}
There is \(C\) with \(\Ez|Y|^r\le(Cr)^r\) for all \(M\ge1\), all blocks \(Y\in\cB_M(f)\) and all real \(r\ge1\).
\end{lemma}

\begin{proof}
The increments of the height have a translation invariant law under \(\Pz\). So let \(f=(\frac12,\frac12)\). Let \(\varphi(z)=M^2a_g\) if \(Mz\) lies in the face \(g\), and \(\varphi(z)=0\) if \(Mz\) lies in none of the faces of \(Y\). Then \(|\varphi|\le1\), the support of \(\varphi\) lies in a fixed disc, \(\int\varphi=\sum_ga_g=0\) and \(Y=h_M(\varphi)\). By \inp{E7} \(\Ez\,\ee^{|Y|}\le C\) with a constant that does not depend on \(M\), and \(x^r\le r^r\ee^x\) for \(x\ge0\).
\end{proof}

\begin{lemma}[Subdivision]\label{lem:subdivision}
Let \(1\le M'\le M\) be integers. Every \(Y\in\cB_M(f)\) is a sum \(\sum_{i\le J}c_iY_i\) with \(Y_i\in\cB_{M'}(f_i)\), \(\|f_i-f\|_\infty\le M\), \(J\le C(M/M')^2\) and \(\sum_i|c_i|\le CJ\).
\end{lemma}

\begin{proof}
Let \(\ell=\max(1,\lfloor M'/2\rfloor)\). Cut the square of \((2M+1)^2\) faces into rectangles \(P\) with sides between \(\ell/2\) and \(\ell\). Let \(m_P=\sum_{g\in P}a_g\), and let \(u_P\) be the uniform probability on \(P\). The functions \(a\one_P-m_Pu_P\) have sum zero and entries of modulus at most \(2M^{-2}\le2M'^{-2}\). So each of them gives twice a block in \(\cB_{M'}\). The remaining part \(\sum_Pm_Pu_P\) has sum zero. We move the masses \(m_P\) along a spanning tree of the graph of adjacent rectangles. This writes it as a sum of terms \(t\,(u_P-u_{P'})\), one for each edge of the tree, with \(P,P'\) adjacent and \(|t|\le\sum|a_g|\le9\). The entries of \(u_P-u_{P'}\) are at most \(CM'^{-2}\), and \(P\cup P'\) lies within distance \(M'\) of each of its faces. So each term is a constant times a block in \(\cB_{M'}\).
\end{proof}

\subsection{The cut tree}\label{ssec:tree}

We reflect a word repeatedly, in the spirit of a chessboard estimate, until almost all resulting words contain images of one letter only. In this subsection a letter may be any split edge or any local function. It has a centre \(x\in\R^2\) and a radius \(r\), in units of \(R\), and its arrows lie within distance \(r+2/R\) of its centre.

A \emph{cut} of a word \(\mathbf w=\mathbf w_1\mathbf w_2\) at a mirror that separates \(\mathbf w_1\) from \(\mathbf w_2\) produces the two \emph{children} \(\Rf\mathbf w_1\,\mathbf w_1\) and \(\Rf\mathbf w_2\,\mathbf w_2\). Each child gets half of the weight of \(\mathbf w\). By \eqref{eq:RPL} \(|\Lw(\mathbf w)|\) is at most the product of the \(|\Lw|^{1/2}\) of the children. We start with the weight one, cut repeatedly, and call the final words \emph{leaves}. If a letter is on the retained side of a cut, it occurs twice in one child and not in the other. So for every letter the number of its images, multiplied by the weights and summed over all leaves, is one.

For a word with \(n\) letters let \(a\in(0,1]\) be the least distance between two centres, capped at one, and \(a=1\) if \(n=1\). Let \(D\) be the diameter of the set of centres and
\begin{equation}\label{eq:X}
 X=100+n+D+a^{-1}.
\end{equation}

\begin{proposition}[Cut tree]\label{prop:tree}
For every \(\kappa\in(0,1]\) there is \(E=E_\kappa\ge2\) with the following property. Let \(\mathbf w\) be a word with \(R\ge X^E\) whose letters have radii at most \(X^{-E}\). There are finitely many words \(\mathbf w_l\) and weights \(\lambda_l>0\), \(\sum_l\lambda_l=1\), such that
\begin{enumerate}
\item[\textup{(a)}] \(|\Lw(\mathbf w)|\le\prod_l|\Lw(\mathbf w_l)|^{\lambda_l}\);
\item[\textup{(b)}] the letters of \(\mathbf w_l\) are images of letters of \(\mathbf w\) under products of the maps \(\Rf\), and for every letter of \(\mathbf w\) the numbers of its images in \(\mathbf w_l\), multiplied by \(\lambda_l\), add up to one;
\item[\textup{(c)}] every \(\mathbf w_l\) is either \emph{good}, which means that it contains images of only one letter of \(\mathbf w\), or \emph{exceptional}. If \(n_l\) and \(X_l\) are the numbers \(n\) and \(X\) for \(\mathbf w_l\), then
\begin{equation*}
 \sum_{\text{exceptional}}\lambda_ln_l\le\kappa,\qquad\sum_{\text{exceptional}}\lambda_ln_l\log X_l\le\kappa\,n\log X,\qquad X_l\le X^E\ \text{ for all }l;
\end{equation*}
\item[\textup{(d)}] every mirror that is used has distance at least \(X^{-E+1}\) from the centres that it separates.
\end{enumerate}
The mirrors and the weights depend only on the centres and on \(R\).
\end{proposition}

\begin{proof}
Let \(\delta=1/R\). We first describe the construction in one direction and then combine two directions.

\emph{Mirrors.} Let \((x,y)\) be orthonormal coordinates of the plane, either the ordinary ones or the ones rotated by \(45\) degrees. In both cases there are mirrors on the lines \(x=\mathrm{const}\), \(x+y=\mathrm{const}\) and \(x-y=\mathrm{const}\), where the constants run through arithmetic progressions with steps at most \(2\delta\). The reflection in a mirror maps the parallel mirrors to mirrors.

\emph{One direction.} Consider a word whose \(n\) centres have \(y\)-coordinates in an interval of length \(L\) and \(x\)-coordinates that split into nonempty classes \(\cC_1,\dots,\cC_r\), in increasing order. The gap between two consecutive classes is at least \(h\in(0,1]\). Let \(L\ge1\) also be larger than the diameter of the set of centres. For \(1\le j<r\) choose a mirror \(x=c_j\) between \(\cC_j\) and \(\cC_{j+1}\) at distance at least \(h/4\) from both. Let \(\mathsf k\) be a power of two with \(\mathsf kh>20L\).

If \(r=1\) we do nothing. If \(r\ge2\) we cut at \(c_1\). The left child contains only images of \(\cC_1\), and we stop there. The right child consists of the suffix \(\cC_2\cup\dots\cup\cC_r\) and its image in the mirror \(c_1\). Now consider generally a word that consists of the suffix \(\cC_j\cup\dots\cup\cC_r\) and its image in the mirror \(c_{j-1}\), or of an isometric copy of this set. We say that the word starts at \(j\). If \(j=r\) we stop. Let \(j<r\) and \(w=c_j-c_{j-1}\ge h/2\). The word contains two copies of \(\cC_j\), in two consecutive intervals of length \(w\) of the \(x\)-axis, and one copy of \(\cC_{j+1}\cup\dots\cup\cC_r\) on each side of them, which we call the wings. We cut at the right border of the two intervals. The right child is a word that starts at \(j+1\). The left child contains four copies of \(\cC_j\), in four consecutive intervals, and again one wing on each side. We repeat this with the left child, always at the right border of the row of intervals, until the row has \(\mathsf k\) copies of \(\cC_j\), see Figure~\ref{fig:tree}. The right borders differ from \(c_j\) by even multiples of \(w\), and the translation by \(2w\) is the product of the reflections in \(c_{j-1}\) and \(c_j\). So all these cuts are at mirrors. If a word that starts at \(j\) has the weight \(\omega\), then the row with \(\mathsf k\) copies has the weight \(2\omega/\mathsf k\), and the words that start at \(j+1\) and arise from it have the weights \(\omega/2,\omega/4,\dots\). Hence the total weight of all words that start at \(j\) is at most one.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62,>={Stealth[length=2mm]}]
\def\w{1.5}
\foreach \i in {0,...,8} {
 \draw[gray!60] (\i*\w,0)--(\i*\w,1.5);}
\draw[gray!60] (0,0)--(8*\w,0) (0,1.5)--(8*\w,1.5);
\foreach \i in {0,2,4,6} {
 \fill[pluscol] (\i*\w+0.45,0.4) circle (2.6pt);
 \draw[pluscol,thick] (\i*\w+0.62,1.05) circle (2.4pt);
 \fill[pluscol] (\i*\w+2*\w-0.45,0.4) circle (2.6pt);
 \draw[pluscol,thick] (\i*\w+2*\w-0.62,1.05) circle (2.4pt);}
\foreach \x/\y in {-0.35/0.9,-0.8/0.3,-1.25/1.2} {
 \fill[minuscol] (\x-0.08,\y-0.08) rectangle (\x+0.08,\y+0.08);
 \fill[minuscol] (8*\w-\x-0.08,\y-0.08) rectangle (8*\w-\x+0.08,\y+0.08);}
\draw[thick,minuscol] (3.75,-0.7)--(1.15,1.9);
\draw[thick,minuscol] (8.3,-0.7)--(10.9,1.9);
\node[font=\small] at (3.95,-1.0) {\(x+y=u_0\)};
\node[font=\small] at (8.2,-1.0) {\(x-y=v_0\)};
\draw[<->] (4*\w,1.8)--(5*\w,1.8); \node[font=\small] at (4.5*\w,2.15) {\(w\)};
\node[font=\small,minuscol] at (-0.8,-0.35) {wing};
\node[font=\small,minuscol] at (8*\w+0.8,-0.35) {wing};
\end{tikzpicture}
\caption{The row with \(\mathsf k=8\) copies of a class \(\cC_j\), here with two letters, and the two wings, which contain all remaining letters. The two diagonal cuts remove the wings. The part between the cuts gives a leaf with images of \(\cC_j\) only. The two other leaves are exceptional. They have few letters, compared with the \(\mathsf k\) copies.}
\label{fig:tree}
\end{figure}

\emph{Trimming.} Let the row with \(\mathsf k\) copies of \(\cC_j\) occupy \(0\le x\le \mathsf kw\), and let \(0\le y\le L\) for all centres. The wings reach at most to the distance \(L\) from the row. We cut at a mirror \(x+y=u_0\) with \(u_0\in[2L,3L]\). The left wing has \(x+y\le L\). So the child with the points of \(\{x+y>u_0\}\) contains no image of the left wing. The other child is exceptional. Its points come from the part \(x\le3L\) of the row and from the left wing. So it has at most \(2n(3L/w+2)\) letters. The reflection in \(x+y=u_0\) does not change \(x-y\). We cut the first child at a mirror \(x-y=v_0\) with \(v_0\in[\mathsf kw-3L,\mathsf kw-2L]\). The right wing and its image have \(x-y\ge \mathsf kw-L\). So the child with the points of \(\{x-y<v_0\}\) contains only images of \(\cC_j\). The other child is exceptional and has at most \(4n(3L/w+2)\) letters, because its points come from the part \(x\ge \mathsf kw-3L\) of the row and from the right wing. The two exceptional children have the weights \(\omega/\mathsf k\) and \(\omega/(2\mathsf k)\). We sum over all words that start at \(j\) and over \(j\). As \(w\ge h/2\), the exceptional leaves satisfy
\begin{equation}\label{eq:excount}
 \sum_{\text{exceptional}}\lambda_ln_l\le\frac{4n^2}{\mathsf k}\Bigl(\frac{6L}h+2\Bigr)\le\frac{32\,n^2L}{h\mathsf k} .
\end{equation}

There are at most \(2(\mathsf k+2)n\) points in the words that are trimmed. So we can choose \(u_0\) and \(v_0\) such that the values of \(x+y\) and \(x-y\) at these points differ from \(u_0\) and \(v_0\) by at least \(bL/(\mathsf kn)\) with a small absolute constant \(b>0\), if \(\delta\) is smaller than a small multiple of \(L/(\mathsf kn)\).

\emph{Parameters.} All leaves have at most \(4(\mathsf k+2)n\) letters and a diameter at most \(C\mathsf kL\). Two points on one side of a mirror keep their distance. A point and an image of a point on different sides of a mirror have a distance of at least twice the smallest distance of the centres from the mirror. So all distances in all words are at least the smaller one of the original least distance and a constant times \(\min(h,L/(\mathsf kn))\).

\emph{First direction.} Now let \(\mathbf w\) be given. We use the ordinary coordinates \((x,y)\). Let \(h_1=a/(10n)\), and start a new class whenever the gap between consecutive \(x\)-coordinates is at least \(h_1\). Within a class the \(x\)-coordinates differ by at most \(a/10\), so the \(y\)-coordinates of two different letters of one class differ by at least \(0.9a\). We apply the construction in one direction with \(h=h_1\), \(L=1+D\) and a power of two \(\mathsf k_1\in[X^{A_1},2X^{A_1}]\). The leaves that are not exceptional contain images of the letters of one class.

We claim that the mirrors \(c_j\) can be chosen such that in each of these leaves the values of \(x+y\) for images of two \emph{different} letters differ by at least \(\mu_1=b\,h_1/(n^2\mathsf k_1)\), with a small absolute constant \(b>0\). Before the trimming, an image of a letter with the coordinates \((x_i,y_i)\) in \(\cC_j\) has the coordinates
\begin{equation*}
 \bigl(c_{j-1}+s(x_i-c_{j-1})+2k(c_j-c_{j-1}),\ y_i\bigr),\qquad s=\pm1,\ |k|\le \mathsf k_1,
\end{equation*}
up to a common translation. For the first and the last class there is one reflection in \(c_1\) or \(c_{r-1}\). For two images with the parameters \((i,s,k)\) and \((i',s',k')\), \(i\ne i'\), the difference of the values of \(x+y\) is an affine function of \(c_{j-1}\) and \(c_j\) with the coefficients \(s'-s-2(k-k')\) and \(2(k-k')\). If both vanish, then \(s=s'\), \(k=k'\), and the difference has a modulus of at least \(0.9a-0.1a\). Otherwise one of the coefficients is a nonzero even integer. Choose all \(c_j\) independently and uniformly in the middle thirds of the gaps. Then the difference is smaller than \(2\mu\) in modulus with probability at most \(C\mu/h_1\). It depends on \(k\) and \(k'\) only through \(k-k'\). So there are at most \(Cn^2\mathsf k_1\) comparisons, and with positive probability all differences are at least \(2\mu_1\). We fix such a choice and move the \(c_j\) to the nearest mirrors. This changes the differences by at most \(C\mathsf k_1\delta\le\mu_1\). The first trimming cut maps \(x+y\) to \(2u_0-(x+y)\) for the reflected points, and the second one does not change \(x+y\). So in the leaf the difference of two values is either one of the differences above or the sum of two distances to the value \(u_0\). This proves the claim, with a smaller constant \(b\).

\emph{Second direction.} Consider one of these leaves. We use the rotated coordinates, with \((x+y)/\sqrt2\) as the first one. Start a new class whenever the gap between consecutive values of \(x+y\) is at least \(\mu_1/2\). Then consecutive points of one class are images of the same letter. So every class consists of images of one letter of \(\mathbf w\). We apply the construction in one direction again, with a power of two \(\mathsf k_2\in[X^{A_2},2X^{A_2}]\). Now the leaves that are not exceptional are good in the sense of (c).

\emph{The choice of the exponents.} By \eqref{eq:excount} the exceptional leaves of the first direction have \(\sum\lambda_ln_l\le X^{C}/\mathsf k_1\le X^{C-A_1}\) with an absolute \(C\). Their parameters satisfy \(X_l\le X^{C(A_1+1)}\). So we can fix \(A_1\) such that these leaves contribute at most \(\kappa/2\) to both sums in (c). The leaves that enter the second direction have at most \(X^{C(A_1+1)}\) letters, and their diameters and the inverses of their distances and of \(\mu_1\) have bounds of the same form. The weights with which they enter add up to at most one. So the exceptional leaves of the second direction have \(\sum\lambda_ln_l\le X^{C'-A_2}\) with \(C'\) depending on \(A_1\), and \(X_l\le X^{C'(A_2+1)}\). We fix \(A_2\) such that they also contribute at most \(\kappa/2\). All margins and distances are at least \(X^{-C''}\), and all steps are possible if \(\delta\le X^{-C''}\), with \(C''\) depending on \(A_1,A_2\). We take \(E\ge C''+2\), large enough that the letters, whose radii are at most \(X^{-E}\), do not meet any mirror. This proves (c) and (d). Parts (a) and (b) hold for all trees of cuts.
\end{proof}

\begin{remark}
Without the two diagonal cuts the estimate would fail. If one cuts only at parallel mirrors, the word in the middle doubles in each step and always keeps its wings. Its weighted number of letters does not decrease.
\end{remark}

\subsection{Events near split edges}\label{ssec:events}

The tree gives a comparison of the law with split edges and the law without them, away from the split edges.

\begin{proposition}\label{prop:events}
Let \(\mathcal A\) be a compact set of tuples \((y_1,\dots,y_p,z)\) of distinct points of \(\R^2\). There are \(C,R_0<\infty\) and \(r_0,\lambda_*\in(0,1)\) with the following property. Let \(R\ge R_0\), let \(S\) be a neutral set of split edges with midpoints \(Ry_1,\dots,Ry_p\), and let \(E\) be an event that depends on the arrows within distance \(r_0R\) of \(Rz\), where \((y_1,\dots,y_p,z)\in\mathcal A\). Then
\begin{equation}\label{eq:events}
 \PS(E)\le C\,\Pz(E)^{\lambda_*}.
\end{equation}
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:tree} with \(\kappa=\frac12\) to the word that consists of the split edges \(S\) and the letter \(\one_E\) with centre \(z\). On \(\mathcal A\) the number \(X\) is bounded by some \(X_*\). Let \(r_0=X_*^{-E}/2\), and let \(R\) be large. We bound the leaves. Let \(\mathbf w_l\) be a leaf with the split edges \(S_l\), \(p_l=|S_l|\). Since \(0\le\one_E\le1\), and since the form \(\zpl(S_l;\cdot)\) is monotone, \(0\le\Lw(\mathbf w_l)\le\beta(R)^{-p_l/2}\zpl(S_l)\). The number \(p_l\) is at most \(X_*^E\), and the distances of the split edges are at least \(X_*^{-E}\) and at most \(X_*^E\) in units of \(R\). So by \eqref{eq:markbound} \(\Lw(\mathbf w_l)\le C\), with one constant for all leaves and all points of \(\mathcal A\). If \(\mathbf w_l\) contains no split edges and at least one image of \(\one_E\), then \(\Lw(\mathbf w_l)\le\Pz(E)\), because \(\Pz\) is invariant under the maps \(\omega\mapsto\ell\omega\). By (b) and (c) of the proposition the good leaves with images of \(\one_E\) satisfy \(\sum\lambda_ln_l\ge\frac12\). As \(n_l\le X_*^E\), their total weight is at least \(\lambda_*=\frac12X_*^{-E}\). Therefore \(\beta(R)^{-p/2}\zpl(S;\one_E)\le C\,\Pz(E)^{\lambda_*}\). Divide by \(\beta(R)^{-p/2}\zpl(S)\ge C^{-1}\).
\end{proof}

In particular, events near \(Rz\) whose probability without split edges tends to zero have a probability that tends to zero in the presence of the split edges. The proposition also transports moments.

\begin{corollary}\label{cor:moments}
Let \(\mathcal A\), \(r_0\) and \(R_0\) be as in Proposition~\textup{\ref{prop:events}}. For every \(r\ge1\) there is \(C_r\) such that for \(R\ge R_0\) and \((y,z)\in\mathcal A\)
\begin{equation*}
 \ES|Y|^r\le C_r,\qquad\ES|W_s(f)|^r\le C_r
\end{equation*}
for all blocks \(Y\in\cB_M(g)\) and all \(f\) with \(|f|\le1\), if the block and the support of \(f\) lie within distance \(r_0/2\) of \(z\), in units of \(R\). The first bound is uniform in \(M\ge1\).
\end{corollary}

\begin{proof}
Let \(F\ge0\) be one of these variables. Then \(\ES F^r=\int_0^\infty rt^{r-1}\PS(F>t)\,\dd t\le C\int_0^\infty rt^{r-1}\Pz(F>t)^{\lambda_*}\,\dd t\). By Lemma~\ref{lem:blocks} and \inp{E3} all moments of \(F\) under \(\Pz\) are bounded. So \(\Pz(F>t)\le C_jt^{-j}\) for every \(j\), and the integral converges if \(j\lambda_*>r\).
\end{proof}

The inequality of H\"older gives bounds for products of such variables at different places. The bound for blocks and Proposition~\ref{prop:events} use neither \inp{E1}--\inp{E3} nor \inp{E5}.

\subsection{Many split edges with an explicit constant}\label{ssec:manysplit}

The next two subsections prepare a bound for words that contain electric fields at points. These letters are not positive, and a bound by H\"older's inequality is not available. We use the tree for all words at once, and for this we need to know how the constants depend on the number of letters.

\begin{lemma}\label{lem:manysplit}
There are \(C,B_0<\infty\) such that for every set \(S\) of \(p\ge1\) split edges with mutual distances at least \(a\in(0,1]\) in units of \(R\), and with \(X=100+p+a^{-1}\),
\begin{equation*}
 \zpl(S)\le\ee^{Cp\log X}\,\beta(R)^{p/2}\qquad\text{if }R\ge X^{B_0}.
\end{equation*}
\end{lemma}

\begin{proof}
We go through the proof of Proposition~S4.1 and record the constants. The displayed formulas (S4.3) to (S4.13) are part of that proof. We may assume that \(S\) is neutral.

\emph{Partition functions without split edges.} For even \(w,h\ge C\) with \(A^{-1}\le w/h\le A\) we have
\begin{equation}\label{eq:vacA}
 \ee^{fwh}\le Z_{w,h}\le C\ee^{CA}\,\ee^{fwh},
\end{equation}
where \(f\) is the free energy per vertex. The lower bound is (S4.3). For the upper bound let \(h\le w\), and use the transfer matrix for the width \(h\). It gives \(Z_{w,h}=\Lambda_0(h)^w\,\Tr(T/\Lambda_0(h))^w\). By Proposition~T7.1 \(\log\Lambda_0(h)\le fh+C/h\), so \(\Lambda_0(h)^w\le\ee^{fwh+CA}\). The eigenvalues of \(T/\Lambda_0(h)\) have modulus at most one, and \(w\ge h\) are even. So the trace is at most \(\Tr(T/\Lambda_0(h))^h\), which is bounded by \inp{V1}.

\emph{Two split edges.} For integers \(q\ge1\) let \(\Phi_q(m)\) be the correlation of a source and a sink on vertical edges in one column at distance \(m\) on the torus with \(4qm\) columns and \(2m\) rows. So \(\Phi=\Phi_{q_0}\). We apply Proposition~S4.1 for \(p=2\) to this torus. Its shorter side is \(2m\) for every \(q\), so the condition on \(n\) in that proposition has the form \(n_0\le n\le\kappa_*m\) with an absolute \(\kappa_*>0\). In the proof the aspect ratio \(B=2q\) enters only through the constant in the upper bound for \(Z_{w,h}\). By \eqref{eq:vacA} this constant is at most \(C\ee^{CB}\). So
\begin{equation}\label{eq:Phiq}
 \Phi_q(m)\le C\ee^{Cq}\,\Phi(n)\qquad(q\ge1,\ n_0\le n\le\kappa_*m).
\end{equation}

\emph{One box.} We work on the torus \(\TT_{N,N}\) with a large even \(N\). Let \(c_*\) be a small absolute constant, let \(2^j\) be the least power of two with \(2^j\ge8p/c_*\), and let \(\ell\) be the largest multiple of \(2^j\) with \(3\ell\le aR\). If \(B_0\) is large, then \(aR/6\le\ell\) and \(\ell\ge X^{B_0/2}\). We cut the torus into boxes of side \(\ell\) and exceptional boxes without split edges, as in the proof of (S4.7). The position of the lines modulo \(\ell\) is arbitrary, and we call it the \emph{offset}. There are \(\ell^2\) offsets. For an offset let \((\xi_i\ell,\eta_i\ell)\) be the position of the \(i\)-th split edge in its box, and
\begin{equation*}
 \kappa_i=\min\bigl(\xi_i,\,1-\xi_i,\,\eta_i,\,1-\eta_i,\,|\xi_i-\eta_i|,\,|\xi_i+\eta_i-1|\bigr).
\end{equation*}
If all \(\kappa_i\) are positive, then (S4.7) says that
\begin{equation}\label{eq:offsetbound}
 \zeta_{N,N}(S)\le C\prod_{i=1}^p\bigl[\ee^{-4f\ell^2}Z(\mathsf t_0(B_i))\bigr]^{1/4},
\end{equation}
where \(B_i\) is the box of the \(i\)-th split edge and \(\mathsf t_0(B_i)\) the torus with \(2\ell\) rows and columns that consists of four reflected copies of it. For a fixed \(i\) the fraction of offsets with \(\kappa_i<t\) is at most \(C(t+1/\ell)\). So if \(c_*\) is small, the set \(\mathcal O\) of offsets with \(\kappa_i\ge c_*/p\) for all \(i\) contains at least half of all offsets.

Fix an offset in \(\mathcal O\). Let \(q_i\) be the least power of two with \(q_i\ge4/\kappa_i\), and \(m_i=\ell/q_i\). As \(q_i\le8p/c_*\), this is an integer, and it is at least \(c_*\ell/(8p)\). The steps (S4.8) to (S4.13) apply to the box \(B_i\) with \(\kappa_i\), \(q_i\) and \(m_i\) in the place of \(\kappa_0\), \(q\) and \(m\). In these steps only one constant depends on \(q\). It is the constant in the upper bound of the partition function of the torus with \(4\ell\) columns and \(2m\) rows, whose aspect ratio is \(2q\). With \eqref{eq:vacA} we get
\begin{equation*}
 \bigl[\ee^{-4f\ell^2}Z(\mathsf t_0(B_i))\bigr]^{1/4}\le C\ee^{Cq_i}\,\Phi_{q_i}(m_i)^{1/2}\le C\ee^{Cq_i}\,\Phi(n)^{1/2},\qquad n=\Bigl\lfloor\frac{\kappa_*c_*\ell}{8p}\Bigr\rfloor,
\end{equation*}
where the second step is \eqref{eq:Phiq}.

\emph{The mean over the offsets.} We insert this into \eqref{eq:offsetbound} and take the geometric mean over \(\mathcal O\). The exponent contains the mean of \(q_i\le8/\kappa_i\) over \(\mathcal O\). It is at most twice the mean of \((8/\kappa_i)\one\{\kappa_i\ge c_*/p\}\) over all offsets. By the bound for the fraction of offsets with \(\kappa_i<t\) this is at most \(C\log(p+1)+Cp/\ell\le C\log(p+1)\). Hence \(\zeta_{N,N}(S)\le\ee^{Cp\log(p+1)}\,\Phi(n)^{p/2}\).

\emph{The scale.} We have \(n\ge RX^{-C}\), and \(n\ge n_0\) if \(B_0\) is large. The ratio \(\Phi/\beta\) is bounded from above and below, so \(\Phi(n)\le C\beta(n)\le X^C\beta(R)\) by \eqref{eq:betagrowth}. Let \(N\to\infty\).
\end{proof}

A union bound for a single offset would give \(\ee^{Cp^2}\). The mean over the offsets is what gives the logarithm.

\subsection{Words with electric fields at points}\label{ssec:elwords}

\begin{proposition}\label{prop:words}
There are constants \(C,C_1,R_0\) such that for \(R\ge R_0\) and all words \(\mathbf w\) of \(n\ge1\) letters, namely split edges, electric fields \(W_s(v)\) and blocks, with least distance \(a\ge C_1/R\) and with blocks of radius at most \(a/10\),
\begin{equation*}
 |\Lw(\mathbf w)|\le\ee^{Cn\log X}.
\end{equation*}
In particular, for a fixed number of letters whose centres have distances at least \(a>0\) and are in a bounded set, \(|\Lw(\mathbf w)|\) is bounded uniformly in \(R\), in the positions and in all block sizes \(M\ge1\) with \(M/R\le a/10\).
\end{proposition}

\begin{proof}
Let \(\mathsf f(\mathbf w)=\log^+|\Lw(\mathbf w)|\) and \(\mathsf V(\mathbf w)=n\log X\).

(i) \emph{A crude bound.} For every word with \(a\ge C_1/R\) and blocks of radius at most one,
\begin{equation*}
 \mathsf f(\mathbf w)\le Cn\log(XR).
\end{equation*}
Indeed \(\zpl(S)\le1\), \(\beta(R)\ge aR^{-2}\), \(|Y|\le36R\) for these blocks, and \(|W_s(v)|\le2n(R)^{-1}\le CR\) by \inp{E1}.

(ii) \emph{One kind of letters.} If \(\mathbf w\) contains only split edges, or only electric fields, or only blocks of radius at most \(a/10\), then \(\mathsf f(\mathbf w)\le C\,\mathsf V(\mathbf w)\). For split edges this is Lemma~\ref{lem:manysplit} if \(R\ge X^{B_0}\), and otherwise it follows from (i). For at least two electric fields use \inp{E2} with an \(\varepsilon\) such that \(K+\varepsilon\le1\). For one electric field \(\Ez W_s(v)=0\), because a quarter turn about \(v\) exchanges the colours of the faces at \(v\) and maps \(U_s(v)\) to \(-U_s(v)\). For \(n\) blocks H\"older's inequality and Lemma~\ref{lem:blocks} give \(|\Ez\prod Y_i|\le\prod_i(\Ez|Y_i|^n)^{1/n}\le(Cn)^n\).

(iii) \emph{Subdivision.} Let the blocks of \(\mathbf w\) have radii at most \(\rho\), and let \(1/R\le\rho'\le\rho\). By Lemma~\ref{lem:subdivision}, applied to the blocks of radius larger than \(\rho'\), \(|\Lw(\mathbf w)|\le(C\rho/\rho')^{Cn}\sup|\Lw(\mathbf w')|\), where \(\mathbf w'\) runs over words with the same number of letters, blocks of radius at most \(\rho'\), and centres that are moved by at most \(2\rho\).

(iv) \emph{Contraction.} Let \(E\) be the constant of Proposition~\ref{prop:tree} for \(\kappa=\frac14\). Let \(B\ge4E\) and then \(B'\ge4EB\) be large. For fixed \(R\) let \(\cS_R\) be the supremum of \(\mathsf f/\mathsf V\) over all words with \(a\ge C_1/R\) and blocks of radius at most \(X^{-B}\). By (i) it is finite. Let \(\mathbf w\) be such a word. If \(R<X^{B'}\), then \(\mathsf f(\mathbf w)\le C(1+B')\mathsf V(\mathbf w)\) by (i). Let \(R\ge X^{B'}\). We apply the tree. For a good leaf \(\mathbf w_l\) the blocks have radius at most \(X^{-B}\le X_l^{-1}/10\le a_l/10\), where \(a_l\) is the least distance in \(\mathbf w_l\). So by (ii) \(\mathsf f(\mathbf w_l)\le Cn_l\log X_l\le CEn_l\log X\), and by part (b) of Proposition~\ref{prop:tree} the good leaves together contribute at most \(CE\,\mathsf V(\mathbf w)\).

Let \(\mathbf w_l\) be an exceptional leaf. We subdivide its blocks to the radius \(\rho'=(2X_l)^{-B}\). This is possible, since \(\rho'\ge(2X^E)^{-B}\ge1/R\). By (iii) this costs at most \(C_B\,\mathsf V(\mathbf w_l)\) in \(\mathsf f\). The centres move by at most \(2X^{-B}\le X_l^{-1}/20\). So the new words have parameters at most \(2X_l\), blocks of radius at most \((2X_l)^{-B}\), and distances at least \(\frac12X^{-E}\ge C_1/R\). Hence they are among the words in the definition of \(\cS_R\), and \(\mathsf f(\mathbf w_l)\le(C_B+2\cS_R)\,\mathsf V(\mathbf w_l)\). By part (c) of Proposition~\ref{prop:tree} the exceptional leaves together contribute at most \(\frac14(C_B+2\cS_R)\mathsf V(\mathbf w)\). Altogether
\begin{equation*}
 \cS_R\le C(1+B')+CE+\tfrac14C_B+\tfrac12\cS_R ,
\end{equation*}
and \(\cS_R\) is bounded by a constant that does not depend on \(R\). The constants are chosen in the order \(E,B,C_B,B'\).

(v) \emph{Larger blocks.} Let the blocks have radii at most \(a/10\). If \(R<(2X)^{B'}\) use (i). Otherwise subdivide the blocks to the radius \((2X)^{-B}\). The distances stay at least \(a/2\), and the parameter becomes at most \(2X\). So \(\mathsf f(\mathbf w)\le(C_B+2\cS_R)\,\mathsf V(\mathbf w)\).
\end{proof}

By linearity the bound also holds for averages of words of this kind, for example for words in which \(W_s(v)\) is replaced by \(\int b(z-v/R)\,W_s(\lfloor Rz\rceil)\,\dd z\) with a probability density \(b\) whose support is small compared with \(a\).

\section{The height near split edges}\label{sec:height}

In this section we prove Theorem~\ref{thm:height}(a). In \cite{PeiT} and \cite{PeiS} the Gaussian limit on the torus and near one split edge is proved as follows. The height is approximately harmonic, this gives a differential equation for the characteristic functions, and the equation has only one solution. We use the same method. Away from the split edges Proposition~\ref{prop:events} transfers everything that is needed from \(\Pz\) to \(\PS\). The points \(y_j\) and the point at infinity need separate arguments.

Let \(S=S_R\) be neutral and as in Theorem~\ref{thm:joint}, and let \(\cO=\R^2\setminus\{y_1,\dots,y_p\}\). Let \(\mathcal N\subset\cO\) be compact. For large \(R\) the increment of \(h\) along a closed path of faces in \(R\mathcal N\) is \(2\sum_j\sigma_jm_j\), where \(m_j\) is the winding number around \(y_j\). This is also the increment of \(W_S\) along the rescaled path. Here it does not matter that the split edges lie only near the points \(Ry_j\). So \(h(Rz)-W_S(z)\) is single valued on \(\mathcal N\), up to a constant in \(2\Z\). For real bounded \(g\) with compact support in \(\cO\) let
\begin{equation*}
 H_S(g)=\int\bigl(h(Rz)-W_S(z)\bigr)\,g(z)\,\dd z=h_R(g)-W_S(g).
\end{equation*}
For large \(R\) this is well defined if \(\int g=0\), and \(\ee^{\ii H_S(g)}\) is well defined if \(\int g\in\pi\Z\). We call \(g\) \emph{neutral} if \(\int g=0\). Since \(-\Delta\cov(\cdot,z')=\frac2\theta\,\delta_{z'}\), for \(\varphi\in C_c^\infty(\R^2)\) and bounded \(G\) with compact support
\begin{equation}\label{eq:covpot}
 \cov(-\Delta\varphi,G)=\frac2\theta\int\varphi\,G .
\end{equation}

\subsection{The equation away from the split edges}\label{ssec:equation}

\begin{lemma}\label{lem:hmoments}
Let \(\mathcal N\subset\cO\) be compact. There are \(\rho_0>0\) and, for every \(q<\infty\), constants \(C_q\) and \(R_q\) with
\begin{equation}\label{eq:hmoments}
 \|H_S(g)\|_{L^q(\PS)}\le C_q\,s^2\,\|g\|_\infty\qquad(R\ge R_q,\ 1/R\le s\le\rho_0)
\end{equation}
for all neutral \(g\) with support in a disc of radius \(s\) and centre in \(\mathcal N\). The same bound holds for \(h_R(g)\) under \(\PS\) and under \(\Pz\). For every bounded neutral \(g\) with compact support in \(\cO\) all moments of \(H_S(g)\) under \(\PS\) are bounded in \(R\).
\end{lemma}

\begin{proof}
Let \(a_f\) be the integral of \(g\) over the scaled face \(f\). Then \(h_R(g)=\sum_fa_fh(f)\), \(\sum_fa_f=0\) and \(|a_f|\le R^{-2}\|g\|_\infty\). So \(h_R(g)\) is \(Cs^2\|g\|_\infty\) times a block with \(M\le CsR\). Lemma~\ref{lem:blocks} and Corollary~\ref{cor:moments} bound its moments. The oscillation of \(W_S\) on the disc is at most \(Cs\), so \(|W_S(g)|\le Cs^3\|g\|_\infty\). For the last claim cover the support of \(g\) and a connected compact neighbourhood of it in \(\cO\) by finitely many small discs. With a partition of unity, and by moving the masses along a spanning tree of the cover with smooth bumps in the overlaps, \(g\) becomes a finite sum of neutral functions as in the first part.
\end{proof}

For a face \(x\) and \(r\ge1\) let
\begin{equation*}
 D_rh(x)=h(x)-\frac1{2\pi}\int_0^{2\pi}h(x+r\ee^{\ii\omega})\,\dd\omega .
\end{equation*}
We use one more fact about the plane without split edges. Let \(\Psi_{x,r}\) be the conditional expectation of \(D_rh(x)\) under \(\Pz\), given the increments of the height between the faces outside \(Q_{4r}(x)\). Then for every \(q<\infty\)
\begin{equation}\label{eq:harm}
 \Ez|\Psi_{x,r}|^q\longrightarrow0\qquad(r\to\infty).
\end{equation}
This is \cite[Theorem~2.5 and~(29)]{ADHLM}, in the form (T2.8). In \cite{ADHLM} the convergence is stated in probability, given the heights on the boundary of a box. The form in \(L^q\), given all heights outside, is proved in \cite[Appendix~C]{PeiT}.

\begin{lemma}\label{lem:harmonic}
Let \(\varphi\) be a real smooth function whose support lies in a disc of radius at most \(\rho_1\) with centre in the compact set \(\mathcal N\subset\cO\), where \(\rho_1>0\) depends on \(\mathcal N\) and \(S\). Let \(|Y_R|\le1\) be functions of the arrows outside \(R\,\mathcal V\), where \(\mathcal V\) is a fixed neighbourhood of the support of \(\varphi\). Then \(\ES[h_R(-\Delta\varphi)\,Y_R]\to0\).
\end{lemma}

\begin{proof}
Let \(\kappa>0\) be small and \(r=\kappa R\). If \(Q\) is a finite set of faces and no split edge belongs to one of them, then the conditional law of the heights in \(Q\), given the arrows outside, is proportional to the product of the weights of the vertices of the faces in \(Q\). This holds on every torus, with and without split edges elsewhere, and hence for \(\PS\) and for \(\Pz\). So for faces \(x\) with \(x/R\) near the support of \(\varphi\) the conditional expectation of \(D_rh(x)\) under \(\PS\), given the arrows outside \(Q_{4r}(x)\), is the same function \(\Psi_{x,r}\) of the arrows near the boundary of the box. For small \(\kappa\) the event \(\{|\Psi_{x,r}|>\lambda\}\) depends on arrows in a disc as in Proposition~\ref{prop:events}. With the numbers \(C\), \(\lambda_*\) of this proposition and \(q>1/\lambda_*\)
\begin{equation*}
 \ES|\Psi_{x,r}|\le\int_0^\infty C\,\Pz(|\Psi_{x,r}|>\lambda)^{\lambda_*}\dd\lambda\le C\int_0^\infty\min\bigl(1,\lambda^{-q}\,\Ez|\Psi_{x,r}|^q\bigr)^{\lambda_*}\dd\lambda\le C_q\bigl(\Ez|\Psi_{x,r}|^q\bigr)^{1/q}.
\end{equation*}
By \eqref{eq:harm} this tends to zero, uniformly in \(x\). If \(\kappa\) is small, \(Y_R\) depends on arrows outside \(Q_{4r}(x)\) for all these \(x\), so \(\ES[D_rh(x)Y_R]=\ES[\Psi_{x,r}Y_R]\). Hence for fixed \(\kappa\)
\begin{equation*}
 \ES[\mathsf S_\kappa Y_R]\longrightarrow0,\qquad\mathsf S_\kappa=\sum_x\frac4{\kappa^2R^2}\,\varphi(x/R)\,D_rh(x),
\end{equation*}
where \(x\) runs over all faces, because the sum has at most \(CR^2\) terms. The point \(x+r\ee^{\ii\omega}\) lies in the face \(x+o(\omega)\) with a lattice vector \(o(\omega)\) that does not depend on \(x\) and differs from \(r\ee^{\ii\omega}\) by at most one. After a shift of the summation variable \(\mathsf S_\kappa=h_R(\tilde g)\), where \(\tilde g\) is constant on the scaled faces, neutral, and differs by at most \(C_\varphi/(R\kappa^2)\) from
\begin{equation*}
 g_\kappa(z)=\frac4{\kappa^2}\Bigl(\varphi(z)-\frac1{2\pi}\int_0^{2\pi}\varphi(z-\kappa\ee^{\ii\omega})\,\dd\omega\Bigr),\qquad\|g_\kappa+\Delta\varphi\|_\infty\le C_\varphi\,\kappa^2 .
\end{equation*}
By \eqref{eq:hmoments} \(\ES|h_R(-\Delta\varphi)-\mathsf S_\kappa|\le C_\varphi(\kappa^2+1/(R\kappa^2))\). So the upper limit of \(|\ES[h_R(-\Delta\varphi)Y_R]|\) is at most \(C_\varphi\kappa^2\) for every small \(\kappa\).
\end{proof}

\begin{lemma}\label{lem:equation}
Let \(\varphi,G\in C_c^\infty(\cO)\) be real and \(\int G\in\pi\Z\). Then
\begin{equation}\label{eq:SDS}
 \ES\bigl[H_S(-\Delta\varphi)\,\ee^{\ii H_S(G)}\bigr]-\ii\,\frac2\theta\int\varphi\,G\ \ \ES\bigl[\ee^{\ii H_S(G)}\bigr]\longrightarrow0 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Local pieces.} Let \(\epsilon>0\) be small. Take a partition of unity \((\chi_i)\) near the support of \(\varphi\), where \(\chi_i\) is supported in the disc of radius \(\epsilon\) with centre \(z_i\) and its derivatives of order \(b\) are at most \(C_b\epsilon^{-b}\), such that every point lies in at most \(C\) of the discs of radius \(4\epsilon\). There are at most \(C\epsilon^{-2}\) indices. Let \(\eta_i\) be a smooth cutoff that is \(1\) within distance \(2\epsilon\) of \(z_i\) and \(0\) beyond \(3\epsilon\), let \(\varrho_i\le C\epsilon^{-2}\) be a smooth probability density supported between the distances \(3\epsilon\) and \(4\epsilon\), and let
\begin{equation*}
 \varphi_i=\chi_i\varphi,\quad G_i=\eta_iG-\Bigl(\int\eta_iG\Bigr)\varrho_i,\quad A_i=H_S(-\Delta\varphi_i),\quad B_i=H_S(G_i),\quad\mathsf S_\epsilon=\sum_iA_iB_i .
\end{equation*}
The functions \(\Delta\varphi_i\) are at most \(C\epsilon^{-2}\), and the \(G_i\) are bounded. By \eqref{eq:hmoments} for \(q<\infty\) and \(R\ge R(\epsilon,q)\)
\begin{equation}\label{eq:ABS}
 \|A_i\|_{L^q(\PS)}\le C_q,\qquad\|B_i\|_{L^q(\PS)}\le C_q\epsilon^2,\qquad\|\mathsf S_\epsilon\|_{L^2(\PS)}\le C .
\end{equation}
As \(W_S\) is harmonic, \(A_i=h_R(-\Delta\varphi_i)\).

\emph{The contact term.} We claim that
\begin{equation}\label{eq:contactS}
 \lim_{\epsilon\to0}\limsup_{R\to\infty}\ES\Bigl|\mathsf S_\epsilon-\frac2\theta\int\varphi\,G\Bigr|=0 .
\end{equation}
Divide the indices into groups \(\mathcal I\) such that the discs of radius \(4\epsilon\) of a group lie in one disc as in Proposition~\ref{prop:events}. The number of groups does not depend on \(\epsilon\). Consider first the law \(\Pz\) and \(\mathsf S^{\mathcal I}=\sum_{i\in\mathcal I}h_R(-\Delta\varphi_i)\,h_R(G_i)\). By \inp{E4}, applied to linear combinations, and by \inp{E7} the variables \(h_R(-\Delta\varphi_i)\) and \(h_R(G_i)\), \(i\in\mathcal I\), converge jointly in law under \(\Pz\), with all moments, to centred Gaussian variables \(A_i^0\), \(B_i^0\) with the covariance \(\cov\). By \eqref{eq:covpot}, and because \(G_i=G\) on the support of \(\varphi_i\),
\begin{equation*}
 \mathbf EA_i^0B_i^0=\frac2\theta\int\varphi_i\,G,\quad\mathbf EA_i^0B_j^0=\frac2\theta\int\varphi_iG_j,\quad\mathbf EA_i^0A_j^0=\frac2\theta\int\nabla\varphi_i\cdot\nabla\varphi_j,\quad|\mathbf EB_i^0B_j^0|\le C\epsilon^4 .
\end{equation*}
By Wick's formula the covariance of \(A_i^0B_i^0\) and \(A_j^0B_j^0\) is \(O(\epsilon^4)\), and it vanishes if the discs of radius \(4\epsilon\) around \(z_i\) and \(z_j\) are disjoint. So the variance of \(\sum_{i\in\mathcal I}A_i^0B_i^0\) is \(O(\epsilon^2)\), and for \(\lambda>0\)
\begin{equation*}
 \limsup_{R\to\infty}\Pz\Bigl(\Bigl|\mathsf S^{\mathcal I}-\frac2\theta\sum_{i\in\mathcal I}\int\varphi_i\,G\Bigr|\ge\lambda\Bigr)\le C\epsilon^2\lambda^{-2}.
\end{equation*}
By Proposition~\ref{prop:events} the same event has under \(\PS\) in the limit a probability of at most \(C(\epsilon^2\lambda^{-2})^{\lambda_*}\), with constants that do not depend on \(\epsilon\). The function \(W_S\) changes \(B_i\) by at most \(C\epsilon^3\), so it changes \(\mathsf S_\epsilon\) by \(O(\epsilon)\) in \(L^1(\PS)\). Together with the bound for \(\mathsf S_\epsilon\) in \(L^2(\PS)\) this proves \eqref{eq:contactS}.

\emph{The equation.} The function \(G-G_i\) has an integral in \(\pi\Z\) and vanishes within distance \(2\epsilon\) of \(z_i\). As \(\cO\) without a small disc is connected and the parity of \(h\) at each face is known, \(Y_i=\ee^{\ii H_S(G-G_i)}\) is a function of the arrows outside the disc with centre \(Rz_i\) and radius \(\frac32\epsilon R\). By Lemma~\ref{lem:harmonic} \(\ES[A_iY_i]\to0\) for each \(i\) and \(\epsilon\). Therefore
\begin{align*}
 \ES\bigl[H_S(-\Delta\varphi)\,\ee^{\ii H_S(G)}\bigr]&=\sum_i\ES\bigl[A_i\,\ee^{\ii H_S(G)}(1-\ee^{-\ii B_i})\bigr]+o(1)\\
 &=\ii\,\ES\bigl[\ee^{\ii H_S(G)}\,\mathsf S_\epsilon\bigr]+O\Bigl(\sum_i\ES|A_i|B_i^2\Bigr)+o(1).
\end{align*}
By \eqref{eq:ABS} the error term is \(O(\epsilon^{-2}\epsilon^4)\). With \eqref{eq:contactS} the claim follows if first \(R\to\infty\) and then \(\epsilon\to0\).
\end{proof}

\begin{corollary}\label{cor:shift}
Let \(\varphi,G\in C_c^\infty(\cO)\) be real, \(\int G\in\pi\Z\), and \(g=-\Delta\varphi\). Then
\begin{equation}\label{eq:shift}
 \ES\,\ee^{\ii H_S(G+g)}-\ee^{-\frac12\cov(g,g)-\cov(g,G)}\ \ES\,\ee^{\ii H_S(G)}\longrightarrow0 .
\end{equation}
\end{corollary}

\begin{proof}
Let \(f_R(s)=\ES\,\ee^{\ii H_S(G+sg)}\) for \(0\le s\le1\). By Lemma~\ref{lem:equation} and \eqref{eq:covpot}
\begin{equation*}
 f_R'(s)=\ii\,\ES\bigl[H_S(g)\,\ee^{\ii H_S(G+sg)}\bigr]=-\bigl(s\,\cov(g,g)+\cov(g,G)\bigr)f_R(s)+o(1)
\end{equation*}
for every \(s\), and by Lemma~\ref{lem:hmoments} the error is bounded uniformly in \(s\) and \(R\). Integrate the derivative of \(f_R(s)\exp(\frac{s^2}2\cov(g,g)+s\,\cov(g,G))\) over \([0,1]\) and use dominated convergence.
\end{proof}

\subsection{Far away and near a split edge}\label{ssec:ends}

The corollary covers only functions \(g=-\Delta\varphi\) for which \(\varphi\) vanishes near the points \(y_j\) and near infinity. For a general neutral \(g\) we have to cut off its potential. The next two lemmas show that this changes \(H_S(g)\) only a little.

\begin{lemma}\label{lem:far}
Let \(\varphi\) be a smooth real function on \(\R^2\) that is harmonic outside a disc, with \(|\varphi(z)|+|z||\nabla\varphi(z)|\le C/|z|\) for large \(|z|\). Let \(\chi\) be smooth with \(\chi(z)=0\) for \(|z|\le1\) and \(\chi(z)=1\) for \(|z|\ge2\), and let \(g^A=-\Delta(\chi(\cdot/A)\varphi)\). Then \(\lim_{A\to\infty}\limsup_{R\to\infty}\PS(|H_S(g^A)|>\lambda)=0\) for every \(\lambda>0\).
\end{lemma}

\begin{proof}
Let \(E\) be an event that depends on arrows in one of the four half planes \(\{\pm x_i>R\,r_1\}\), \(i\in\{1,2\}\), where \(r_1\) is so large that all points \(y_j\) lie in the square \(\{|x_1|,|x_2|<r_1-1\}\). Apply \eqref{eq:RP} with a horizontal or vertical mirror \(\ell\) at distance about \(\frac12R\) from the half plane. By \eqref{eq:markbound}
\begin{equation}\label{eq:halfplane}
 \PS(E)\le\frac{\zpl(\Rf S\cup S)^{1/2}}{\zpl(S)}\ \Ez[\Rf\one_E\,\one_E]^{1/2}\le C\,\Pz(E)^{1/2}
\end{equation}
for large \(R\), with a constant that does not depend on \(E\).

Let \(A\) be large. The function \(g^A\) is supported in \(\{A\le|z|\le2A\}\), and it is at most \(CA^{-3}\) there, because \(\varphi\) is harmonic. Since \(\varphi=O(|z|^{-1})\) and \(\nabla\varphi=O(|z|^{-2})\), the integral of \(\nabla\varphi\) over large circles tends to zero, so \(\int g^A=0\). The four sets \(\{\pm x_i>\frac12|z|\}\) cover the plane without \(0\), and in the cyclic order two consecutive ones overlap. With a partition of unity that is homogeneous of degree zero, and by moving the masses with smooth bumps of size \(A\) in the overlaps, \(g^A\) becomes a sum of four neutral functions \(g^A_i\). Each of them is supported in one of the four sets, in \(\{\frac12A\le|z|\le3A\}\), and is at most \(CA^{-3}\). As the total mass is zero, no mass has to be moved around the full circle. So \(h_R(g_i^A)\) is \(CA^{-1}\) times a block, with \(M\le CAR\). By Lemma~\ref{lem:blocks} and \eqref{eq:halfplane} \(\PS(|h_R(g^A_i)|>\lambda)\le C(\lambda A)^{-1/2}\). As \(S\) is neutral, \(W_S\) is bounded on \(\{|z|\ge\frac12A\}\) up to a constant. So \(|W_S(g_i^A)|\le CA^{-1}\).
\end{proof}

Now fix one of the points \(y_j\). Let \(\kappa_0\) be a smooth nondecreasing function on \(\R\) with \(\kappa_0=0\) on \((-\infty,1]\) and \(\kappa_0=1\) on \([2,\infty)\), and for \(a\in(0,1)\) let
\begin{equation}\label{eq:logcut}
 \chi_a(z)=\kappa_0\Bigl(\frac{\log|z-y_j|}{\log a}\Bigr),\qquad\int|\nabla\chi_a|^2=\frac{2\pi}{|\log a|}\int\kappa_0'(u)^2\,\dd u .
\end{equation}
So \(\chi_a=1\) for \(|z-y_j|\le a^2\) and \(\chi_a=0\) for \(|z-y_j|\ge a\).

\begin{lemma}\label{lem:near}
Let \(\varphi\) be a real harmonic function near \(y_j\), and let \(g_a=-\Delta(\chi_a\varphi)\). Then \(\lim_{a\to0}\limsup_{R\to\infty}\PS(|H_S(g_a)|>\lambda)=0\) for every \(\lambda>0\).
\end{lemma}

The function \(g_a\) is supported in the annulus \(a^2\le|z-y_j|\le a\), which surrounds the split edge. So Proposition~\ref{prop:events} does not apply. Instead we use the law of the height on a cylinder with one split edge, which is known from Section~5 of \cite{PeiS}. To get there, we need a statement about the passage from a torus to the plane. For \(t\in(0,1)\) and \(R\ge1\) let \(N_t=2\lceil R/(2t)\rceil\).

\begin{lemma}\label{lem:torusplane}
Let \(S_R\) be a neutral set of \(p\) split edges with midpoints \(Ry_j+o(R)\), \(y_j\) distinct, and let \(r_1>0\). There is a function \(\varepsilon(t)\) with \(\varepsilon(t)\to0\) as \(t\to0\) such that
\begin{equation*}
 \limsup_{R\to\infty}\ \sup_F\ \beta(R)^{-p/2}\,\bigl|\zeta_{N_t,N_t}(S_R;F)-\zpl(S_R;F)\bigr|\le\varepsilon(t),
\end{equation*}
where \(F\) runs over the functions with \(|F|\le1\) of the arrows in \(Q_{r_1R}(0)\).
\end{lemma}

\begin{proof}
We follow the proof of Theorem~S3. Let \(r_0=CR\) be so large that \(S_R\) and \(Q_{r_1R}(0)\) lie in \(Q_{r_0/2}(0)\). Apply \eqref{eq:twotoriF} to \(\TT_{N_t,N_t}\) and to \(\TT_{N',N'}\) with even \(N'\ge N_t\), and let \(N'\to\infty\). For large \(R\) the number \(J\) is at least \(J(t)\), and \(J(t)\to\infty\) as \(t\to0\). The sets \(S\cup\vartheta S\) in the definition of \(\mathfrak m\) consist of \(2p\) split edges with distances at least \(\delta R\), where \(\delta\) depends only on the points \(y_j\) and on \(r_1\). By Proposition~S4.1 for square tori their correlations are at most \(C\,\Phi(\lfloor\delta'R\rfloor)^p\), with \(C\) and \(\delta'>0\) that do not depend on the sizes of the tori. By Lemma~S7.1 and the convergence of \(\beta/\Phi\) we get \(\mathfrak m\le C\beta(R)^{p/2}\). The correlations of \(S\) are at most \(\mathfrak m\). So for every \(B\ge2\) the left side is at most \(C\varrho_B^{J(t)/2}+C\ee^{-aB}\). The infimum over \(B\) tends to zero as \(t\to0\).
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:near}}]
Let \(j=1\). The reversal of all arrows changes the signs of \(h\), of \(W_S\) and of all charges. So we may assume that \(\sigma_1=1\). Let \(E_a=\{|H_S(g_a)|>\lambda\}\). This event depends on the arrows within distance \(aR+C\) of \(Ry_1\).

\emph{Step 1. No other split edge at the same height.} Let \(y_1=0\) for simplicity. We claim that there is a neutral set \(S''\) of split edges, with midpoints \(Ry_i''+o(R)\) at distinct points \(y_1''=0,y_2'',\dots,y_{p''}''\), which contains the first split edge of \(S\), such that the second coordinate of \(y''_i\) is different from zero for \(i\ge2\), and such that for small \(a\) and large \(R\)
\begin{equation}\label{eq:sep}
 \PS(E_a)\le C\bigl[\beta(R)^{-p''/2}\,\zpl(S'';\one_{E_a})\bigr]^{1/4}.
\end{equation}
Let \(u>0\) be smaller than every positive first coordinate of the points \(y_i\), and choose it such that no \(y_i\) lies on the line \(x_1+x_2=u\). Let \(S_1\) be the part of \(S\) with \(x_1+x_2<u\), let \(S_2\) be the other part, and \(S'=\Rf S_1\cup S_1\). By \eqref{eq:RP}, \eqref{eq:markbound} and \(\Rf\one_E\,\one_E\le\one_E\)
\begin{equation*}
 \zpl(S;\one_{E_a})\le\zpl(\Rf S_2\cup S_2)^{1/2}\,\zpl(S';\one_{E_a})^{1/2}\le C\beta(R)^{|S_2|/2}\,\zpl(S';\one_{E_a})^{1/2} .
\end{equation*}
The mirror \(x_1+x_2=u\) maps \((b_1,b_2)\) to \((u-b_2,u-b_1)\). So an image has the second coordinate zero only if \(b_1=u\), which does not occur. The points \((b_1,0)\) of \(S\) with \(b_1>0\) are not in \(S_1\). So all points of \(S'\) with second coordinate zero, except \(y_1\), have a negative first coordinate. Now let \(v<0\), with \(|v|\) smaller than the modulus of these first coordinates and such that no point of \(S'\) has the first coordinate \(v\) or lies on the line \(x_1-x_2=v\). We repeat the step with the mirror \(x_1-x_2=v\) and keep the side \(x_1-x_2>v\), which contains \(y_1\). The points \((b_1,0)\) with \(b_1<0\) are on the other side. The mirror maps \((b_1,b_2)\) to \((b_2+v,b_1-v)\), so no image has the second coordinate zero. This gives \(S''\). The powers of \(\beta(R)\) match, because \(p=|S_1|+|S_2|\) and in the same way for the second step, and \(\zpl(S)\ge C^{-1}\beta(R)^{p/2}\).

\emph{Step 2. A strip on a torus.} From now on we write \(S\) and \(p\) for \(S''\) and \(p''\). Only in the definition of \(E_a\) the function \(W_S\) remains the old one. Let \(4d>0\) be smaller than the moduli of the second coordinates of \(y_2'',\dots,y_{p}''\). Let \(t\) be small, \(N=N_t\), and consider the torus \(\TT_{N,N}\). We use the notation of Section~2 of \cite{PeiS}: \(U=T/\Lambda_0\), \(v_k\) is the positive unit eigenvector of \(T\) in the block \(k\) with the eigenvalue \(\Lambda_k\le\Lambda_0\), and \(I_o\) is the matrix of a source of the type \(o\) (vertical or horizontal). Let \(l=\lfloor dR\rfloor\). For \(a<d/2\) let \(X^E\) be the matrix of the rows at distance at most \(l\) from the first split edge, with this split edge and the factor \(\one_{E_a}\), and divided by \(\Lambda_0\) for each row of vertices, and let \(X\) be the same matrix without the factor. So \(0\le X^E\le X\) entry by entry, and \(X=U^{l'}I_oU^{l''}\) with \(l',l''=l+O(1)\). The matrix of the rows at distance more than \(2l\) from the first split edge, divided in the same way, is denoted by \(X'\). As \(N\) is even, \(\Tr U^N\ge1\), and
\begin{equation*}
 \zeta_{N,N}(S;\one_{E_a})\le\Tr\bigl(X'\,U^lX^EU^l\bigr)\le\|X'\|_\HS\,\|U^lX^EU^l\|_\HS ,
\end{equation*}
if we write the \(l\) rows on each side as \(U^l\), which changes numbers of rows by \(O(1)\) only. By (S3.3) \(\|X'\|_\HS^2=\Tr U^{M}\,\zeta_{N,M}(S^\circ\cup\vartheta S^\circ)\), where \(M\in[N,2N]\) is twice the number of rows of \(X'\), \(S^\circ\) are the other \(p-1\) split edges, and \(\vartheta\) is a reflection in a horizontal line. The distances in \(S^\circ\cup\vartheta S^\circ\) are at least \(c_tN\). So by Proposition~S4.1 and Lemma~S7.1 \(\|X'\|_\HS\le C_t\,\Phi(N)^{(p-1)/2}\), and
\begin{equation}\label{eq:onestrip}
 \beta(R)^{-p/2}\,\zeta_{N,N}(S;\one_{E_a})\le C_t\,\|L\|_\HS,\qquad L=\Phi(N)^{-1/2}\,U^lX^EU^l .
\end{equation}

\emph{Step 3. Finitely many matrix elements.} The entries of \(U\) are nonnegative. By Lemma~S5.1 the matrix \(\Phi(N)^{-1/2}U^{\lfloor l/2\rfloor}X^EU^{\lfloor l/2\rfloor}\) has a Hilbert--Schmidt norm of at most \(C_t\), because this holds for \(X\) in place of \(X^E\). For \(D>0\) let \(\Pi_D\) be the orthogonal projection on the span of the eigenvectors of \(U\) whose eigenvalues have modulus at least \(\ee^{-D/N}\). Then \(\|(1-\Pi_D)U^{\lceil l/2\rceil}\|\le\ee^{-c_tD}\), and as in (S6.2)
\begin{equation*}
 \|L-\Pi_DL\,\Pi_D\|_\HS\le C_t\,\ee^{-c_tD}.
\end{equation*}
By Section~6.1 of \cite{PeiS} the following holds for all but countably many \(D\). For large \(N\) the range of \(\Pi_D\) has an orthonormal basis of vectors \(e_{\mathbf l}^N(k)\) in the blocks \(k\), where \((k,\mathbf l)\) runs through a finite set that does not depend on \(N\). By Lemma~S6.2(b) and (S5.16), for every such \(D\) and every \(\epsilon'>0\) there is a constant \(C_{D,\epsilon'}\) such that for each of them and all large \(N\) there is a vector \(b\) with
\begin{equation*}
 \|e_{\mathbf l}^N(k)-b\|\le\epsilon',\qquad|b|\le C_{D,\epsilon'}\,v_k\quad\text{entry by entry}.
\end{equation*}
As \(L\) has nonnegative entries and maps the block \(k\) to the block \(k-1\),
\begin{equation*}
 \bigl|\langle e_{\mathbf l'}^N(k-1),L\,e_{\mathbf l}^N(k)\rangle\bigr|\le C_t\,\epsilon'+C_{D,\epsilon'}^2\,\langle v_{k-1},L\,v_k\rangle .
\end{equation*}

\emph{Step 4. One split edge on a cylinder.} Section~5 of \cite{PeiS} considers the cylinder \((\Z/N\Z)\times\Z\) with one source of the type \(o\) in the column \(0\), in the block \(k\) below and in the block \(k-1\) above, and the law \(\nu_N\) of the arrows with \(v_k\) and \(v_{k-1}\) at the two ends. Lengths are divided by \(N\), and the midpoint of the source is the origin of \(\R/\Z\times\R\). By (S7.3) and Lemma~S7.1 the numbers \(\langle v_{k-1},I_ov_k\rangle^2/\Phi(N)\) converge to a positive number for all \(o\) and \(k\). So the assumptions of that section hold for all \(o\) and \(k\), and, since \(\Lambda_k\le\Lambda_0\),
\begin{equation}\label{eq:nubound}
 \langle v_{k-1},L\,v_k\rangle\le\Phi(N)^{-1/2}\,\langle v_{k-1},I_ov_k\rangle\,\nu_N(E_a)\le C_k\,\nu_N(E_a)
\end{equation}
for large \(N\). Let \(W_k(w)=2k\operatorname{Re}w+\frac1\pi\arg(1-\ee^{-2\pi\ii w})\) and \(H_N=h-W_k\). By Proposition~S5.5, \(\nu_N[\ee^{\ii H_N(f)}]\to\one_{\{\int f=0\}}\,\ee^{-\frac12\cK(f,f)}\) for real smooth \(f\) with compact support in the cylinder without the origin and \(\int f\in\pi\Z\), where \(\cK(w,w')=-\frac1{\pi\theta}\log|2\sin\pi(w-w')|\).

We express \(E_a\) in the coordinate \(w=(Rz-x_1)/N\), where \(x_1\) is the midpoint of the source. Let \(f_R(w)=(N/R)^2g_a((Nw+x_1)/R)\) and \(f(w)=t^{-2}g_a(y_1+w/t)\). The functions \(f_R\) are neutral, and they converge to \(f\) uniformly, with supports in one compact subset of the cylinder without the origin. So by (S5.10) and a partition of unity \(H_N(f_R)-H_N(f)\to0\) in \(L^2(\nu_N)\). In a small disc around \(y_1\) the function \(z\mapsto W_k(t(z-y_1))-W_S(z)\) is single valued and harmonic, because both functions increase by \(2\) around \(y_1\), and \(\chi_a\varphi\) is smooth with compact support in this disc. So its integral against \(g_a=-\Delta(\chi_a\varphi)\) vanishes, and
\begin{equation*}
 h_R(g_a)-W_S(g_a)=H_N(f)+o(1)\qquad\text{in }L^2(\nu_N).
\end{equation*}
By the convergence for \(sf\), \(s\in\R\), the variable \(H_N(f)\) converges in law to a centred Gaussian variable with the variance \(\cK(f,f)\). We have \(f=-\Delta\varphi_t\) with \(\varphi_t(w)=(\chi_a\varphi)(y_1+w/t)\) and \(-\Delta\cK(\cdot,w')=\frac2\theta\delta_{w'}\) on the cylinder. Therefore
\begin{equation*}
 \cK(f,f)=\frac2\theta\int|\nabla\varphi_t|^2=\frac2\theta\int|\nabla(\chi_a\varphi)|^2,\qquad\limsup_{R\to\infty}\nu_N(E_a)\le\frac4{\lambda^2}\,\cK(f,f)\le\frac C{\lambda^2|\log a|}
\end{equation*}
for small \(a\), by \eqref{eq:logcut} and because \(\varphi\) and \(\nabla\varphi\) are bounded near \(y_1\).

\emph{Conclusion.} We fix \(D\) and then \(\epsilon'\). The rank of \(\Pi_D\) is bounded for fixed \(D\). By Steps~3 and~4, if we let first \(R\to\infty\) and then \(a\to0\), after that \(\epsilon'\to0\) for fixed \(D\), and at last \(D\to\infty\), we get \(\lim_{a\to0}\limsup_{R\to\infty}\|L\|_\HS=0\) for every small \(t\). By \eqref{eq:onestrip} and Lemma~\ref{lem:torusplane}
\begin{equation*}
 \limsup_{a\to0}\ \limsup_{R\to\infty}\ \beta(R)^{-p/2}\,\zpl(S;\one_{E_a})\le\varepsilon(t).
\end{equation*}
Let \(t\to0\), and use \eqref{eq:sep}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:height}(a)}\label{ssec:heightproof}

\begin{proposition}\label{prop:neutral}
Let \(g,G\in C_c^\infty(\cO)\) be real, \(\int g=0\) and \(\int G\in\pi\Z\). Then \eqref{eq:shift} holds.
\end{proposition}

\begin{proof}
Let \(\varphi(z)=-\frac1{2\pi}\int\log|z-z'|\,g(z')\,\dd z'\). This is a smooth function with \(-\Delta\varphi=g\). It is harmonic outside the support of \(g\), in particular near the points \(y_j\), and since \(\int g=0\), \(\varphi=O(|z|^{-1})\) and \(\nabla\varphi=O(|z|^{-2})\) at infinity. For small \(a\) let \(\chi_a^{(j)}\) be the function \eqref{eq:logcut} for \(y_j\), and let \(\chi\) be as in Lemma~\ref{lem:far}, \(A=1/a\). Put
\begin{equation*}
 \varphi_a=\varphi\,\Bigl(1-\sum_j\chi_a^{(j)}-\chi(\cdot/A)\Bigr)\in C_c^\infty(\cO),\qquad g_a=-\Delta\varphi_a .
\end{equation*}
Then \(H_S(g)-H_S(g_a)=\sum_jH_S(-\Delta(\chi_a^{(j)}\varphi))+H_S(-\Delta(\chi(\cdot/A)\varphi))\). By Lemmas~\ref{lem:near} and~\ref{lem:far} this tends to zero in probability under \(\PS\), if first \(R\to\infty\) and then \(a\to0\). So
\begin{equation*}
 \lim_{a\to0}\limsup_{R\to\infty}\bigl|\ES\,\ee^{\ii H_S(G+g)}-\ES\,\ee^{\ii H_S(G+g_a)}\bigr|=0 .
\end{equation*}
Corollary~\ref{cor:shift} applies to \(g_a\). By \eqref{eq:covpot} \(\cov(g_a,G)=\frac2\theta\int\varphi_aG=\frac2\theta\int\varphi\,G=\cov(g,G)\) for small \(a\). The second equality holds because \(\varphi_a=\varphi\) on the support of \(G\), and the last one because \(\frac2\theta\varphi=\int\cov(\cdot,z')\,g(z')\,\dd z'\) by the definition of \(\varphi\). Similarly \(\cov(g_a,g_a)=\frac2\theta\int|\nabla\varphi_a|^2\) and \(\cov(g,g)=\frac2\theta\int|\nabla\varphi|^2\). By \eqref{eq:logcut} and the decay of \(\varphi\) the functions \(\nabla(\chi_a^{(j)}\varphi)\) and \(\nabla(\chi(\cdot/A)\varphi)\) tend to zero in \(L^2\). So \(\cov(g_a,g_a)\to\cov(g,g)\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:height}(a)}]
If \(\int g=0\), this is Proposition~\ref{prop:neutral} with \(G=0\). Let \(\int g=\pi q\) with \(q\ne0\). Let \(b\) be a smooth probability density supported in the unit disc, and for large \(A\) let \(G^A(z)=\pi q\,A^{-2}\,b((z-5Ae_1)/A)\). Its support is in \(\cO\), and \(\int G^A=\pi q\). We apply the proposition to the neutral function \(g-G^A\) and to \(G^A\). As
\begin{equation*}
 \tfrac12\cov(g-G^A,g-G^A)+\cov(g-G^A,G^A)=\tfrac12\cov(g,g)-\tfrac12\cov(G^A,G^A)
\end{equation*}
and \(|\ES\,\ee^{\ii H_S(G^A)}|\le1\), we get
\begin{equation*}
 \limsup_{R\to\infty}\bigl|\ES\,\ee^{\ii H_S(g)}\bigr|\le\exp\bigl(-\tfrac12\cov(g,g)+\tfrac12\cov(G^A,G^A)\bigr).
\end{equation*}
Here \(\cov(G^A,G^A)=-\frac{\pi q^2}\theta\log A+C_b\), and this tends to \(-\infty\) as \(A\to\infty\).
\end{proof}

By the theorem of Cram\'er and Wold this gives the joint law of finitely many variables \(H_S(g_a)\) with neutral \(g_a\). By Lemma~\ref{lem:hmoments} their moments converge as well. The proof uses \inp{E4} and \inp{E7} from the papers on electric fields, and no statement about \(U_\pm\).

\section{Currents and split edges}\label{sec:currents}

An increment of the height over a distance of a few faces is of order one, and a current is \(R\) times such an increment. So the bounds of Section~\ref{sec:words} are too weak by a factor \(R\) for each current. This factor comes from the positions: correlations are smooth functions of the position of an increment, on the scale \(R\). In this section we prove this for words with all kinds of letters. Then we compute the limits for words without electric fields.

\subsection{Letters and bounds}\label{ssec:curletters}

Let \(u_+=(1,1)\) and \(u_-=(1,-1)\), and let \(\Lambda=\Z u_++\Z u_-\) be the lattice of the vectors \((n_1,n_2)\in\Z^2\) with \(n_1+n_2\) even. The translations by \(\Lambda\) preserve the types of the vertices and the colours of the faces. For \(u\in\{u_+,u_-\}\) and a face \(f\) let
\begin{equation}\label{eq:G}
 G_u(f)=R\,\bigl(h(f+u)-h(f)\bigr).
\end{equation}
All increments that we need are combinations of these. For the increments in \eqref{eq:DJ}
\begin{equation}\label{eq:DG}
 D_x(f)=\tfrac12\bigl(G_{u_+}(f)+G_{u_-}(f+u_+)\bigr),\qquad D_y(f)=\tfrac12\bigl(G_{u_+}(f)-G_{u_-}(f+2e_2)\bigr),
\end{equation}
because \(u_++u_-=2e_1\) and \(2e_2+u_-=u_+\).

In this section a word consists of split edges, electric fields \(W_s(v)\) and blocks. We use the following bound. \emph{For every compact set \(\mathcal A\) of \(n\)-tuples of distinct points there are \(C,\rho_0,R_0\) such that}
\begin{equation}\label{eq:wordbound}
 |\Lw(\mathbf w)|\le C\qquad(R\ge R_0)
\end{equation}
\emph{for all words with \(n\) letters whose centres form a tuple in \(\mathcal A\) and whose blocks have radius at most \(\rho_0\).} The bound holds for blocks in all \(\cB_M\) with \(M\ge1\). If the word contains an electric field, this is Proposition~\ref{prop:words}. If it contains none, it follows from \eqref{eq:markbound}, Corollary~\ref{cor:moments}, or Lemma~\ref{lem:blocks} if there are no split edges, and H\"older's inequality. So for words without electric fields no result about electric fields is used.

\subsection{One gap}\label{ssec:gap}

\begin{lemma}\label{lem:gap}
Let a mirror \(\ell\) separate the word \(\mathbf w=Q\,Q'\) into the letters \(Q\) and \(Q'\) on its two sides, without meeting their supports. Let \(u\) be the vector orthogonal to \(\ell\) that points to the side of \(Q'\), \(u\in\{\pm2e_1,\pm2e_2\}\) if \(\ell\) is horizontal or vertical and \(u\in\{\pm u_+,\pm u_-\}\) if \(\ell\) is a diagonal. Let \(\tau^jQ'\) be the translate of \(Q'\) by \(ju\). There is a holomorphic function \(G\) on \(\{w\in\C:\operatorname{Re}w>0\}\) with
\begin{equation*}
 G(j)=\Lw(Q\,\tau^jQ')\quad(j=1,2,\dots),\qquad|G(w)|\le\Lw(\Rf Q\,Q)^{1/2}\,\Lw(\Rf Q'\,Q')^{1/2}.
\end{equation*}
\end{lemma}

\begin{proof}
On finite linear combinations \(B\) of words on the side of \(Q'\) consider the form \(\langle B,B'\rangle=\Lw(\Rf B\,B')\). By Proposition~\ref{prop:refl} it is Hermitian and positive semidefinite, and \(\langle B,\tau B'\rangle=\langle\tau B,B'\rangle\) by translation invariance. The translation \(\tau\) maps words to words, because \(u\in\Lambda\). The image of \(\ell\) under the translation by \(u/2\) is again a mirror \(\ell'\), and it separates \(\tau B\) from its image under \(\ell'\). If \(\Rf'\) belongs to \(\ell'\), then \(\Rf'\tau B=\Rf B\). Hence \(\langle B,\tau B\rangle=\Lw(\Rf'(\tau B)\,\tau B)\ge0\).

Let \(a_i=\langle B,\tau^iB\rangle\) for \(i\ge0\). For even \(i\) this is \(\|\tau^{i/2}B\|^2\), and for odd \(i\) it is \(\langle\tau^{(i-1)/2}B,\tau\tau^{(i-1)/2}B\rangle\). So \(a_i\ge0\). By the inequality of Cauchy and Schwarz for the two positive forms \(\langle\cdot,\cdot\rangle\) and \(\langle\cdot,\tau\,\cdot\rangle\) we have \(a_i^2\le a_{i-1}a_{i+1}\) for \(i\ge1\). For fixed \(R\) the sequence is bounded, because the functions are bounded and \(\zpl(S)\le1\). A bounded log-convex sequence of nonnegative numbers does not increase. So \(\|\tau B\|^2=a_2\le a_0=\|B\|^2\), and \(\tau\) defines a selfadjoint operator \(\mathsf T\) with \(0\le\mathsf T\le1\) on the completion of the quotient by the null vectors. Put \(G(w)=\langle\Rf Q,\mathsf T^wQ'\rangle\), where \(\mathsf T^w=0\) on the kernel of \(\mathsf T\). This function is holomorphic for \(\operatorname{Re}w>0\), and \(\|\mathsf T^w\|\le1\).
\end{proof}

The words \(\Rf Q\,Q\) and \(\Rf Q'\,Q'\) contain at most twice as many letters as \(\mathbf w\). Their centres have distances that are bounded below in terms of those of \(\mathbf w\) and of the distance to the mirror. So \eqref{eq:wordbound} bounds \(G\).

\subsection{Differences at separate diagonal projections}\label{ssec:differences}

Consider a word \(\mathbf w\) with a distinguished block \(Y_1\). For \(n\in\Lambda\) let \(\mathcal G(n)\) be the value of \(\Lw\) for the word in which \(Y_1\) is translated by \(n\), as a whole and with the same coefficients. For \(u\in\{u_+,u_-\}\) let \(\Delta_u\mathcal G(n)=\mathcal G(n+u)-\mathcal G(n)\).

\begin{lemma}\label{lem:differences}
Let \(\mu,D>0\) and \(n_0,q\in\N\). There are \(C,\rho,R_0\) such that the following holds for \(R\ge R_0\). Let \(\mathbf w\) be a word with at most \(n_0\) letters, with centres in a disc of radius \(D\), such that for every two centres \(x,x'\) both numbers \((x_1+x_2)-(x_1'+x_2')\) and \((x_1-x_2)-(x_1'-x_2')\) have modulus at least \(\mu\). Let the blocks have radii at most \(\rho\). Then
\begin{equation*}
 |\Delta_u^q\mathcal G(n)|\le C\,R^{-q}\qquad\text{for }u\in\{u_+,u_-\}\text{ and }|n|\le\rho R .
\end{equation*}
\end{lemma}

\begin{proof}
By symmetry let \(u=u_+\), and by a change of \(\mathbf w\) let \(n=0\), with \(\mu/2\) in place of \(\mu\). Order the letters by the value of \(x_1+x_2\) at their centres. The translation of \(Y_1\) by \(ju_+\) is the translation of all letters from \(Y_1\) on by \(ju_+\), followed by the translation of all letters after \(Y_1\) by \(-ju_+\). So it changes at most two gaps in this order, and it does not change the values of \(x_1-x_2\). Let \(H(j_1,j_2)\) be the value of \(\Lw\) if all letters from \(Y_1\) on are translated by \(j_1u_+\) and all letters after \(Y_1\) are in addition translated by \(-j_2u_+\). Then \(\mathcal G(ju_+)=H(j,j)\). If \(Y_1\) is the first letter, \(H\) does not depend on \(j_1\) by translation invariance, and if it is the last one, there is no \(j_2\). Let \(j_1,j_2\) have modulus at most \(3J\) with \(J=\lfloor\mu R/40\rfloor\). One step changes a value of \(x_1+x_2\) by \(2/R\). So all differences of \(x_1+x_2\) stay at least \(\mu/8\), the centres stay in a compact set of tuples of distinct points, and \(|H|\le C\) by \eqref{eq:wordbound}.

\emph{Differences in one variable.} Fix \(j_2\), and consider \(j_1\in[-J,J]\). Start with the word for \(j_1=-2J\). There is a diagonal mirror in the middle of the gap before \(Y_1\), at a distance from the centres that is bounded below. By Lemma~\ref{lem:gap} and \eqref{eq:wordbound} there is a holomorphic function \(G\), \(|G|\le C\), on \(\{\operatorname{Re}w>0\}\) with \(H(j_1,j_2)=G(j_1+2J)\). By Cauchy's estimate on discs of radius \(J/2\) its derivatives satisfy \(|G^{(i)}|\le C_iJ^{-i}\) on \([J/2,4J]\). Hence \(|\Delta_1^iH|\le C_iR^{-i}\) for \(|j_1|\le J/2\) and all \(i\ge0\). The same holds in the variable \(j_2\).

\emph{Differences along the diagonal.} Let \(q\ge1\). For \(l=1,2,4,\dots\) with \(ql\le J/2\) let \(P_l\) be the polynomial of degree at most \(q\) in each variable that agrees with \(H\) on \(\{0,l,\dots,ql\}^2\). In one variable the error of the interpolation at the nodes \(0,l,\dots,ql\) at an integer \(i\in[0,ql]\) is \(\prod_b(i-bl)\) times a divided difference of order \(q+1\) with integer nodes in \([0,ql]\), and this divided difference is at most \(\sup|\Delta^{q+1}H|/(q+1)!\). The norm of the interpolation as a map on functions on \([0,ql]\) depends on \(q\) only. Interpolating in one variable after the other we get
\begin{equation*}
 |H-P_l|\le C(l/R)^{q+1}\qquad\text{on the integer points of }[0,ql]^2 .
\end{equation*}
So \(|P_{2l}-P_l|\le C(l/R)^{q+1}\) on the nodes of the scale \(l\). As a polynomial in \(j_1/l\) and \(j_2/l\) the difference \(P_{2l}-P_l\) has coefficients of this order. The \(q\)-th difference at \(0\) in the direction \((1,1)\) annihilates all monomials of total degree less than \(q\). So for \(P_{2l}-P_l\) it is at most \(Cl^{-q}(l/R)^{q+1}=ClR^{-q-1}\). For the largest \(l\), which is of order \(R\), the polynomial \(P_l\) has bounded coefficients in the variables \(j/l\), and its \(q\)-th difference is \(O(R^{-q})\). Finally \(P_1\) agrees with \(H\) at all points that enter the \(q\)-th difference. We sum over \(l\). The \(q\)-th difference of \(j\mapsto H(j,j)\) at \(0\) is at most \(CR^{-q}+C\sum_{l\le CR}lR^{-q-1}\le CR^{-q}\).
\end{proof}

It is important that the coefficients of the block do not change with \(n\).

\subsection{Filters}\label{ssec:filters}

We replace an increment by an average of increments over a region of size \(M\), and compare the scales \(M\) and \(2M\). The averages have vanishing moments, so that their difference is a difference of high order in the position.

Fix an integer \(k_0\ge1\). Let \(\chi\ge0\) be a smooth function on \(\R\), positive on \((-1,1)\) and zero outside. For large \(M\) there is a polynomial \(\pi_M\) of degree less than \(k_0\) such that \(q_M(i)=M^{-1}(\chi\pi_M)(i/M)\) satisfies
\begin{equation}\label{eq:qmoments}
 \sum_{i\in\Z}q_M(i)\,i^b=\one_{\{b=0\}}\qquad(0\le b<k_0).
\end{equation}
Indeed the coefficients of \(\pi_M\) solve a linear system whose matrix converges to the matrix of the moments \(\int\chi(x)x^{a+b}\dd x\), which is positive definite. So \(\pi_M\) exists for \(M\ge M_0(k_0)\), and \(\chi\pi_M\) converges to a smooth function \(\psi\) with all derivatives, \(\int\psi=1\). For \(M<M_0\) let \(q_M(0)=1\) and \(q_M(i)=0\) for \(i\ne0\). Then \eqref{eq:qmoments} holds for all \(M\ge1\), \(q_M\) is supported in \([-M,M]\), and with the backward difference \(\nabla q(i)=q(i)-q(i-1)\)
\begin{equation}\label{eq:qbounds}
 |q_M|\le CM^{-1},\qquad|\nabla q_M|\le CM^{-2}.
\end{equation}
The constants depend on \(k_0\). For \(u\in\{u_+,u_-\}\) let
\begin{equation}\label{eq:GM}
 G_{u,M}(f)=\sum_{n\in\Z^2}q_M(n_1)\,q_M(n_2)\,G_u(f+n_1u_++n_2u_-),\qquad s=\frac MR .
\end{equation}
So \(G_{u,1}=G_u\) if \(M_0>1\), which we may assume.

\begin{lemma}\label{lem:filters}
\begin{enumerate}
\item[\textup{(a)}] For every \(M\ge1\) the functions \(sG_{u,M}(f)\) and \(sG_{u,2M}(f)\) are constants, bounded in terms of \(k_0\), times blocks with centre \(f\) and radius at most \(Cs\).
\item[\textup{(b)}] In a word as in Lemma~\textup{\ref{lem:differences}} let one letter be the \emph{detail} \(s(G_{u,M}-G_{u,2M})(f)\), with \(s\) small enough, in terms of \(k_0\) and the constants of that lemma. Then \(|\Lw(\mathbf w)|\le C\,s^{k_0}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:G}, \(sG_u(f')=M(h(f'+u)-h(f'))\). Let \(u=u_+\). A summation by parts in \eqref{eq:GM} gives \(sG_{u,M}(f)=\sum_na(n)\,h(f+n_1u_++n_2u_-)\) with \(a(n)=-M(\nabla q_M)(n_1)\,q_M(n_2)\). So \(\sum_na(n)=0\) and \(|a(n)|\le CM^{-2}\), and the faces that occur are at distance at most \(2M+1\) from \(f\). The case \(u=u_-\) is the same. Also \(sG_{u,2M}=\frac12(2s)G_{u,2M}\).

(b) Let \(d_M=q_M-q_{2M}\). The coefficients of the difference are
\begin{equation*}
 q_M\otimes q_M-q_{2M}\otimes q_{2M}=d_M\otimes q_M+q_{2M}\otimes d_M .
\end{equation*}
By \eqref{eq:qmoments} the moments of \(d_M\) of order less than \(k_0\) vanish. Let
\begin{equation*}
 p_M(i)=M^{-k_0}\sum_{j\le i}\binom{i-j+k_0-1}{k_0-1}d_M(j).
\end{equation*}
This is \(M^{-k_0}\) times the \(k_0\)-fold sum of \(d_M\), so \(d_M=M^{k_0}\nabla^{k_0}p_M\). For \(i\ge2M\) the sum runs over the whole support of \(d_M\), and the binomial coefficient is a polynomial of degree \(k_0-1\) in \(j\). So \(p_M\) is supported in \([-2M,2M]\). As \(d_M\) has at most \(4M+1\) entries of modulus at most \(CM^{-1}\), and the binomial coefficients are at most \(CM^{k_0-1}\) here,
\begin{equation}\label{eq:pbounds}
 |p_M|\le CM^{-1},\qquad|\nabla p_M|\le CM^{-2}.
\end{equation}
For the second bound sum \(k_0-1\) times instead of \(k_0\) times. If \(k_0=1\), then \(\nabla p_M=M^{-1}d_M\). Consider
\begin{equation*}
 Y(f)=s\sum_{n\in\Z^2}p_M(n_1)\,q_M(n_2)\,G_u(f+n_1u_++n_2u_-).
\end{equation*}
By \eqref{eq:qbounds}, \eqref{eq:pbounds} and the computation in (a), for \(u=u_+\) and for \(u=u_-\), this is a constant times a block with centre \(f\) and radius at most \(Cs\). A summation by parts, \(k_0\) times in the variable \(n_1\), gives
\begin{equation*}
 s\sum_nd_M(n_1)\,q_M(n_2)\,G_u(f+n_1u_++n_2u_-)=(-1)^{k_0}M^{k_0}\,\bigl(\Delta_{u_+}^{k_0}Y\bigr)(f).
\end{equation*}
By Lemma~\ref{lem:differences} with \(q=k_0\) its correlation with the other letters is at most \(CM^{k_0}R^{-k_0}=Cs^{k_0}\). The part with \(q_{2M}\otimes d_M\) is the same with \(u_-\) and \(u_+\) exchanged.
\end{proof}

\subsection{Arbitrary positions}\label{ssec:transport}

Lemma~\ref{lem:filters}(b) needs separate projections. On a row of sites all points have the same height, but their diagonal projections are separate. In general diagonal projections can coincide, and we move the letters by analytic continuation.

\begin{lemma}\label{lem:transport}
Let \(x_1,\dots,x_n\) be distinct points of \(\R^2\). There is \(\nu\in(0,1]\) that depends only on these points, and for every \(k_0\) there are \(C,s_0,R_1\), with the following property. Let \(R\ge R_1\), \(s=M/R\le s_0\), and let \(\mathbf w\) be a word with centres at distance at most \(s_0\) from \(x_1,\dots,x_n\). Let one letter be a detail \(s(G_{u,M}-G_{u,2M})\), and let every other block be of the form \(sG_{u',M}\) or \(sG_{u',2M}\). Then \(|\Lw(\mathbf w)|\le C\,s^{\nu k_0}\).
\end{lemma}

\begin{proof}
\emph{Classes.} Let \(\xi_1<\dots<\xi_{d_1+1}\) be the different first coordinates of the points \(x_i\), and \(\upsilon_1<\dots<\upsilon_{d_2+1}\) the different second coordinates. The letter \(i\) belongs to the class \(r_i\) of the first coordinate and to the class \(t_i\) of the second one. The classes are fixed by the points \(x_i\). For two letters of one class the order of their centres is irrelevant. For \(b\in(\frac2R\Z)^{d_1}\) and \(b'\in(\frac2R\Z)^{d_2}\) we translate the letter \(i\) by the vector
\begin{equation*}
 \Bigl(\sum_{j<r_i}b_j,\ \sum_{j<t_i}b'_j\Bigr)
\end{equation*}
in units of \(R\). On the lattice this is a vector in \(2\Z^2\subset\Lambda\). Let \(F(b,b')\) be the value of \(\Lw\) for the translated word. Let \(g_0\) be the smallest distance between two of the \(\xi_j\) or two of the \(\upsilon_j\), and \(\mathsf a=g_0/50\). If all parameters are in \([-\mathsf a,\mathsf a]\), or one of them is in \([-11\mathsf a,\mathsf a]\) and the others are in \([-\mathsf a,\mathsf a]\), then the classes keep their order, and the gaps between consecutive classes are at least \(g_0/2\) for small \(s_0\). Two letters differ in at least one class. So all centres have distances at least \(g_0/2\), and by \eqref{eq:wordbound} \(|F|\le C\) if \(s_0\) is small. By Lemma~\ref{lem:filters}(a) the detail is a constant times a block. The same bound holds for the reflected words \(\Rf Q\,Q\) if the mirror is in the middle of a gap between two classes.

\emph{A box in which all diagonal projections are separate.} For two letters the difference of \(x_1+x_2\), and also the difference of \(x_1-x_2\), is an affine function of \((b,b')\), in which at least one variable has the coefficient \(1\) or \(-1\), because the letters differ in a class. These finitely many functions are not constant. So there are closed intervals \(I_h\subset(-\mathsf a,\mathsf a)\), \(h\le d=d_1+d_2\), and \(\mu>0\) such that all these differences have modulus at least \(2\mu\) on \(\prod_hI_h\) for the points \(x_i\), and at least \(\mu\) for the actual centres if \(s_0\) is small. The number \(\mathsf a\), the intervals and \(\mu\) do not depend on \(k_0\). By Lemma~\ref{lem:filters}(b)
\begin{equation*}
 |F|\le Cs^{k_0}\qquad\text{on the grid points of }\prod_hI_h .
\end{equation*}
If \(d=0\), there is only one letter, and the bound holds directly.

\emph{One variable.} Let \(I\) be one of the intervals and \(\mathsf l\) its length. Fix the other variables, and suppose that \(|F|\le Cs^P\) for the grid points of this variable in \(I\). We apply Lemma~\ref{lem:gap} with a horizontal or vertical mirror in the gap between two classes that is changed by this variable, starting from a grid point in \([-10\mathsf a-\frac2R,-10\mathsf a]\). It shows that \(F\) is the restriction to the grid points in \([-\mathsf a,\mathsf a]\) of a function that is holomorphic and bounded by \(C\) on \(\{|w|\le8\mathsf a\}\). Let \(\gamma\in(0,1)\) and \(N=\lfloor\gamma P\log(1/s)\rfloor\). Since \(1/R\le s\), the number \(N/R\) is as small as we like if \(s_0\) is small. So there are grid points \(\omega_0<\dots<\omega_N\) in \(I\) with \(|\omega_i-\omega_j|\ge c_1|i-j|/N\), where \(c_1>0\) depends only on \(\mathsf l\). The polynomial of degree \(N\) that interpolates \(F\) at these points is on \([-\mathsf a,\mathsf a]\) at most
\begin{equation*}
 Cs^P\sum_{i=0}^N\frac{(2\mathsf a)^N(N/c_1)^N}{i!\,(N-i)!}\le Cs^P\,C_2^N
\end{equation*}
with \(C_2>1\) depending only on \(\mathsf a\) and \(c_1\). By the contour formula for the remainder on the circle \(|w|=8\mathsf a\) the difference between \(F\) and the polynomial is at most \(\frac87C\,(2/7)^{N+1}\) on \([-\mathsf a,\mathsf a]\). We choose \(\gamma\) with \(\gamma\log C_2\le\frac12\). Then \(s^PC_2^N\le s^{P/2}\) and \((2/7)^{N+1}\le s^{\gamma P\log(7/2)}\). So \(|F|\le Cs^{\nu_0P}\) on the grid points of \([-\mathsf a,\mathsf a]\), with \(\nu_0=\min(\frac12,\gamma\log\frac72)\). This number does not depend on \(P\) or \(k_0\).

\emph{All variables.} We enlarge the intervals \(I_h\) to \([-\mathsf a,\mathsf a]\) one after the other, starting with \(P=k_0\). After \(d\) steps we have the bound at \((b,b')=0\) with \(\nu=\nu_0^d\).
\end{proof}

\subsection{From increments to averages}\label{ssec:telescoping}

\begin{proposition}\label{prop:telescoping}
Let the midpoints of the split edges \(S_R\), the vertices \(v_1,\dots,v_k\) and the faces \(f_1,\dots,f_m\), divided by \(R\), converge to distinct points, and let \(u_1,\dots,u_m\in\{u_+,u_-\}\). There are an integer \(k_0\) and numbers \(C,t_0>0\) such that for \(0<t\le t_0\) and all \(R\ge R_1(t)\)
\begin{equation}\label{eq:telescoping}
 \Bigl|\Lw\Bigl(S_R\prod_{i\le k}W_{s_i}(v_i)\prod_{a\le m}G_{u_a}(f_a)\Bigr)-\Lw\Bigl(S_R\prod_{i\le k}W_{s_i}(v_i)\prod_{a\le m}G_{u_a,M_*}(f_a)\Bigr)\Bigr|\le C\,t,
\end{equation}
where \(M_*\) is the largest power of two with \(M_*\le tR\). In particular
\begin{equation}\label{eq:Gbounded}
 \limsup_{R\to\infty}\Bigl|\Lw\Bigl(S_R\prod_{i\le k}W_{s_i}(v_i)\prod_{a\le m}G_{u_a}(f_a)\Bigr)\Bigr|<\infty .
\end{equation}
Both bounds are uniform for limit points in a compact set of tuples of distinct points.
\end{proposition}

\begin{proof}
Let \(\nu\) be the exponent of Lemma~\ref{lem:transport} for the limit points of all letters, and choose \(k_0\) with \(\nu k_0\ge m+1\). For \(M=1,2,4,\dots\) we replace \(G_{u_a,M}\) by \(G_{u_a,2M}\) for one \(a\) after the other. Each replacement changes the correlation by \(s^{-m}\) times the correlation of a word as in Lemma~\ref{lem:transport}, \(s=M/R\). So the change is at most \(Cs^{\nu k_0-m}\le Cs\). We sum over the powers of two with \(M\le M_*/2\). This proves \eqref{eq:telescoping}. By Lemma~\ref{lem:filters}(a) and \eqref{eq:wordbound} the second correlation in \eqref{eq:telescoping} is at most \(C(M_*/R)^{-m}\le C(2/t)^m\), and \eqref{eq:Gbounded} follows for a fixed \(t\).

Lemma~\ref{lem:transport} holds for all words whose centres are close to the given limit points. A compact set of tuples is covered by finitely many neighbourhoods of this kind. So the bounds are uniform, if \(k_0\) may depend on the neighbourhood.
\end{proof}

The bound \eqref{eq:Gbounded} says that in a word with split edges and electric fields each increment \(h(f+u)-h(f)\) is of order \(1/R\). This also holds for increments between two faces at one vertex.

\subsection{The limit without electric fields}\label{ssec:limitcur}

At a fixed scale the filtered increments are smooth averages of the height. Let \(\Psi(z)=\frac12\psi(\frac{z_1+z_2}2)\,\psi(\frac{z_1-z_2}2)\). This is a smooth function with compact support and \(\int\Psi=1\). For a vector \(u\) let \(\partial_u=u\cdot\nabla\).

\begin{lemma}\label{lem:smoothblocks}
Let \(f/R\to w\) and \(M/R\to t'\in(0,t_0]\), and let \(S_R\) be a neutral set of split edges whose midpoints divided by \(R\) converge to distinct points different from \(w\). If \(t_0\) is small enough, depending on these points and on \(k_0\), then for \(s=M/R\) and every \(r\ge1\)
\begin{equation*}
 \ES\bigl|sG_{u,M}(f)-h_R(g)\bigr|^r\longrightarrow0,\qquad g(z)=-t'^{-2}(\partial_u\Psi)\Bigl(\frac{z-w}{t'}\Bigr).
\end{equation*}
The same holds under \(\Pz\).
\end{lemma}

\begin{proof}
The difference is \(\int h(Rz)\,m_R(\dd z)\) with a signed measure \(m_R\) of total mass zero on the scaled faces. By the computation in the proof of Lemma~\ref{lem:filters}(a), the coefficient of \(sG_{u_+,M}(f)\) at the face \(f+n_1u_++n_2u_-\) is \(-M^{-2}\psi'(n_1/M)\psi(n_2/M)+o(M^{-2})\), and \(\Lambda\) contains one of two faces. Since \(\partial_{u_+}\Psi(z)=\frac12\psi'(\frac{z_1+z_2}2)\psi(\frac{z_1-z_2}2)\), the measures \(m_R\) converge weakly to zero. Their total variation on a disc of radius \(\rho\ge1/R\) is at most \(C\rho^2\). As \(m_R\) has mass zero,
\begin{equation*}
 \Ez\Bigl|\int h(Rz)\,m_R(\dd z)\Bigr|^2=-\frac12\iint\bigl(\mathsf V([Rz]-[Rz'])-\mathsf V(\lfloor R\rfloor e_1)\bigr)\,m_R(\dd z)\,m_R(\dd z'),
\end{equation*}
where \([\cdot]\) is the face that contains a point. By \eqref{eq:Vratio} the kernel converges to \(\frac2{\pi\theta}\log|z-z'|\), uniformly on compact sets off the diagonal, and by \eqref{eq:Vdom} it is at most \(C(1+\log^+\frac C{|z-z'|+1/R})\). So the right side tends to zero. By Proposition~\ref{prop:events} the difference tends to zero in probability under \(\PS\). Both \(sG_{u,M}(f)\) and \(h_R(g)\) are constants times blocks with \(M\) of order \(R\). So by Corollary~\ref{cor:moments} all their moments under \(\ES\) are bounded, and the claim follows.
\end{proof}

We now prove the part of Theorem~\ref{thm:joint} without electric fields.

\begin{theorem}[Split edges and currents]\label{thm:cur}
Let \(c\in[\sqrt3,2)\) be fixed, let \(S_R\) be a neutral set of \(p\) split edges with midpoints \(Ry_j+o(R)\) and charges \(\sigma_j\), and let \(f_a=Rw_a+o(R)\) be faces, \(1\le a\le m\), where all points \(y_j,w_a\) are distinct. Then
\begin{equation}\label{eq:curlimit}
 \beta(R)^{-p/2}\,\zpl\Bigl(S_R;\prod_{a=1}^mJ_{\varepsilon_a}(f_a)\Bigr)\longrightarrow\prod_{j<l}|y_j-y_l|^{\alpha\sigma_j\sigma_l}\ \sum_{\cP}\prod_{\{a,b\}\in\cP}\frac{\one_{\{\varepsilon_a=\varepsilon_b\}}}{(w_a-w_b)^2_{\varepsilon_a}}\prod_{a\ \textup{single}}\ \sum_j\frac{\varepsilon_a\qm\sigma_j}{(w_a-y_j)_{\varepsilon_a}},
\end{equation}
where \(\cP\) runs over the partial pairings of \(\{1,\dots,m\}\). The convergence is uniform on compact sets of tuples of distinct points. The proof uses neither the convergence of random-cluster interfaces or loops to \(\mathrm{SLE}\) or \(\mathrm{CLE}\) nor arm exponents.
\end{theorem}

\begin{proof}
\emph{The increments \(G_u\).} We show that
\begin{equation}\label{eq:Glimit}
 \Lw\Bigl(S_R\prod_{a\le m}G_{u_a}(f_a)\Bigr)\longrightarrow\prod_{j<l}|y_j-y_l|^{\alpha\sigma_j\sigma_l}\,\sum_{\cP}\prod_{\{a,b\}\in\cP}\partial_{u_a}\partial_{u_b}\cov(w_a,w_b)\prod_{a\ \textup{single}}\partial_{u_a}W_S(w_a)
\end{equation}
for all \(u_a\in\{u_+,u_-\}\), where in \(\partial_{u_a}\partial_{u_b}\cov\) the first derivative acts on the first argument and the second one on the second argument. The function \(W_S\) is multivalued, but its derivatives are not. Let \(t\) be small, and let \(M_*\) be as in Proposition~\ref{prop:telescoping}. From any sequence \(R\to\infty\) choose a subsequence with \(M_*/R\to t'\in[t/2,t]\). Let \(g_a\) be the function \(g\) of Lemma~\ref{lem:smoothblocks} for \(w_a\) and \(u_a\). Its integral is zero, and its support is a small disc in which \(W_S\) has a single valued branch. By Lemma~\ref{lem:smoothblocks}, Corollary~\ref{cor:moments} and H\"older's inequality we may replace \((M_*/R)G_{u_a,M_*}(f_a)\) by \(h_R(g_a)\) in products under \(\ES\). Theorem~\ref{thm:height}(a), applied to all linear combinations of the \(g_a\), says that the vector \((h_R(g_a)-W_S(g_a))_a\) converges in law under \(\ES\) to the centred Gaussian vector \((H(g_a))_a\) with covariance \(\cov(g_a,g_b)\). All moments are bounded, so they converge. With Theorem~S3(c) we get
\begin{equation*}
 \Lw\Bigl(S_R\prod_aG_{u_a,M_*}(f_a)\Bigr)\longrightarrow\prod_{j<l}|y_j-y_l|^{\alpha\sigma_j\sigma_l}\sum_{\cP}\prod_{\{a,b\}\in\cP}t'^{-2}\cov(g_a,g_b)\prod_{a\text{ single}}t'^{-1}W_S(g_a)
\end{equation*}
along the subsequence. An integration by parts shows that \(t'^{-1}W_S(g_a)=\int\Psi(x)\,(\partial_{u_a}W_S)(w_a+t'x)\,\dd x\), and in the same way \(t'^{-2}\cov(g_a,g_b)\) is the mean of \(\partial_{u_a}\partial_{u_b}\cov\) with respect to \(\Psi\) at the scale \(t'\) in both arguments. These functions are smooth near the points \(w_a\) and \((w_a,w_b)\). So the right side differs from the right side of \eqref{eq:Glimit} by at most \(Ct\). By \eqref{eq:telescoping} the upper limit, as \(R\to\infty\), of the distance between the two sides of \eqref{eq:Glimit} is at most \(Ct\) for every small \(t\). This proves \eqref{eq:Glimit}.

\emph{The currents.} By \eqref{eq:DG} the increments \(D_x\) and \(D_y\) correspond in the limit to \(\frac12(\partial_{u_+}+\partial_{u_-})=\partial_1\) and \(\frac12(\partial_{u_+}-\partial_{u_-})=\partial_2\), because the faces \(f+u_+\) and \(f+2e_2\) have the same limit as \(f\). Since \(\partial_1-\ii\partial_2=2\partial_w\) and \(\partial_1+\ii\partial_2=2\partial_{\bar w}\), \(J_+\) corresponds to \(\ii\sqrt{2\pi\theta}\,\partial_w\) and \(J_-\) to \(\ii\sqrt{2\pi\theta}\,\partial_{\bar w}\). We have
\begin{equation*}
 \cov(w,w')=-\frac1{2\pi\theta}\bigl(\log(w-w')+\log(\bar w-\bar w')\bigr),\qquad\partial_w\partial_{w'}\log(w-w')=\frac1{(w-w')^2}.
\end{equation*}
So two currents with the same \(\varepsilon\) give \((\ii\sqrt{2\pi\theta})^2\cdot(-\frac1{2\pi\theta})(w-w')_\varepsilon^{-2}=(w-w')_\varepsilon^{-2}\), and two currents with different \(\varepsilon\) give zero. As \(\partial_w\arg(w-y)=\frac1{2\ii(w-y)}\) and \(\partial_{\bar w}\arg(w-y)=-\frac1{2\ii(\bar w-\bar y)}\), a single current gives
\begin{equation*}
 \ii\sqrt{2\pi\theta}\ \sum_j\frac{\sigma_j}\pi\,\frac{\varepsilon}{2\ii\,(w-y_j)_\varepsilon}=\sum_j\frac{\varepsilon\,\qm\,\sigma_j}{(w-y_j)_\varepsilon},\qquad\sqrt{\frac\theta{2\pi}}=\sqrt{\frac\alpha2}=\qm .
\end{equation*}
This is \eqref{eq:curlimit}. If the convergence were not uniform on a compact set, there would be configurations with converging limit points for which it fails.

\emph{The inputs.} The proof uses the height without charges, Theorems~S1 to~S3, Section~\ref{sec:height} of this paper, the limit \inp{E4}, and the bound \inp{E7} for the moments of blocks. Beyond Theorems~S1 to~S3 it uses from \cite{PeiS} Propositions~S4.1, S5.5 and~S8.4 and Lemmas~S3.1, S5.1, S6.2, S7.1, S8.1 and~S8.3, and some displayed formulas of Sections~3 to~7 there. The limit \inp{E4} rests on the Gaussian limit without charges, and \inp{E7} rests on box crossing estimates for the random-cluster model.
\end{proof}

\section{Electric fields}\label{sec:electric}

In this section we prove Theorem~\ref{thm:height}(b) and Theorem~\ref{thm:joint}. We first treat averaged electric fields. They are functions of a smooth average of the height, up to a small error, and Section~\ref{sec:height} gives their law near split edges. Then we compare averages with point fields by the cut tree, and we add the currents with Section~\ref{sec:currents}.

\subsection{Averaged electric fields near split edges}\label{ssec:averages}

Let \(S=S_R\) and \(\cO\) be as in Section~\ref{sec:height}. For bounded \(f\) with compact support let \(W_s(f)=\int f(z)\,W_s(\lfloor Rz\rceil)\,\dd z\), as in \inp{E3}.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:height}(b)}]
\emph{Smooth averages.} We use the notation of \inp{E5}. Let \(\varrho_z^{R,t}\) be the probability density on \(\R^2\) for which \(\int h\,\rho^{tR}_{\lfloor Rz\rceil}=h_R(\varrho^{R,t}_z)\), and let \(\varrho_z^t(x)=t^{-2}\rho((x-z)/t)\). For fixed \(t\) we have \(\varrho_z^{R,t}\to\varrho_z^t\) as \(R\to\infty\), uniformly in \(x\) and \(z\). Let \(f_1,\dots,f_k\) be smooth with compact supports in \(\cO\), let \(t\) be small, and
\begin{equation*}
 \mathsf E_i=\mathsf E^{R,t}_{s_i}(f_i)=C_\rho^{-1}t^{-K}\int f_i(z)\,\ee^{\ii s_i\pi h_R(\varrho_z^{R,t})}\,\dd z .
\end{equation*}
For fixed \(t\) these variables are bounded. We compute the limits of their joint moments. Consider a product of finitely many factors \(\mathsf E_i\) and \(\overline{\mathsf E_i}\) and of \(\exp(\ii\sum_ar_aH_S(g_a))\) with \(r_a\in\R\). It is a multiple integral over points \(z_1',\dots,z_n'\) of products of the functions \(f_i\), \(\bar f_i\) with
\begin{equation*}
 \exp\Bigl(\ii\pi\sum_{l\le n}s_l'\,h_R(\varrho^{R,t}_{z_l'})+\ii\sum_ar_aH_S(g_a)\Bigr),\qquad s_l'\in\{\pm1\}.
\end{equation*}
The function \(G=\pi\sum_ls_l'\varrho^t_{z_l'}+\sum_ar_ag_a\) is smooth with compact support in \(\cO\) and \(\int G\in\pi\Z\). If \(\varrho_{z_l'}^{R,t}\) is replaced by \(\varrho^t_{z_l'}\), the exponent changes by a neutral test that tends to zero uniformly, and by \eqref{eq:hmoments} its moments tend to zero. So Theorem~\ref{thm:height}(a) gives the limit of the expectation under \(\ES\) for all fixed points, and by dominated convergence we may integrate. The limits are the moments that one gets if \(h_R(\varrho_z^{R,t})\) is replaced by \(H(\varrho_z^t)+W_S(\varrho_z^t)\) and \(H_S(g_a)\) by \(H(g_a)\). As the \(\mathsf E_i\) are bounded, the vector \(((\mathsf E_i)_i,(H_S(g_a))_a)\) converges in law under \(\ES\) to \(((\mathsf E_i^0)_i,(H(g_a))_a)\) with
\begin{equation*}
 \mathsf E_i^0=C_\rho^{-1}t^{-K}\int f_i(z)\,\ee^{\ii s_i\pi W_S(\varrho_z^t)}\,\ee^{\ii s_i\pi H(\varrho_z^t)}\,\dd z .
\end{equation*}

\emph{The mean of \(W_S\).} The density \(\varrho_z^t\) is not radial, but it is a mean of radial densities with centres \(z+\frac t2\ee^{2\pi\ii j/q}\), \(1\le j\le q\), where \(q=8\). Near the support of \(f_i\) a branch of \(W_S\) is the real part of a holomorphic function. By the mean value property, and because the mean of \(\ee^{2\pi\ii jn/q}\) over \(j\) vanishes unless \(q\) divides \(n\), \(W_S(\varrho_z^t)=W_S(z)+O(t^8)\), uniformly on the support. As \(K<8\), \(\mathsf E_i^0\) differs by \(o(1)\), \(t\to0\), from the same integral with \(\ee^{\ii s_i\pi W_S(z)}\). By \inp{E6} it converges in \(L^2\) to \(V_{s_i}(f_i\ee^{\ii s_i\pi W_S})\).

\emph{Convergence in law.} By \inp{E5}, \(\varsigma W_{s_i}(f_i)-\mathsf E_i\to0\) in probability under \(\Pz\), if first \(R\to\infty\) and then \(t\to0\). Both sides are linear in \(f_i\). With a partition of unity we may assume that the arrows on which they depend lie in a disc as in Proposition~\ref{prop:events}. So the same is true under \(\PS\). Together with the two previous steps this proves the convergence in law.

\emph{Moments.} By Corollary~\ref{cor:moments} and Lemma~\ref{lem:hmoments} all moments of \(W_{s_i}(f_i)\) and of \(H_S(g_a)\) under \(\ES\) are bounded in \(R\). So the moments converge as well.
\end{proof}

We need the moments in the limit.

\begin{lemma}\label{lem:evaluate}
Let \(f_1,\dots,f_k\) be bounded with disjoint compact supports, and let \(g_1,\dots,g_m\) be bounded, neutral, with compact supports. Let \(u_a(z)=\int\cov(z,w)\,g_a(w)\,\dd w\). Then \(\mathbf E\prod_iV_{s_i}(f_i)\prod_aH(g_a)=0\) if \(\sum s_i\ne0\), and otherwise
\begin{equation}\label{eq:evaluate}
 \mathbf E\prod_iV_{s_i}(f_i)\prod_aH(g_a)=\int\prod_if_i(z_i)\prod_{i<l}|z_i-z_l|^{2Ks_is_l}\ \sum_{\cP}\prod_{\{a,b\}\in\cP}\cov(g_a,g_b)\prod_{a\ \textup{single}}\Bigl(\ii\pi\sum_is_iu_a(z_i)\Bigr)\dd z,
\end{equation}
where \(\cP\) runs over the partial pairings of \(\{1,\dots,m\}\).
\end{lemma}

\begin{proof}
If \(\sum s_i\ne0\), add the uniform constant of \(H\). Let \(\sum s_i=0\), let \(g=\sum_ar_ag_a\) with real \(r_a\), and \(u=\sum_ar_au_a\). The function \(u\) is bounded and has bounded first derivatives that are H\"older continuous. By the Cameron--Martin formula the weight \(\ee^{H(g)-\frac12\cov(g,g)}\) turns the law of \(H\) into the law of \(H+u\). Take a radial density \(\varrho\) in \inp{E6}. Then \(u(\varrho_z^t)=u(z)+O(t^{3/2})\) uniformly on compact sets, and \(t^{-K}t^{3/2}\to0\). So the shift by \(u\) turns \(V_s(f)\) into \(V_s(f\ee^{\ii s\pi u})\) almost surely, because the limit in \inp{E6} exists in probability also under the new law, which is absolutely continuous. With the formula in \inp{E6} for bounded functions we get
\begin{equation*}
 \mathbf E\Bigl[\prod_iV_{s_i}(f_i)\,\ee^{H(g)}\Bigr]=\ee^{\frac12\cov(g,g)}\int\prod_if_i(z_i)\prod_{i<l}|z_i-z_l|^{2Ks_is_l}\ \exp\Bigl(\ii\pi\sum_is_iu(z_i)\Bigr)\dd z .
\end{equation*}
Both sides are smooth functions of \((r_a)\), and the derivative \(\partial_{r_1}\cdots\partial_{r_m}\) at zero is \eqref{eq:evaluate}.
\end{proof}

\subsection{From averages to points}\label{ssec:points}

Let \(b\) be a smooth probability density with support in the unit disc, \(b_\varepsilon(x)=\varepsilon^{-2}b(x/\varepsilon)\), and for vertices \(v_i\) let
\begin{equation*}
 W_i^\varepsilon=\int b_\varepsilon\bigl(z-\tfrac{v_i}R\bigr)\,W_{s_i}(\lfloor Rz\rceil)\,\dd z .
\end{equation*}

\begin{lemma}\label{lem:points}
Let the midpoints of the split edges \(S_R\), the vertices \(v_1,\dots,v_k\) and the faces \(f_1,\dots,f_m\), divided by \(R\), converge to distinct points. There is \(t_0>0\) such that for all \(M=M_R\) with \(M/R\le t_0\) and all blocks \(Y_a\in\cB_M(f_a)\)
\begin{equation*}
 \lim_{\varepsilon\to0}\ \limsup_{R\to\infty}\ \Bigl|\Lw\Bigl(S_R\prod_iW_{s_i}(v_i)\prod_aY_a\Bigr)-\Lw\Bigl(S_R\prod_iW_i^\varepsilon\prod_aY_a\Bigr)\Bigr|=0 .
\end{equation*}
\end{lemma}

\begin{proof}
We replace the points by averages one after the other. So we have to bound \(\Lw(\mathbf w)\) for a word \(\mathbf w\) that contains the letter \(\mathsf D=W_{s_1}(v_1)-W_1^\varepsilon\), for \(i\ge2\) one of the letters \(W_{s_i}(v_i)\) and \(W_i^\varepsilon\), the split edges and the blocks. As the centre of an average we take \(v_i/R\). The number \(X\) in \eqref{eq:X} is bounded by some \(X_*\) for all \(R\). Let \(E\) be the constant of Proposition~\ref{prop:tree} for \(\kappa=\frac12\), and let \(\varepsilon\) and \(t_0\) be smaller than a small multiple of \(X_*^{-E}\). Then for large \(R\) the proposition applies, and no mirror meets the support of a letter.

\emph{All leaves are bounded.} The leaves have at most \(X_*^E\) letters. By Lemma~\ref{lem:Urefl} an image of \(W_{s}(v)\) is \(W_{\pm s}\) at the image of \(v\), and an image of an average is an average with the reflected weights. We expand \(\mathsf D\) and the averages. So every leaf is a mean, or a sum of at most \(2^{X_*^E}\) such means, of words with electric fields at points. The distances in these words are at least \(\frac12X_*^{-E}\), because \(\varepsilon\) is small. By Proposition~\ref{prop:words} \(|\Lw(\mathbf w_l)|\le C\) with a constant that does not depend on \(R\) and \(\varepsilon\).

\emph{Some leaves are small.} By (b) and (c) of Proposition~\ref{prop:tree} the good leaves that consist of images of \(\mathsf D\) have a total weight of at least \(\lambda_*=\frac12X_*^{-E}\). Let \(\mathbf w_*\) be such a leaf. It contains no split edges, and
\begin{equation*}
 \Lw(\mathbf w_*)=\Ez\prod_{i=1}^{n_*}\Bigl(W_{s_i'}(v_i')-\int b_\varepsilon^{(i)}\bigl(z-\tfrac{v_i'}R\bigr)\,W_{s_i'}(\lfloor Rz\rceil)\,\dd z\Bigr)+o(1)\qquad(R\to\infty),
\end{equation*}
where \(b^{(i)}\) is \(b\) composed with a reflection or a rotation, and the error comes from the rounding. The numbers of letters and the positions \(v_i'/R\) stay bounded, and the distances are bounded below. If a subsequence of such leaves is given, we may pass to a further one along which \(n_*\), the signs and the \(b^{(i)}\) are constant and \(v_i'/R\) converges to distinct points \(x_i\). By \inp{E1} the expectations of the products of point fields converge to \(\one_{\{\sum s_i'=0\}}\prod_{i<l}|x_i-x_l|^{2Ks_i's_l'}\), locally uniformly, because \inp{E1} holds for all converging sequences. So the limit of \(\Lw(\mathbf w_*)\) is this function, or zero, after the operation of taking the value at \(x_i\) minus the mean with respect to \(b_\varepsilon^{(i)}(\cdot-x_i)\) in every variable. The function is smooth near \((x_i)\), so the limit is at most \(C\varepsilon\). Hence \(\limsup_R|\Lw(\mathbf w_*)|\le C\varepsilon\), uniformly over these leaves, and by (a) of the proposition \(\limsup_R|\Lw(\mathbf w)|\le C\varepsilon^{\lambda_*}\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:joint}}\label{ssec:jointproof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:joint}}]
If \(\sum\sigma_j\ne0\), the correlation is zero. Let \(\sum\sigma_j=0\). For \(k=0\) the claim is Theorem~\ref{thm:cur}. Let \(k\ge1\). If \(p=0\), the arguments below hold with \(W_S=0\) and \(\Pz\) in place of \(\PS\). In that case \inp{E3}, \inp{E4}, \inp{E5} and \inp{E7} replace Theorem~\ref{thm:height}(a), Proposition~\ref{prop:events} and Corollary~\ref{cor:moments}. Let
\begin{equation*}
 \mathsf P=\one_{\{\sum s_i=0\}}\ \prod_{j<l}|y_j-y_l|^{\alpha\sigma_j\sigma_l}\ \prod_{i<l}|z_i-z_l|^{2Ks_is_l}\ \prod_{i,j}\Bigl(\frac{z_i-y_j}{|z_i-y_j|}\Bigr)^{s_i\sigma_j}.
\end{equation*}

\emph{Blocks at a fixed scale.} Let \(u_1,\dots,u_m\in\{u_+,u_-\}\), and let \(M=M_R\) with \(s=M/R\to t'\le t_0\), where \(t_0\) is small, depending on the limit points and on the number \(k_0\) in the definition of \(G_{u,M}\). By Lemma~\ref{lem:filters}(a) the letters \(sG_{u_a,M}(f_a)\) are constants times blocks. Let \(g_a\) be the function in Lemma~\ref{lem:smoothblocks} for \(w_a\) and \(u_a\). We claim that
\begin{equation}\label{eq:fixedscale}
 \Lw\Bigl(S_R\prod_iW_{s_i}(v_i)\prod_a sG_{u_a,M}(f_a)\Bigr)\longrightarrow\mathsf P\ \sum_{\cP}\prod_{\{a,b\}\in\cP}\cov(g_a,g_b)\prod_{a\ \textup{single}}\Bigl(W_S(g_a)+\ii\pi\sum_is_iu_a(z_i)\Bigr),
\end{equation}
where \(u_a(z)=\int\cov(z,w)g_a(w)\,\dd w\). Consider first the averages \(W_i^\varepsilon\) for a small fixed \(\varepsilon\) instead of the points. They are averaged electric fields \(W_{s_i}(f)\) with \(f=b_\varepsilon(\cdot-v_i/R)\), and these functions converge uniformly to \(b_\varepsilon(\cdot-z_i)\). By Corollary~\ref{cor:moments} their moments under \(\ES\) are bounded for fixed \(\varepsilon\), and we may replace \(v_i/R\) by \(z_i\) with an error that tends to zero. By Lemma~\ref{lem:smoothblocks} we may replace \(sG_{u_a,M}(f_a)\) by \(h_R(g_a)=H_S(g_a)+W_S(g_a)\). Now Theorem~\ref{thm:height}(b) and Theorem~S3(c) say that
\begin{equation*}
 \Lw\Bigl(S_R\prod_iW_i^\varepsilon\prod_a sG_{u_a,M}(f_a)\Bigr)\to\varsigma^k\prod_{j<l}|y_j-y_l|^{\alpha\sigma_j\sigma_l}\ \mathbf E\prod_iV_{s_i}\bigl(b_\varepsilon(\cdot-z_i)\,\ee^{\ii s_i\pi W_S}\bigr)\prod_a\bigl(H(g_a)+W_S(g_a)\bigr).
\end{equation*}
If \(\sum s_i\ne0\), this is zero by Lemma~\ref{lem:evaluate}. If \(\sum s_i=0\), then \(k\) is even and \(\varsigma^k=1\). Lemma~\ref{lem:evaluate} evaluates the expectation, and as \(\varepsilon\to0\) it tends to the value of the integrand at the points \(z_i\). By \eqref{eq:WS} \(\ee^{\ii s\pi W_S(z)}=\prod_j\bigl(\frac{z-y_j}{|z-y_j|}\bigr)^{s\sigma_j}\). So the limit is the right side of \eqref{eq:fixedscale}, and Lemma~\ref{lem:points} gives the claim.

\emph{Increments.} We show that
\begin{equation}\label{eq:Gfull}
\begin{aligned}
 \Lw\Bigl(S_R\prod_iW_{s_i}(v_i)\prod_aG_{u_a}(f_a)\Bigr)\longrightarrow\mathsf P\ \sum_{\cP}&\prod_{\{a,b\}\in\cP}\partial_{u_a}\partial_{u_b}\cov(w_a,w_b)\\
 &\times\prod_{a\ \textup{single}}\Bigl(\partial_{u_a}W_S(w_a)+\ii\pi\sum_is_i\,\partial_{u_a}\cov(w_a,z_i)\Bigr).
\end{aligned}
\end{equation}
This is the argument in the proof of Theorem~\ref{thm:cur}. Let \(t\) be small and \(M_*\) as in Proposition~\ref{prop:telescoping}. From any sequence \(R\to\infty\) choose a subsequence with \(M_*/R\to t'\in[t/2,t]\), and divide \eqref{eq:fixedscale} by \(s^m\). An integration by parts shows that \(t'^{-1}u_a(z)=\int\Psi(x)\,(\partial_{u_a}\cov(\cdot,z))(w_a+t'x)\,\dd x\), and \(t'^{-1}W_S(g_a)\) and \(t'^{-2}\cov(g_a,g_b)\) are similar means of \(\partial_{u_a}W_S\) and of \(\partial_{u_a}\partial_{u_b}\cov\). So the limit along the subsequence differs from the right side of \eqref{eq:Gfull} by at most \(Ct\). By \eqref{eq:telescoping} the upper limit of the distance between the two sides of \eqref{eq:Gfull} is at most \(Ct\) for every small \(t\).

\emph{The currents.} As in the proof of Theorem~\ref{thm:cur}, \(J_+\) corresponds to \(\ii\sqrt{2\pi\theta}\,\partial_w\) and \(J_-\) to \(\ii\sqrt{2\pi\theta}\,\partial_{\bar w}\). The pairs and the terms with split edges were computed there. Since \(\cov(w,z)=-\frac1{2\pi\theta}(\log(w-z)+\log(\bar w-\bar z))\), an electric field at \(z_i\) contributes to a single current the term
\begin{equation*}
 \ii\pi s_i\cdot\ii\sqrt{2\pi\theta}\cdot\Bigl(-\frac1{2\pi\theta}\Bigr)\frac1{(w-z_i)_\varepsilon}=\sqrt{\frac\pi{2\theta}}\ \frac{s_i}{(w-z_i)_\varepsilon}=\frac{\qe\,s_i}{(w-z_i)_\varepsilon}
\end{equation*}
for both values of \(\varepsilon\). This is \eqref{eq:joint}. If \(\sum s_i\ne0\), then \(\mathsf P=0\) and the limit is zero.

\emph{Uniformity.} If the convergence were not uniform on a compact set, there would be configurations with converging limit points for which it fails. This contradicts what we have proved.
\end{proof}

The input \inp{E5}, with its unknown sign \(\varsigma\), enters only through averages, and the sign cancels in Theorem~\ref{thm:joint}, because neutral words contain an even number of electric fields.

\section{The compact boson}\label{sec:boson}

In this section we prove Theorem~\ref{thm:boson}. It concerns only the limits in Theorem~\ref{thm:joint}, and it uses nothing but the formula \eqref{eq:joint}. We first write the formula in a symmetric way. Then we describe clusters by vectors in a Fock space.

\subsection{Pair factors}\label{ssec:pairs}

For \(\gamma=(e,m)\in\Z^2\) let \(q_\gamma=\qe e+\qm m\) and \(\tilde q_\gamma=\qe e-\qm m\), as in Theorem~\ref{thm:boson}. For \(\gamma=(e,m)\) and \(\gamma'=(e',m')\) we have, by \eqref{eq:charges} and \(\qe^2=K\), \(\qm^2=\frac\alpha2\),
\begin{equation}\label{eq:qq}
 q_\gamma q_{\gamma'}+\tilde q_\gamma\tilde q_{\gamma'}=2Kee'+\alpha mm',\qquad q_\gamma q_{\gamma'}-\tilde q_\gamma\tilde q_{\gamma'}=em'+me'.
\end{equation}
The second number is an integer. So
\begin{equation}\label{eq:pairK}
 \mathsf K_{\gamma\gamma'}(z)=z^{q_\gamma q_{\gamma'}}\,\bar z^{\,\tilde q_\gamma\tilde q_{\gamma'}}:=|z|^{2Kee'+\alpha mm'}\Bigl(\frac z{|z|}\Bigr)^{em'+me'},\qquad\varpi(\gamma,\gamma')=\ii^{\,me'-em'}
\end{equation}
are well defined for \(z\ne0\). Both are multiplicative in \(\gamma\) and in \(\gamma'\), \(\varpi(\gamma,-\gamma)=1\), and
\begin{equation}\label{eq:symK}
 \varpi(\gamma,\gamma')\,\mathsf K_{\gamma\gamma'}(z)=\varpi(\gamma',\gamma)\,\mathsf K_{\gamma'\gamma}(-z),
\end{equation}
because both sides differ from \(\mathsf K_{\gamma\gamma'}(z)\) by phases whose quotient is \((-1)^{me'-em'}(-1)^{em'+me'}=1\).

We give \(E_s\) the charge \((s,0)\) and \(M_\sigma\) the charge \((0,\sigma)\). A word is neutral if its charges add up to \((0,0)\). For \(\varepsilon=\pm1\) let \(q_\gamma^{(+)}=q_\gamma\) and \(q_\gamma^{(-)}=\tilde q_\gamma\).

\begin{lemma}\label{lem:product}
For a neutral word of letters \(E_s\), \(M_\sigma\) with charges \(\gamma_1,\dots,\gamma_n\) at distinct points \(x_1,\dots,x_n\), in any order, and currents at further points \(w_a\)
\begin{equation}\label{eq:product}
 \Bigl\langle\prod_i\gamma_i(x_i)\prod_aJ_{\varepsilon_a}(w_a)\Bigr\rangle=\prod_{i<j}\varpi(\gamma_i,\gamma_j)\mathsf K_{\gamma_i\gamma_j}(x_i-x_j)\ \sum_{\cP}\prod_{\{a,b\}\in\cP}\frac{\one_{\{\varepsilon_a=\varepsilon_b\}}}{(w_a-w_b)^2_{\varepsilon_a}}\prod_{a\ \textup{single}}\sum_i\frac{q^{(\varepsilon_a)}_{\gamma_i}}{(w_a-x_i)_{\varepsilon_a}},
\end{equation}
where \(\gamma(x)\) is the letter with the charge \(\gamma\).
\end{lemma}

\begin{proof}
The factors for the currents agree with \eqref{eq:joint}, because \(q^{(\varepsilon)}_{(s,0)}=\qe s\) and \(q^{(\varepsilon)}_{(0,\sigma)}=\varepsilon\qm\sigma\). By \eqref{eq:qq} the powers of the distances agree as well. It remains to compare the phases. By \eqref{eq:symK} the right side does not depend on the order of the letters. If all electric letters come first, a pair \((s,0),(0,\sigma)\) gives \(\ii^{-s\sigma}\) times the phase in \eqref{eq:joint}, and the other pairs give no phase. The product of the numbers \(\ii^{-s_i\sigma_j}\) is \(\ii^{-(\sum s_i)(\sum\sigma_j)}=1\).
\end{proof}

\subsection{Clusters}\label{ssec:clusters}

A \emph{cluster} \(\mathsf C\) of charge \(\gamma\) is a finite list of letters \(E_s\), \(M_\sigma\) with charges \(\gamma_i\) at distinct points \(v_i\) of the open unit disc, \(\sum_i\gamma_i=\gamma\). For \(z\in\C\) and \(t>0\) we put the letters at the points \(z+tv_i\) and divide by the \emph{internal factor}
\begin{equation}\label{eq:internal}
 \prod_{i<j}\varpi(\gamma_i,\gamma_j)\,\mathsf K_{\gamma_i\gamma_j}(t(v_i-v_j)).
\end{equation}
We denote the result by \(\mathsf C_t(z)\). The computation in the proof of Lemma~\ref{lem:product} shows that \eqref{eq:internal} is \(\ii^{-em}\) times the product of the factors in \eqref{eq:joint} between the letters of the cluster, \(\gamma=(e,m)\). So the additional phase depends only on the total charge. Every \(\gamma\in\Z^2\) is the charge of a cluster.

Consider clusters \(\mathsf C^1,\dots,\mathsf C^n\) with charges \(\gamma^1,\dots,\gamma^n\) that add up to zero, at distinct points \(z_1,\dots,z_n\). By \eqref{eq:product} the correlation of \(\mathsf C^1_t(z_1),\dots,\mathsf C^n_t(z_n)\) is the product of the pair factors between letters of different clusters. As \(t\to0\) it converges to
\begin{equation}\label{eq:Vcorr}
 \bigl\langle V_{\gamma^1}(z_1)\cdots V_{\gamma^n}(z_n)\bigr\rangle=\prod_{a<b}\varpi(\gamma^a,\gamma^b)\,\mathsf K_{\gamma^a\gamma^b}(z_a-z_b),
\end{equation}
because \(\varpi\) and \(\mathsf K\) are multiplicative. The same is true if the clusters shrink with different speeds or one after the other. The limit depends on the clusters only through their charges, and \eqref{eq:Vcorr} is the definition of the fields \(V_\gamma\). In the presence of currents the last factor in \eqref{eq:product} becomes \(\sum_aq^{(\varepsilon)}_{\gamma^a}/(w-z_a)_\varepsilon\). In particular
\begin{equation*}
 \langle V_\gamma(z)V_{-\gamma}(0)\rangle=z^{-q_\gamma^2}\,\bar z^{-\tilde q_\gamma^2} .
\end{equation*}
So \(V_\gamma\) has the conformal weights \((\frac12q_\gamma^2,\frac12\tilde q_\gamma^2)\) and by \eqref{eq:qq} the spin \(\frac12q_\gamma^2-\frac12\tilde q_\gamma^2=em\). This proves Theorem~\ref{thm:boson}(a). Without the phase \(\ii^{-em}\) the two-point function would have the additional sign \((-1)^{em}\).

\subsection{The Fock space}\label{ssec:fock}

For \(\gamma\in\Z^2\) let \(\cF_\gamma\) be the space of polynomials in commuting variables \(\mathsf a_{-n},\tilde{\mathsf a}_{-n}\), \(n\ge1\), multiplied with a symbol \(|\gamma\rangle\). The \emph{standard pairing} on \(\cF_\gamma\) is the Hermitian scalar product for which the monomials are orthogonal and
\begin{equation}\label{eq:fock}
 \Bigl\|\prod_n\mathsf a_{-n}^{k_n}\tilde{\mathsf a}_{-n}^{l_n}|\gamma\rangle\Bigr\|^2=\prod_nn^{k_n+l_n}\,k_n!\,l_n! .
\end{equation}
The \emph{level} of the monomial is \(\sum_nn(k_n+l_n)\). Let \(\overline{\cF}_\gamma\) be the completion. For \(n\ge1\) let \(\mathsf a_n=n\,\partial/\partial\mathsf a_{-n}\) and \(\mathsf a_0=q_\gamma\) on \(\cF_\gamma\), and in the same way \(\tilde{\mathsf a}_n\), \(\tilde{\mathsf a}_0=\tilde q_\gamma\). Then \([\mathsf a_n,\mathsf a_{n'}]=n\,\one_{\{n+n'=0\}}\), the same holds for the \(\tilde{\mathsf a}_n\), the two families commute, and \(\mathsf a_{-n}\) is the adjoint of \(\mathsf a_n\).

For a cluster \(\mathsf C\) of charge \(\gamma\) with letters \(\gamma_i\) at \(v_i\) let
\begin{equation}\label{eq:psiC}
 \Psi(\mathsf C)=\exp\Bigl(\sum_{n\ge1}\frac{P_n\,\mathsf a_{-n}+\tilde P_n\,\tilde{\mathsf a}_{-n}}n\Bigr)|\gamma\rangle,\qquad P_n=\sum_iq_{\gamma_i}v_i^n,\quad\tilde P_n=\sum_i\tilde q_{\gamma_i}\bar v_i^{\,n} .
\end{equation}
By \eqref{eq:fock} its norm squared is \(\exp\sum_n\frac1n(|P_n|^2+|\tilde P_n|^2)\), which is finite, because the \(v_i\) are in the open unit disc. An \emph{exterior word} \(\mathsf D\) of charge \(-\gamma\) consists of letters \(\beta_j\) at distinct points \(x_j\) with \(|x_j|>1\) and \(\sum\beta_j=-\gamma\). Let
\begin{equation*}
 \Psi^*(\mathsf D)=\exp\Bigl(-\sum_{n\ge1}\frac{\overline{Q_n}\,\mathsf a_{-n}+\overline{\tilde Q_n}\,\tilde{\mathsf a}_{-n}}n\Bigr)|\gamma\rangle,\qquad Q_n=\sum_jq_{\beta_j}x_j^{-n},\quad\tilde Q_n=\sum_j\tilde q_{\beta_j}\bar x_j^{\,-n} .
\end{equation*}

\begin{proposition}\label{prop:fock}
Let \(\gamma\in\Z^2\).
\begin{enumerate}
\item[\textup{(a)}] For a cluster \(\mathsf C\) of charge \(\gamma\) and an exterior word \(\mathsf D\) of charge \(-\gamma\) the correlation of \(\mathsf C_1(0)\) with \(\mathsf D\), divided by that of \(V_\gamma(0)\) with \(\mathsf D\), is \(\langle\Psi^*(\mathsf D),\Psi(\mathsf C)\rangle\).
\item[\textup{(b)}] For every combination \(\psi\in\cF_\gamma\) of monomials of level \(N\) there are finitely many clusters \(\mathsf C^i\) of charge \(\gamma\) and complex numbers \(c_i\) with
\begin{equation*}
 t^{-N}\sum_ic_i\,\Psi(t\,\mathsf C^i)\longrightarrow\psi\quad\text{in }\overline{\cF}_\gamma\qquad(t\to0),
\end{equation*}
where \(t\,\mathsf C\) is the cluster with the points \(tv_i\). So \(t^{-N}\sum_ic_i\,\mathsf C^i_t(0)\) has limits in all correlations with exterior words.
\item[\textup{(c)}] If \(\psi\in\overline{\cF}_\gamma\) is orthogonal to \(\Psi^*(\mathsf D)\) for all exterior words \(\mathsf D\) of charge \(-\gamma\), then \(\psi=0\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \eqref{eq:product} the quotient is
\begin{equation*}
 \prod_{i,j}\frac{\mathsf K_{\gamma_i\beta_j}(v_i-x_j)}{\mathsf K_{\gamma_i\beta_j}(-x_j)}=\prod_{i,j}\Bigl(1-\frac{v_i}{x_j}\Bigr)^{q_{\gamma_i}q_{\beta_j}}\Bigl(1-\frac{\bar v_i}{\bar x_j}\Bigr)^{\tilde q_{\gamma_i}\tilde q_{\beta_j}}=\exp\Bigl(-\sum_{n\ge1}\frac{P_nQ_n+\tilde P_n\tilde Q_n}n\Bigr)
\end{equation*}
with the principal branches. On the other hand \eqref{eq:fock} gives \(\langle\ee^{\bar x\mathsf a_{-n}/n}|\gamma\rangle,\ee^{y\mathsf a_{-n}/n}|\gamma\rangle\rangle=\ee^{xy/n}\) for \(x,y\in\C\).

(b) Let \(\cF_\gamma^{\le N}\) be the span of the monomials of level at most \(N\), and \(\Psi_{\le N}(\mathsf C)\) the projection of \(\Psi(\mathsf C)\) to it. We claim that the vectors \(\Psi_{\le N}(\mathsf C)\), for all clusters \(\mathsf C\) of charge \(\gamma\), span \(\cF_\gamma^{\le N}\). Otherwise there is a nonzero linear functional on \(\cF_\gamma^{\le N}\) that vanishes on all of them. The coefficients of \(\Psi_{\le N}(\mathsf C)\) are nonzero multiples of the different monomials in \(P_1,\dots,P_N,\tilde P_1,\dots,\tilde P_N\) of weighted degree at most \(N\). So there is a nonzero polynomial \(\mathsf R\) with \(\mathsf R(P_1,\dots,P_N,\tilde P_1,\dots,\tilde P_N)=0\) for all clusters. Take a fixed cluster of charge \(\gamma\), and add \(N\) letters \(E_+\) at points \(v_1,\dots,v_N\) and \(N\) letters \(E_-\) at fixed points. If the \(v_i\) vary in small disjoint discs, then \(P_n=c_n+\qe\sum_iv_i^n\) and \(\tilde P_n=\tilde c_n+\qe\sum_i\bar v_i^{\,n}\) with constants \(c_n,\tilde c_n\). The holomorphic map \((v_i)\mapsto(P_n)_{n\le N}\) has the Jacobian \(\qe^NN!\prod_{i<j}(v_j-v_i)\ne0\). So \((P_n)\) takes all values in an open subset of \(\C^N\), and \(\tilde P_n=\tilde c_n+\overline{P_n-c_n}\). A polynomial in complex variables and their conjugates that vanishes on an open set is zero. So \(\mathsf R=0\), a contradiction.

Hence we can choose clusters \(\mathsf C^i\) such that the vectors \(\Psi_{\le N}(\mathsf C^i)\) are a basis of \(\cF^{\le N}_\gamma\), and numbers \(c_i\) with \(\sum_ic_i\Psi_{\le N}(\mathsf C^i)=\psi\). The component of level \(N'\) of \(\Psi(t\,\mathsf C)\) is \(t^{N'}\) times that of \(\Psi(\mathsf C)\). So \(t^{-N}\sum_ic_i\Psi(t\,\mathsf C^i)-\psi\) consists of components of levels \(N'>N\) with the factors \(t^{N'-N}\), and its norm is \(O(t)\).

(c) The component of level \(N\) of \(\Psi^*(\mathsf D)\) gets the factor \(t^N\) if all points \(x_j\) are replaced by \(x_j/t\), \(0<t\le1\). So \(\psi\) is orthogonal to all these components. By the argument in (b), with \(x_j^{-1}\) in place of \(v_i\), the components of level \(N\) of the vectors \(\Psi^*(\mathsf D)\) span the vectors of level \(N\) in \(\cF_\gamma\). So all components of \(\psi\) are zero.
\end{proof}

Theorem~\ref{thm:boson}(b) is parts (a) to (c) of this proposition, together with translation invariance.

\subsection{Convergence, currents and the stress tensors}\label{ssec:currentsV}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:boson}(c), (d)}]
\emph{Expansions.} Consider clusters \(\mathsf C^a\) at \(z_a\) with letters \(\gamma^a_i\) at \(z_a+v_i^a\), \(|v_i^a|\le r_a\), where \(r_a+r_b<|z_a-z_b|\) for \(a\ne b\). So the closed discs are disjoint. After the division by the internal factors the correlation is \eqref{eq:Vcorr} times the exponential of
\begin{equation*}
 \sum_{a<b}\sum_{i,j}\Bigl[q_{\gamma^a_i}q_{\gamma^b_j}\log\Bigl(1+\frac{v^a_i-v^b_j}{z_a-z_b}\Bigr)+\tilde q_{\gamma^a_i}\tilde q_{\gamma^b_j}\log\Bigl(1+\frac{\bar v^a_i-\bar v^b_j}{\bar z_a-\bar z_b}\Bigr)\Bigr].
\end{equation*}
The first logarithms give \(\sum_{n\ge1}\frac{(-1)^{n-1}}{n\,(z_a-z_b)^n}\sum_{l=0}^n\binom nl(-1)^{n-l}P^a_lP^b_{n-l}\), where \(P_l^a\) are the power sums of the cluster \(\mathsf C^a\) and \(P_0^a=q_{\gamma^a}\). As \(|P^a_l|\le C_ar_a^l\), the sum of the absolute values is at most \(C_aC_b\sum_n\frac1n\bigl(\frac{r_a+r_b}{|z_a-z_b|}\bigr)^n<\infty\). The second logarithms are treated in the same way. So the correlation is an absolutely convergent power series in the numbers \(P_n^a,\tilde P_n^a\), \(n\ge1\). The coefficients of \(\Psi(\mathsf C^a)\) in the basis of monomials are multiples of the monomials in these numbers. Hence the series is the sum of the correlations of the components of the \(\Psi(\mathsf C^a)\) in this basis. This defines the correlations \(\langle\prod_a\psi_a(z_a)\rangle\) of vectors \(\psi_a\in\cF_{\gamma^a}\) at distinct points. By Proposition~\ref{prop:fock}(b) and the absolute convergence they are the limits of the correlations of combinations of clusters. This is the first statement of (c).

\emph{The currents.} The letters \(E_+\) at \(w+r\) and \(E_-\) at \(w\) have the internal factor \(|r|^{-2K}\). So \(1+\mathsf B_r(w)=|r|^{2K}E_+(w+r)E_-(w)\) is a cluster of charge zero, and its vector is
\begin{equation*}
 \exp\Bigl(\sum_{n\ge1}\frac{\qe}n\bigl(r^n\,\mathsf a_{-n}+\bar r^{\,n}\,\tilde{\mathsf a}_{-n}\bigr)\Bigr)|0\rangle=|0\rangle+\qe\bigl(r\,\mathsf a_{-1}+\bar r\,\tilde{\mathsf a}_{-1}\bigr)|0\rangle+O(|r|^2).
\end{equation*}
Therefore for real \(t\to0\)
\begin{equation}\label{eq:dipole}
 \frac{\mathsf B_t-\ii\,\mathsf B_{\ii t}}{2\qe t}\longrightarrow\mathsf a_{-1}|0\rangle=:\mathcal J_+,\qquad\frac{\mathsf B_t+\ii\,\mathsf B_{\ii t}}{2\qe t}\longrightarrow\tilde{\mathsf a}_{-1}|0\rangle=:\mathcal J_- .
\end{equation}
We compute the correlations of these two fields. Put dipoles with displacements \(r_a\) at points \(w_a\), \(a\le m\), and let \(\gamma_i(x_i)\) be other letters. By \eqref{eq:product} the correlation of the clusters \(1+\mathsf B_{r_a}(w_a)\) with the letters is \(\langle\prod_i\gamma_i(x_i)\rangle\) times the exponential of a power series in the \(r_a\), \(\bar r_a\), whose terms of order one in each index are
\begin{equation*}
 \sum_a\qe\Bigl(r_a\sum_i\frac{q_{\gamma_i}}{w_a-x_i}+\bar r_a\sum_i\frac{\tilde q_{\gamma_i}}{\bar w_a-\bar x_i}\Bigr)+\sum_{a<b}\qe^2\Bigl(\frac{r_ar_b}{(w_a-w_b)^2}+\frac{\bar r_a\bar r_b}{(\bar w_a-\bar w_b)^2}\Bigr).
\end{equation*}
For the pairs this follows from \(\partial_r\partial_{r'}\log(w+r-r')=w^{-2}\) at \(r=r'=0\). The operation \eqref{eq:dipole} selects the coefficient of \(r_a\) or of \(\bar r_a\) and divides it by \(\qe\). So the correlations of the \(\mathcal J_{\varepsilon_a}(w_a)\) with the letters are the right side of \eqref{eq:product}. Hence the limits \(J_\pm\) of the lattice currents have the same correlations with all letters as \(\mathcal J_\pm\). By linearity and with \eqref{eq:Vcorr} and Proposition~\ref{prop:fock} the same is true for correlations with clusters, with limits of combinations of clusters, and with each other. The residues at \(V_\gamma\) are \(q_\gamma\) and \(\tilde q_\gamma\). By \eqref{eq:dipole} the currents are limits of linear combinations of clusters \(E_+E_-\) and the identity, divided by \(t\). This proves (d).

\emph{Modes.} Let \(\mathsf C\) be a cluster of charge \(\gamma\) and \(\mathsf D\) an exterior word, and let \(|v_i|<|w|<|x_j|\). By \eqref{eq:product} a single current \(J_+(w)\) between them gives the factor
\begin{equation*}
 \sum_i\frac{q_{\gamma_i}}{w-v_i}+\sum_j\frac{q_{\beta_j}}{w-x_j}=\sum_{n\ge0}P_n\,w^{-n-1}-\sum_{n\ge1}Q_n\,w^{n-1},\qquad P_0=q_\gamma .
\end{equation*}
We have \(\mathsf a_n\Psi(\mathsf C)=P_n\Psi(\mathsf C)\) and \(\mathsf a_n\Psi^*(\mathsf D)=-\overline{Q_n}\,\Psi^*(\mathsf D)\) for \(n\ge1\). So with \(J_+(w)=\sum_{n\in\Z}\mathsf a_nw^{-n-1}\) this factor is the quotient of \(\langle\Psi^*(\mathsf D),J_+(w)\Psi(\mathsf C)\rangle\) and \(\langle\Psi^*(\mathsf D),\Psi(\mathsf C)\rangle\). In the same way \(J_-(w)=\sum_n\tilde{\mathsf a}_n\bar w^{-n-1}\). For several currents with different moduli the correlation is given by the product of these series, ordered by decreasing \(|w_a|\), because
\begin{equation*}
 J_+(w)J_+(w')={:}J_+(w)J_+(w'){:}+\sum_{n\ge1}n\,w^{-n-1}w'^{\,n-1}={:}J_+(w)J_+(w'){:}+\frac1{(w-w')^2}\qquad(|w|>|w'|),
\end{equation*}
where in \({:}\cdot{:}\) the operators \(\mathsf a_{-n}\), \(n\ge1\), stand on the left. So the fields
\begin{equation*}
 T(w)=\lim_{w'\to w}\frac12\Bigl(J_+(w)J_+(w')-\frac1{(w-w')^2}\Bigr)=\frac12{:}J_+J_+{:}(w),\qquad\overline T(w)=\frac12{:}J_-J_-{:}(w)
\end{equation*}
exist in all correlations, and their modes are the operators
\begin{equation*}
 \mathsf L_n=\frac12\sum_{l\in\Z}{:}\mathsf a_l\,\mathsf a_{n-l}{:},\qquad\tilde{\mathsf L}_n=\frac12\sum_{l\in\Z}{:}\tilde{\mathsf a}_l\,\tilde{\mathsf a}_{n-l}{:}
\end{equation*}
on \(\cF_\gamma\), with \(T(w)=\sum_n\mathsf L_nw^{-n-2}\) and \(\overline T(w)=\sum_n\tilde{\mathsf L}_n\bar w^{-n-2}\). It is well known, and follows from the commutation relations of the \(\mathsf a_n\), that
\begin{equation*}
 [\mathsf L_n,\mathsf L_{n'}]=(n-n')\,\mathsf L_{n+n'}+\frac{n^3-n}{12}\,\one_{\{n+n'=0\}},
\end{equation*}
the same for \(\tilde{\mathsf L}_n\), and \([\mathsf L_n,\tilde{\mathsf L}_{n'}]=0\). So the central charge is one. Also \(\mathsf L_0|\gamma\rangle=\frac12q_\gamma^2|\gamma\rangle\) and \(\tilde{\mathsf L}_0|\gamma\rangle=\frac12\tilde q_\gamma^2|\gamma\rangle\), in agreement with (a). This completes the proof of (c).
\end{proof}

The split edges alone, with \(k=0\), generate a part of this theory. If one takes \(M_+\) at \(w+r\) and \(M_-\) at \(w\) in place of the electric dipole, the internal factor is \(|r|^{-\alpha}\), the vector is \(|0\rangle+\qm(r\,\mathsf a_{-1}-\bar r\,\tilde{\mathsf a}_{-1})|0\rangle+O(|r|^2)\), and the same computation gives \(J_+\) and \(-J_-\). So the lattice currents are also the currents of the theory generated by the split edges alone. By Theorem~\ref{thm:cur} this statement uses neither \cite{OAI223a} nor \cite{OAI223b}.

\section{The XXZ chain}\label{sec:chain}

In this section we prove Theorem~\ref{thm:chain}. Part (a) uses the papers \cite{PeiT,PeiEl,PeiE,PeiET} and nothing from Sections~\ref{sec:words} to~\ref{sec:boson}. Part (b) uses Theorem~\ref{thm:joint} and Proposition~\ref{prop:telescoping}.

\subsection{From the chain to the plane}\label{ssec:chainplane}

The site \(x\) of the chain corresponds to the vertical edge above the vertex \((x,0)\), and \(S^z_x=\frac12\) corresponds to an up arrow.

\begin{lemma}\label{lem:chainplane}
Let \(x_1,\dots,x_p\) be distinct integers, \(\sigma_j\in\{\pm1\}\), and let \(X\) be a function of \(S^z_x\) for finitely many other sites \(x\). Let \(S\) consist of split edges with the charges \(\sigma_j\) on the vertical edges above the vertices \((x_j,0)\). Then
\begin{equation*}
 \Bigl\langle\prod_{j=1}^pS^{\sigma_j}_{x_j}\ X\Bigr\rangle=\prod_{j=1}^p(-1)^{x_j}\ \zpl(S;X),
\end{equation*}
where on the right \(X\) is evaluated at the arrows. In particular \(\langle X\rangle=\Ez X\) and \(t(r)=\beta(r)\).
\end{lemma}

\begin{proof}
For \(X=1\) this is contained in Section~9.1 of \cite{PeiS}. Let \(\cO=\prod_jS^{\sigma_j}_{x_j}X\). The sites are distinct, so the order of the factors does not matter. On the torus \(\TT_{N,M}\) with even \(N,M\) and with the row-to-row matrix \(T\) for the width \(N\) we have \(\zeta_{N,M}(S;X)=\Tr(T^M\cO)/\Tr T^M\), because \(\cO\) flips the arrows at the sites \(x_j\) and multiplies by \(X\). By \inp{V1} this converges to \(\langle v_0,\cO v_0\rangle\) as \(M\to\infty\). Let \(\mathsf D=\prod_{j\ \mathrm{odd}}2S^z_j\). By the proof of Theorem~T6 the lowest state of \(\cH_N\) with \(\sum_jS^z_j=0\) is \(\mathsf Dv_0\). Since \(\mathsf D^{-1}S^\pm_x\mathsf D=(-1)^xS^\pm_x\), and \(\mathsf D\) commutes with \(X\),
\begin{equation*}
 \langle\cO\rangle_N=\prod_j(-1)^{x_j}\,\langle v_0,\cO v_0\rangle .
\end{equation*}
Now let \(N\to\infty\). By Proposition~\ref{prop:planeF} the two limits may be taken in this order. For \(p=0\) use Lemma~\ref{lem:onelaw}. For \(p=2\), \(X=1\) and the sites \(0,r\) the right side is \((-1)^r\beta(r)\).
\end{proof}

For \(p=0\) the statement is part of the proof of Theorem~T6, and it does not need Proposition~\ref{prop:planeF}.

\begin{lemma}\label{lem:Szdecomp}
Let \(v=(x,0)\). The arrow above \(v\) and the function \(F_v\) of Theorem~\textup{\ref{thm:chain}} satisfy
\begin{equation}\label{eq:Szdecomp}
 S^z_x=\frac{(-1)^x}2\,\Ss_v+\frac14F_v,\qquad\Ss_v=\frac{U_+(v)-U_-(v)}{2\ii\eta} .
\end{equation}
\end{lemma}

\begin{proof}
Let NE, NW, SW, SE be the faces with centres \(v+(\pm\frac12,\pm\frac12)\), and put
\begin{equation*}
 X^{\mathrm u}=h(\mathrm{NW})-h(\mathrm{NE}),\qquad X^{\mathrm d}=h(\mathrm{SW})-h(\mathrm{SE}).
\end{equation*}
The face to the left of an arrow is higher. So \(X^{\mathrm u}=1\) if the arrow above \(v\) points up and \(X^{\mathrm u}=-1\) if it points down, and the same holds for \(X^{\mathrm d}\) and the arrow below \(v\). Hence \(S^z_x=\frac12X^{\mathrm u}\) and \(F_v=X^{\mathrm u}+X^{\mathrm d}\). If \(x\) is even, then NE and SW are primal, because the face with centre \((\frac12,\frac12)\) is primal, and
\begin{equation*}
 \Ss_v=\tfrac12\bigl(h(\mathrm{NW})+h(\mathrm{SE})-h(\mathrm{NE})-h(\mathrm{SW})\bigr)=\tfrac12(X^{\mathrm u}-X^{\mathrm d}).
\end{equation*}
If \(x\) is odd, the colours are exchanged and \(\Ss_v=-\frac12(X^{\mathrm u}-X^{\mathrm d})\). So
\begin{equation}\label{eq:XuXd}
 X^{\mathrm u}=(-1)^x\Ss_v+\tfrac12F_v,\qquad X^{\mathrm d}=-(-1)^x\Ss_v+\tfrac12F_v .
\end{equation}
The first equation gives \eqref{eq:Szdecomp}. The formula for \(\Ss_v\) follows from \eqref{eq:U}.
\end{proof}

\subsection{Two sites}\label{ssec:twosites}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:chain}(a)}]
We write \(w_r=(r,0)\), \(F_0\) for \(F_{(0,0)}\) and \(F_r\) for \(F_{w_r}\).

\emph{The identity.} By Lemma~\ref{lem:chainplane} with \(p=0\) we have \(4\langle S^z_0S^z_r\rangle=\Ez[X^{\mathrm u}_0X^{\mathrm u}_r]\), and by the translation in the vertical direction this is also \(\Ez[X_0^{\mathrm d}X_r^{\mathrm d}]\). We take the mean of the two expressions and insert \eqref{eq:XuXd}. The products of \(\Ss\) and \(F\) cancel, and
\begin{equation}\label{eq:fourSz}
 4\langle S^z_0S^z_r\rangle=(-1)^r\,\Ez[\Ss_0\Ss_{w_r}]+\tfrac14\Ez[F_0F_r].
\end{equation}
From \(U_\pm=\Rs\pm\ii\eta\Ss\) we get
\begin{equation*}
 \Ez[U_+(0)U_-(w_r)]-\Ez[U_+(0)U_+(w_r)]=2\eta^2\,\Ez[\Ss_0\Ss_{w_r}]-2\ii\eta\,\Ez[\Rs_0\Ss_{w_r}].
\end{equation*}
The reversal of all arrows preserves \(\Pz\). It changes the sign of \(\Ss\) and does not change \(\Rs\). So the last expectation is zero, and \eqref{eq:fourSz} becomes \eqref{eq:tzidentity}. For \(\Delta'>\frac12\) the difference on the left is a sum of two nonnegative terms by \cite[Theorem~A(i)]{PeiE}. For \(\Delta'=\frac12\) it is positive, because then \(\Ez[U_+(0)U_+(w_r)]=0\) and \(\Ez[U_+(0)U_-(w_r)]>0\) by \cite[Theorem~A]{PeiEl}.

\emph{The second term.} We use the function \(\mathsf V(u)=\Ez[(h(x+u)-h(x))^2]\), \(u\in\Z^2\), from \inp{V4}. It is invariant under the symmetries of the square grid, and \eqref{eq:Vdom} with \(R=1\) gives \(\mathsf V(u)\le C\log(2+|u|)\). For faces \(A,B,C,D\)
\begin{equation}\label{eq:polar}
 2\Ez\bigl[(h(A)-h(B))(h(C)-h(D))\bigr]=\mathsf V(A-D)+\mathsf V(B-C)-\mathsf V(A-C)-\mathsf V(B-D).
\end{equation}
We also use Proposition~T\,A.4 for diagonal lines. Let \(\ell\) be a diagonal line through centres of faces, and let \(X\) be a function of the increments of the height between finitely many faces in one closed half-plane of \(\ell\). Let \(X^\dagger\) be the same function of the reflected height. Then \(\Ez[XX^\dagger]\ge0\). In \cite{PeiT} this is stated for functions of \(h\) modulo \(4\) and lines through even faces. Increments between adjacent faces are \(\pm1\), so they are such functions, and by translation invariance the parity of the faces on \(\ell\) does not matter for increments. As \(\Ez\) is invariant under the reflection, \((X,Y)\mapsto\Ez[XY^\dagger]\) is a positive semidefinite symmetric form.

Recall \(u_+=(1,1)\) and \(u_-=(1,-1)\). For a face \(y\) let \(\delta(y)=h(y+u_+)-h(y)\).

\emph{Step 1: increments along a diagonal.} For \(k\ge1\) let
\begin{equation*}
 b_k=-\Ez[\delta(x)\,\delta(x+ku_+)]=-\tfrac12\bigl(\mathsf V((k+1)u_+)+\mathsf V((k-1)u_+)-2\mathsf V(ku_+)\bigr).
\end{equation*}
We claim that
\begin{equation}\label{eq:bk}
 0\le b_{k+1}\le b_k,\qquad b_k\le Ck^{-2}\log(k+1).
\end{equation}
We say that a point \(x+su_++tu_-\) has the \emph{level} \(s\). The lines orthogonal to \(u_+\) through centres of faces have the levels in \(\frac12\Z\). Let \(\ell\) be the line of level \(\mu\), and let \(y\) be a face of level \(\mu+\frac j2\) with an integer \(j\ge0\). Then \(\delta(y)\) is a sum of two increments along the path \(y,y+e_1,y+u_+\), which lies in the half-plane of levels at least \(\mu\). The reflection in \(\ell\) maps \(y\) to \(y-ju_+\) and \(y+u_+\) to \(y-(j+1)u_+\). So
\begin{equation}\label{eq:deltadagger}
 \delta(y)^\dagger=h(y-(j+1)u_+)-h(y-ju_+)=-\delta\bigl(y-(j+1)u_+\bigr).
\end{equation}
For \(X=\sum_ia_i\,\delta(y+iu_+)\), where \(i\ge0\), this gives \(\Ez[XX^\dagger]=\sum_{i,i'}a_ia_{i'}\,b_{i+i'+j+1}\ge0\). We take \(j\in\{0,1\}\) and two consecutive values of \(i\). It follows that \(b_k\ge0\) for \(k\ge1\) and \(b_k^2\le b_{k-1}b_{k+1}\) for \(k\ge2\). As \(|\delta|\le2\), the sequence is bounded, and a bounded log-convex sequence of nonnegative numbers does not increase. Let \(g_k=\mathsf V((k+1)u_+)-\mathsf V(ku_+)\) for \(k\ge0\). Then \(g_k-g_{k-1}=-2b_k\le0\). If some \(g_k\) were negative, then \(\mathsf V(ku_+)\) would tend to \(-\infty\). So \(g_k\ge0\), and \(g_k\) does not increase. Hence \(kg_k\le\sum_{j<k}g_j=\mathsf V(ku_+)\le C\log(k+1)\) for \(k\ge1\), and
\begin{equation*}
 2k\,b_{2k}\le\sum_{j=k+1}^{2k}2b_j=g_k-g_{2k}\le\frac{C\log(k+1)}k .
\end{equation*}
This is \eqref{eq:bk} for even indices, and for odd ones it follows by monotonicity.

\emph{Step 2: a displacement in the other direction.} For \(z=su_++tu_-\in\Z^2\) let \(\mathsf p(z)=\mathsf V(z+u_+)+\mathsf V(z-u_+)-2\mathsf V(z)\). By \eqref{eq:polar}, \(\mathsf p(z)=2\Ez[\delta(x)\,\delta(x+z)]\). Here \(s,t\in\frac12\Z\) and \(s-t\in\Z\). We claim that
\begin{equation}\label{eq:pz}
 |\mathsf p(z)|\le2b_{\lfloor s\rfloor}\qquad\text{if }s\ge\tfrac32 .
\end{equation}
Let \(\mu=\frac{s+1}2\) if \(s\in\Z\), and \(\mu=\frac12(s+\frac12)\) otherwise. Then \(\mu\in\frac12\Z\) and \(1\le\mu\le s\). The faces \(x,x+u_+\) have levels \(0,1\le\mu\), and \(x+z,x+z+u_+\) have levels \(s,s+1\ge\mu\). By the inequality of Cauchy and Schwarz for the line of level \(\mu\), by \eqref{eq:deltadagger}, and by its mirror image for \(\delta(x)\),
\begin{equation*}
 \Ez[\delta(x)\,\delta(x+z)]^2\le\Ez[\delta(x)\,\delta(x)^\dagger]\ \Ez[\delta(x+z)\,\delta(x+z)^\dagger]=b_{2\mu-1}\,b_{2s-2\mu+1} .
\end{equation*}
The two indices are both \(s\) if \(s\in\Z\), and they are \(s-\frac12\) and \(s+\frac12\) otherwise. So \eqref{eq:pz} follows from \eqref{eq:bk}. By symmetry \(|\mathsf V(z+u_-)+\mathsf V(z-u_-)-2\mathsf V(z)|\le2b_{\lfloor t\rfloor}\) if \(t\ge\frac32\).

\emph{Step 3: the mixed difference.} For \(u\in\Z^2\) and \(n\ge1\) let
\begin{equation*}
 \mathsf A_n(u)=\mathsf V(u+nu_++nu_-)-\mathsf V(u+nu_+)-\mathsf V(u+nu_-)+\mathsf V(u).
\end{equation*}
Then \(\mathsf A_{2n}(u)=\sum_{i,l\in\{0,1\}}\mathsf A_n(u+inu_++lnu_-)\). Moreover \(\mathsf A_n(u+nu_+)-\mathsf A_n(u)=\mathsf q_n(u+nu_-)-\mathsf q_n(u)\) with
\begin{equation*}
 \mathsf q_n(z)=\mathsf V(z+2nu_+)-2\mathsf V(z+nu_+)+\mathsf V(z)=\sum_{0\le i,l<n}\mathsf p\bigl(z+(i+l+1)u_+\bigr).
\end{equation*}
Let \(u=su_++tu_-\) with \(s,t\ge\frac32\), and \(b_*=\max(b_{\lfloor s\rfloor},b_{\lfloor t\rfloor})\). By \eqref{eq:pz} and monotonicity \(|\mathsf q_n(z)|\le2n^2b_*\) for \(z=u\) and \(z=u+nu_-\). With the same bound in the direction \(u_-\), each of the four terms in the formula for \(\mathsf A_{2n}(u)\) differs from \(\mathsf A_n(u)\) by at most \(8n^2b_*\). So \(|(2n)^{-2}\mathsf A_{2n}(u)-n^{-2}\mathsf A_n(u)|\le8b_*\), and we sum over \(n=1,2,4,\dots,2^{J-1}\):
\begin{equation*}
 |\mathsf A_1(u)|\le8J\,b_*+4^{-J}\,|\mathsf A_{2^J}(u)| .
\end{equation*}
Let \(|u|\le Cr\), \(s,t\ge\frac r4\) and \(2^{J-1}<r\le2^J\). By \eqref{eq:bk} and the bound for \(\mathsf V\)
\begin{equation}\label{eq:Aone}
 |\mathsf A_1(u)|\le C\log r\cdot r^{-2}\log r+Cr^{-2}\log r\le Cr^{-2}(\log r)^2 .
\end{equation}

\emph{Step 4: the end.} By \eqref{eq:polar}
\begin{equation*}
 \Ez[F_0F_r]=\bigl[\mathsf V(r+1,0)+\mathsf V(r-1,0)-2\mathsf V(r,0)\bigr]+\bigl[\mathsf V(r+1,1)+\mathsf V(r-1,1)-2\mathsf V(r,1)\bigr].
\end{equation*}
We regroup the six terms and use \(\mathsf V(a,b)=\mathsf V(a,-b)\):
\begin{align*}
 \mathsf V(r+1,1)+\mathsf V(r-1,-1)-2\mathsf V(r,0)&=\mathsf p((r,0)),\\
 \mathsf V(r+1,0)-\mathsf V(r,1)-\mathsf V(r,-1)+\mathsf V(r-1,0)&=\mathsf A_1((r-1,0)).
\end{align*}
As \((r,0)=\frac r2(u_++u_-)\), Step~2 bounds the first line by \(2b_{\lfloor r/2\rfloor}\le Cr^{-2}\log r\) for \(r\ge3\). By \eqref{eq:Aone} with \(s=t=\frac{r-1}2\) the second line is at most \(Cr^{-2}(\log r)^2\) for \(r\ge4\). For \(r\le3\) the bound is trivial.

\emph{The limit and the size.} By \inp{E1} with two vertices, \(\Ez[U_+(0)U_+(w_r)]/n(r)^2\to0\) and \(n(r)^2=r^{-2K+o(1)}\). As \(2K\le\frac32<2\), the bound for the second term gives \(\Ez[F_0F_r]/n(r)^2\to0\). With \eqref{eq:tzidentity} this proves \eqref{eq:tzlimit}. For \(\rho>0\), \inp{E1} with the vertices \(0\) and \(w_{\lfloor\rho r\rfloor}\) and the scale \(r\) gives \(n(\lfloor\rho r\rfloor)^2/n(r)^2\to\rho^{-2K}\), and the ratio limit follows. If \(\Delta'>\frac12\), then \(n(r)^2\) is comparable to \(\pi_2(1,r)\,\mathrm{mx}(1,r)\) by \cite[Lemma~8.7]{PeiET}.
\end{proof}

\begin{remark}[What part (a) uses]\label{rem:chaininputs}
All parts use \cite{PeiT}. The identity uses \cite{PeiEl,PeiE} only for the sign of its first term, through the exact formulas for the pair there. The bound for \(\Ez[F_0F_{w_r}]\) uses none of the papers on electric fields. It uses that the variance of the height grows at most logarithmically, which comes in \cite{PeiT} from \cite{OAI225}. So the identity and the bound use no scaling limit of \(U_\pm\). The limit \eqref{eq:tzlimit}, its consequences and the size use \inp{E1} and \cite[Lemma~8.7]{PeiET}. See Section~\ref{ssec:inputs} for the status of the inputs.
\end{remark}

At \(\Delta'=\frac12\) we have \(\eta^2=\frac13\), and \eqref{eq:tzlimit} says that \(t_z(r)\) is asymptotic to \(\frac38\,\Ez[U_+(0)U_-(w_r)]\).

\subsection{Several sites}\label{ssec:severalsites}

Compared with \(\Ss_v\) the function \(F_v\) is small, also in the presence of split edges and electric fields.

\begin{proposition}\label{prop:Fsmall}
Let \(S_R\) be a neutral set of \(p\) split edges, \(v_1,\dots,v_k\) and \(v_1',\dots,v_j'\) vertices, and suppose that the midpoints of the split edges and all these vertices, divided by \(R\), converge to distinct points. Then for all signs \(s_i\)
\begin{equation*}
 \limsup_{R\to\infty}\ R^{\,j}\,\beta(R)^{-p/2}\,n(R)^{-k}\,\Bigl|\zpl\Bigl(S_R;\prod_{i=1}^kU_{s_i}(v_i)\prod_{b=1}^jF_{v_b'}\Bigr)\Bigr|<\infty .
\end{equation*}
\end{proposition}

\begin{proof}
With the notation of the proof of Lemma~\ref{lem:Szdecomp}
\begin{equation*}
 -F_v=\bigl[h(\mathrm{SE})-h(\mathrm{NW})\bigr]+\bigl[h(\mathrm{NE})-h(\mathrm{SW})\bigr],
\end{equation*}
and \(\mathrm{SE}=\mathrm{NW}+u_-\), \(\mathrm{NE}=\mathrm{SW}+u_+\). By \eqref{eq:G} this is
\begin{equation}\label{eq:FG}
 F_v=-\frac1R\bigl(G_{u_-}(\mathrm{NW})+G_{u_+}(\mathrm{SW})\bigr).
\end{equation}
We insert this for each \(v_b'\) and expand. The left side becomes a sum of \(2^j\) terms, and each of them is, up to a sign, the correlation in \eqref{eq:Gbounded} with \(m=j\). The faces divided by \(R\) have the same limits as the vertices \(v_b'\). So the claim is \eqref{eq:Gbounded}.
\end{proof}

We recall where the factor \(R^{-1}\) for each \(F_v\) comes from. The bounds of Section~\ref{sec:words} alone give only a constant, because an increment over two faces is a block with \(M=1\). In Section~\ref{sec:currents} the increment \(h(f+u)-h(f)\), \(u\in\{u_+,u_-\}\), is averaged over the translations of \(f\) by the lattice \(\Lambda=\{n_1+n_2\text{ even}\}\), which is generated by \(u_+\) and \(u_-\) and preserves the types of the vertices and the colours of the faces. The average over a region of size \(M\) is \(M^{-1}\) times a block of radius \(M/R\) by a summation by parts, and this block is bounded in correlations. For \(M\) of order \(R\) this is the bound that we want. The difference between the averages at the scales \(M\) and \(2M\) is \(M^{-1}\) times a block, summed against weights with \(k_0\) vanishing moments (Lemma~\ref{lem:filters}). Correlations are smooth functions of the position of the block on the scale \(R\), because the translation by \(u_\pm\) acts as a positive contraction between two diagonal mirrors (Lemmas~\ref{lem:gap} and~\ref{lem:differences}). So the difference is of order \(M^{-1}(M/R)^{\nu k_0}\) with some \(\nu>0\) that does not depend on \(k_0\). This includes configurations in which some coordinates coincide, for example the points of a row (Lemma~\ref{lem:transport}). For large \(k_0\) the sum over the scales is of order \(R^{-1}\).

\begin{proof}[Proof of Theorem~\textup{\ref{thm:chain}(b)}]
If \(\sum\sigma_j\ne0\), the correlation is zero, because \(\langle\cdot\rangle_N\) is the expectation in a state with fixed \(\sum_jS^z_j\). It is also zero if \(m\) is odd. Indeed the lowest state is real, so the transposition of the operator, which exchanges \(S^+\) and \(S^-\), does not change the expectation. The rotation that exchanges the two values of all \(S^z_x\) preserves the lowest state up to a sign. It exchanges \(S^+\) and \(S^-\) back and gives the factor \((-1)^m\). Let \(\sum\sigma_j=0\) and let \(m\) be even. Let \(S_R\) consist of split edges with the charges \(\sigma_j\) on the vertical edges above \((x_j,0)\), and let \(v_a=(x_a',0)\). For large \(R\) all sites are distinct. By Lemmas~\ref{lem:chainplane} and~\ref{lem:Szdecomp}
\begin{equation*}
 \prod_j(-1)^{x_j}\prod_a(-1)^{x_a'}\Bigl\langle\prod_jS^{\sigma_j}_{x_j}\prod_aS^z_{x_a'}\Bigr\rangle=\zpl\Bigl(S_R;\prod_{a=1}^m\Bigl[\frac{U_+(v_a)-U_-(v_a)}{4\ii\eta}+\frac{(-1)^{x_a'}}4F_{v_a}\Bigr]\Bigr).
\end{equation*}
We expand the product. A term with \(j\ge1\) factors \(F\) is by Proposition~\ref{prop:Fsmall} at most \(C\beta(R)^{p/2}n(R)^{m-j}R^{-j}\). Divided by \(\beta(R)^{p/2}n(R)^m\) this is \(C(Rn(R))^{-j}\), and it tends to zero because \(Rn(R)=R^{1-K+o(1)}\) and \(K\le\frac34\). The other terms are
\begin{equation*}
 (4\ii\eta)^{-m}\sum_{s\in\{\pm1\}^m}\ \prod_as_a\ \zpl\Bigl(S_R;\prod_{a=1}^mU_{s_a}(v_a)\Bigr).
\end{equation*}
We apply Theorem~\ref{thm:joint} without currents to the points \((y_j,0)\) and \((w_a,0)\). Divided by \(\beta(R)^{p/2}n(R)^m\) the terms with \(\sum s_a\ne0\) tend to zero. Let \(\sum s_a=0\). Then \(\prod_as_a=(-1)^{m/2}=\ii^m\), so \((4\ii\eta)^{-m}\prod_as_a=(4\eta)^{-m}\). On the line \(\frac{w_a-y_j}{|w_a-y_j|}=\sgn(w_a-y_j)\), and this number is equal to its power with the exponent \(s_a\sigma_j\). With \(\alpha=\frac1{2K}\) we get
\begin{multline*}
 \beta(R)^{-p/2}\,n(R)^{-m}\prod_j(-1)^{x_j}\prod_a(-1)^{x_a'}\Bigl\langle\prod_jS^{\sigma_j}_{x_j}\prod_aS^z_{x_a'}\Bigr\rangle\\
 \longrightarrow(4\eta)^{-m}\prod_{j<l}|y_j-y_l|^{\sigma_j\sigma_l/(2K)}\prod_{a,j}\sgn(w_a-y_j)\sum_{\sum s_a=0}\ \prod_{a<b}|w_a-w_b|^{2Ks_as_b}.
\end{multline*}
By (a), \(t_z(R)^{-m/2}=n(R)^{-m}(8\eta^2)^{m/2}(1+o(1))\), and \((8\eta^2)^{m/2}(4\eta)^{-m}=2^{-m/2}\). Since \(t(R)=\beta(R)\), this is \eqref{eq:chainjoint}. If the convergence were not uniform on a compact set, there would be configurations with converging limits along which it fails.
\end{proof}

For \(p=0\) and \(m=2\) the sum has two equal terms, and the right side of \eqref{eq:chainjoint} is \(|w_1-w_2|^{-2K}\), in agreement with (a).

\bigskip
\noindent\textbf{Use of AI.} Anthropic's Claude developed the proofs, checked the inputs described in Section~\ref{ssec:inputs}, searched the literature and prepared the manuscript under the author's direction. Separate instances of Claude, which took no part in the writing, reviewed the proofs. These checks are not a substitute for review by a human referee. No human referee has checked this paper.

\end{document}